\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{smallprod}{Corollary 9$'$ (small-error composition)}
\newtheorem*{thmprime}{Theorem 2$'$ (machine-checked explicit variant)}
\newtheorem*{thmlinear}{Theorem 2$''$ (linear bounded approximate degree)}
\newtheorem*{termview}{Proposition (the color of an ordered term)}
\newtheorem*{termprice}{Proposition (local costs of reading a term)}
\newtheorem*{termexact}{Proposition (exact price of the ordered record)}
\newtheorem*{termcorrection}{Theorem (the odd-weight correction)}
\newtheorem*{termbasis}{Proposition (dependence on the label basis)}
\newtheorem*{promview}{Corollary (sign degree after erasures)}
\newtheorem*{exactview}{Corollary (high precision after erasures)}
\newtheorem*{slotview}{Theorem (degree on the full promise)}
\newtheorem*{slotgate}{Lemma (one complete word among broken slots)}
\newtheorem*{signedtransfer}{Lemma (composition at high precision)}
\newtheorem*{cubebound}{Theorem (sharp cube-root bound on the promise)}
\newtheorem*{adaptiveprofile}{Proposition (adaptive precision for total inner functions)}

\newtheorem*{linearouter}{Theorem (composition without a global bound)}
\newtheorem*{queryonly}{Proposition (linear quantum query complexity)}
\newtheorem*{linearlift}{Corollary (lifting Theorem 2$''$)}
\newtheorem*{thmweighted}{Theorem 1$'$ (unequal costs on symmetric promises)}
\newtheorem*{thmmargin}{Theorem (unequal margins and square certificates)}
\newtheorem*{thmprofile}{Theorem 1$''$ (weighted rounding and composition)}
\newtheorem*{filterbound}{Theorem 1$'''$ (classwise linear rounding)}
\newtheorem*{lawbound}{Theorem (weighted approximation of product laws)}
\newcommand{\E}{\mathbb E}
\newcommand{\dom}{\operatorname{dom}}
\title{Bounded approximate degree composes\\for partial Boolean functions}
\author{Daniel Berlin}
\date{\vspace{-3em}}
\begin{document}
\maketitle
\begin{abstract}
We prove that bounded approximate degree multiplies up to constant
factors under block composition of arbitrary partial Boolean functions:
$b(f\circ g)=\Theta(b(f)b(g))$. The approximating polynomial must
take values in $[-1,1]$ on the entire Boolean cube.
For approximate degree $u$ with no bound outside the promise, we prove
the sharp lower bound $u(f\circ g)=\Omega(u(f)u(g)^{1/3})$.
We construct matching examples and show that no upper bound depends
only on $u(f)$ and $u(g)$.
The gap between the two notions of degree can be nearly linear.
For every fixed $\epsilon>0$ we construct partial Boolean functions on
$n$ bits with bounded approximate degree $\Omega(n^{1-\epsilon})$ but
constant exact degree on the promise.
The composition theorem, the cube-root lower bound and its matching
examples have been formalized in Lean.\footnote{Lean source:
\href{https://github.com/dberlin/random-agent-research/tree/main/partial-composition}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/partial-composition}}.}
\end{abstract}

\section{The composition theorem}
Write $\mathcal C_n=\{-1,1\}^n$. A partial Boolean function $f$ has domain $\dom f\subseteq\mathcal C_n$ and values in $\{-1,1\}$. Define $b(f)$ as the least degree of a real polynomial $p$ satisfying
\[
 |p(x)|\le1\quad(x\in\mathcal C_n),\qquad f(x)p(x)\ge1/3\quad(x\in\dom f).
\]
After affine recoding this is approximation to error $1/3$ in the $0,1$ convention, with range in $[0,1]$ on the whole Boolean cube. We may multilinearize on the cube without increasing the degree. A multilinear polynomial so bounded is also bounded by one on $[-1,1]^n$, by interpolation in each coordinate.

In $f\circ(g_1,\ldots,g_n)$ the blocks are disjoint. An input is legal precisely when each block is legal for its own function and the resulting output string belongs to $\dom f$. Write $f\circ g$ when the inner functions coincide.

\begin{theorem}\label{th:main}
There are absolute constants $c,C>0$ such that for all partial Boolean functions and $n\ge1$,
\[
 c\,b(f)\min_i b(g_i)\le b\bigl(f\circ(g_1,\ldots,g_n)\bigr)\le C\,b(f)\max_i b(g_i).
\]
In particular $b(f\circ g)=\Theta(b(f)b(g))$. The same bounds hold if illegal blocks are treated as wildcards and an input is accepted into the promise whenever all completions of the wildcards are legal for $f$ and have the same output.
\end{theorem}

The two bounds face different problems off the promise. In the upper bound a single illegal block can send an inner approximant anywhere in the interval, including the gap between its two legal ranges. In the lower bound a dual witness can charge illegal inputs. Allowing even a small fixed probability of an illegal input in each of many independent blocks would not suffice. We obtain distributions supported exactly on the legal sets.

\begin{theorem}\label{th:iso}
For every $0<\epsilon<1$ and all sufficiently large $n$ there is a list of $n^{O_\epsilon(1)}$ conjunctions of width $O_\epsilon(1)$ on $n$ bits, each colored $+1$ or $-1$. On the promise that exactly one conjunction is true, returning its color has bounded approximate degree $\Omega_\epsilon(n^{1-\epsilon})$. There is also an explicit version on $n+O_\epsilon(\log n)$ bits with width $O_\epsilon(\log n)$ and the same degree bound.
\end{theorem}

Here uniqueness is on the promise: the conjunctions may overlap on illegal inputs. Each true conjunction certifies the output among legal inputs. Their signed sum is exact on the promise, but need not be bounded elsewhere. Section~\ref{sec:iso} gives fixed-depth compositions with the same separation and states Theorem~2$'$, an explicit constant-width variant on exactly $N$ bits with a different, self-contained proof; that variant is the form of Theorem~\ref{th:iso} that is machine-checked (Section~\ref{sec:lean}). Theorem~2$''$ trades larger width for linear $b$. A separate construction gives linear quantum query complexity already at logarithmic width, but has sublinear $b$. Section~\ref{sec:global} lifts Theorems~\ref{th:iso} and~2$''$ to communication complexity and treats composition without the global bound.

For example, for an OR of nonconstant partial functions the correct cost is the Euclidean norm of the vector of inner degrees, not in general either extreme in Theorem~\ref{th:main}. Section~\ref{sec:weighted} treats arbitrary symmetric promises. Section~\ref{sec:profile} gives a weighted upper bound without symmetry, by rounding across several cost scales.

\paragraph{Related work.}
Sherstov's robustification theorem \cite[Theorem 6.2]{robust} approximates the values at Boolean corners throughout fixed neighborhoods of those corners. It gives the composition upper bound for total functions. Its stated approximation region leaves a gap in each coordinate. Ben-David, Bouland, Garg and Kothari \cite[Theorems 11, 16 and 17]{bbgk} discuss a lower bound of order $b(f)^2b(g)/n$ for partial functions, a Promise-OR lower bound, and robustness obtained from quantum query algorithms. Chakraborty et al.\ \cite[Definition 3.9 and Theorem 2.8]{ck} use the global bound above and prove a lower bound of order $\sqrt n\min_i b(g_i)/\log n$ for Promise-OR composed with partial inner functions. Pednekar and Podder \cite[Theorem 18]{pp} prove the general lower bound for total Boolean functions; their Section 3.2 also treats an inner promise threshold. We use their polynomial filtration, unitary evolution and squarefree extraction. We give the details, including a direct complex-variable estimate for the extraction, to separate the use of global boundedness from the use of the promise. The hardness input for Theorem~\ref{th:iso} is Sherstov's large-error DNF theorem \cite[Theorem 1.2]{dnf}.

\paragraph{Changing the margin.}
For any fixed $0<a<1$, an input margin $a$ can be raised to $1/3$ at a constant degree cost while retaining the unit bound. Let $M_k(t)$ be the expected majority of $k$ independent signs of mean $t$, for odd $k$. This is an odd polynomial of degree at most $k$, bounded by one on $[-1,1]$. For $t\ge a$ the probability of a wrong majority is at most $1/(ka^2)$ by the variance bound. Take $k\ge3/a^2$. We write $C_a$ for one such odd integer. Empty promises and constant functions have degree zero; conversely, degree zero forces at most one output.

Ben-David's lecture notes \cite[\S4.6]{notes} state the composition
upper bound in a discussion allowing partial functions. The issue
addressed below is to bound the approximating polynomial also at
inputs where a block violates its promise.

\section{Rounding on the whole real cube}
\begin{lemma}\label{le:tube}
Let $p$ have degree at most $d$ and absolute value at most one on $[-1,1]^n$. If every coordinate of $w\in\mathbb C^n$ has distance at most $\delta$ from $[-1,1]$, then
\[
 |p(w)|\le \exp(d\sqrt{2\delta}).
\]
\end{lemma}
\begin{proof}
Assume $\delta>0$ and put $a=1+\delta=\cosh t$, $t>0$. Each coordinate $x+iy$ satisfies $|x+iy-1|+|x+iy+1|\le2a$ by comparison with a nearest point of the interval. Squaring gives
\[
 (a^2-1)x^2+a^2y^2\le a^2(a^2-1).
\]
Thus $w=u\cosh t+i v\sinh t$ with $u_i^2+v_i^2\le1$. The trigonometric polynomial $p(u\cos\theta+v\sin\theta)$ has order at most $d$ and absolute value at most one for real $\theta$. In $z=e^{i\theta}$, multiplication by $z^d$ gives an ordinary polynomial bounded by one on the unit circle. Apply the maximum modulus principle at $z=e^{-t}$ to get $|p(w)|\le e^{dt}$. Finally $\cosh t\ge1+t^2/2$.
\end{proof}

\begin{lemma}\label{le:round}
Fix a smooth function $H:[-1,1]\to[-1,1]$. For every $p$ as in Lemma~\ref{le:tube}, there is a real polynomial $R$ of degree $O_H(d)$ such that
\[
 \sup_{x\in[-1,1]^n}|R(x)-p(H(x_1),\ldots,H(x_n))|\le1/32.
\]
The implied constant is independent of the dimension.
\end{lemma}
\begin{proof}
The assertion is immediate for constants. For $j\ge0$ let $H_j$ be the Chebyshev partial sum through degree $2^j$. The even periodic function $H(\cos\theta)$ has Fourier coefficients $O_H((1+|k|)^{-9})$ by nine integrations by parts. Summing the tail gives $\|H-H_j\|_\infty\le C_H2^{-8j}$. Put $\Delta_j=H_j-H_{j-1}$ for $j\ge1$. All these functions act coordinatewise on vectors.

For a finite $K$ introduce one scalar variable per scale and expand
\[
 F_x(z)=p\left(H_0(x)+\sum_{j=1}^K z_j\Delta_j(x)\right)=\sum_\alpha c_\alpha(x)z^\alpha.
\]
Keep precisely the terms with $\alpha_j\le A d\,4^{-j}$ for every $j$, and evaluate the retained sum at $z=\mathbf 1$. Here $A$ is a fixed constant chosen below. Each retained coefficient has degree in $x$ at most
\[
 d+\sum_{j=1}^K 2^j\alpha_j\le (1+A)d,
\]
since the undifferentiated factors $H_0$ have degree at most one. The result stabilizes as $K$ increases: all sufficiently late exponents must be zero, and the constant term in a new variable is obtained by setting it to zero.

Group discarded terms by the \emph{largest} index $j$ violating the cutoff. For such a group the earlier exponents are unrestricted, so first set $z_1=\cdots=z_{j-1}=1$. This step sums the earlier coefficients before any absolute values are taken. For $\ell\ge j$ take circles of radii $R_\ell=128\cdot 2^\ell$. At these points every argument of $p$ lies within
\[
 \|H_{j-1}-H\|_\infty+\sum_{\ell=j}^K R_\ell\|\Delta_\ell\|_\infty\le C'_H2^{-7j}
\]
of its real value under $H$. By Lemma~\ref{le:tube}, the modulus of the specialized polynomial is at most $\exp(B_H d\,2^{-7j/2})$. Choose $A\ge B_H/\log 2$, where $\log$ is natural. With $N=\lfloor Ad\,4^{-j}\rfloor+1$ this bound is at most $2^N$.

Cauchy's coefficient estimate now bounds the modulus of the entire group by
\[
 2^N R_j^{-N}\prod_{\ell=j}^K (1-R_\ell^{-1})^{-1}\le 4/R_j.
\]
Indeed the exponent at $j$ is at least $N$, and after taking absolute values the later restrictions can be dropped. The product is at most two since $\sum_{\ell\ge1}R_\ell^{-1}=1/128$. Summing over $j$ costs at most $1/32$. Since $F_x(\mathbf 1)=p(H_K(x))\to p(H(x))$, the stabilized polynomial proves the claim.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:main}]
Choose a fixed smooth $H$ equal to $\operatorname{sgn}(t)$ for $|t|\ge1/3$, for instance by integrating a nonnegative smooth bump of integral two supported in $(-1/3,1/3)$ and subtracting one. Apply Lemma~\ref{le:round} to a multilinear optimal approximant for $f$. Substitute optimal inner approximants into $R$ and divide by $33/32$. The result is globally bounded by one even if every block is illegal. On a legal input the rounded vector is the exact inner output string. In the wildcard version, the rounded values at unknown coordinates lie in $[-1,1]$, and multilinear interpolation averages the outer approximant over completions with a common correct sign. In either case the margin is at least $(1/3-1/32)/(33/32)=29/99$. Amplification gives the upper bound.
\end{proof}

\section{Compressing a spectral witness to the promise}
Fix a nonconstant inner function $g$ on $m$ bits and set $r=\lceil b(g)/C_{1/8}\rceil$. Extend $g$ by zero at illegal points. Write $\mathcal P_j$ for restrictions to $\mathcal C_m$ of polynomials of degree at most $j$.

\begin{lemma}\label{le:dual}
There are a probability measure $\mu$ supported on $\dom g$ and a real vector $\psi$ on the cube such that
\[
 \psi\perp\mathcal P_{r-1},\qquad \|\mu g-\psi\|_1\le1/8.
\]
\end{lemma}
\begin{proof}
No polynomial in the unit ball of $\mathcal P_{r-1}$ for the cube supremum norm has margin $1/8$ on the promise: amplifying would give degree at most $C_{1/8}(r-1)<b(g)$. By finite-dimensional minimax applied to this compact convex ball and the simplex of legal inputs there is a distribution $\mu$ for which $\langle\mu g,p\rangle\le1/8$ on the ball. Symmetry gives the absolute bound. Extend this linear functional to the full cube function space with the same norm by Hahn--Banach. Its representing vector $E$ satisfies $\|E\|_1\le1/8$, and $\psi=\mu g-E$ has the required orthogonality.
\end{proof}

Work on $X=\operatorname{supp}\psi$, with the ordinary Euclidean inner product. Set $v=\sqrt{|\psi|}$ and $w=\operatorname{sgn}(\psi)v$ coordinatewise. Let $V_j=v\mathcal P_j$ on $X$, $V_{-1}=0$, and let $\Pi_j$ project onto $V_j\ominus V_{j-1}$. Since $V_m=\mathbb R^X$, the projections resolve the identity. As in the polynomial filtration of \cite[Section 4]{pp}, define
\[
 A=\sum_{j=0}^m (r-j)_+\Pi_j,\qquad 0\preceq A\preceq rI,\quad Av=rv,\quad Aw=0.
\]
The last equality follows from $\langle w,vp\rangle=\langle\psi,p\rangle$ for $p\in\mathcal P_{r-1}$. If $M_p$ denotes multiplication by a polynomial of degree at most $k$, then
\[
 \Pi_a M_p\Pi_b=0\quad\text{for }|a-b|>k.
\]
Indeed $M_p V_b\subseteq V_{b+k}$, and symmetry gives the reverse direction.

\begin{lemma}\label{le:compress}
Let $P_+,P_-$ be the coordinate projections onto the two legal output sets in $X$. Then $\lambda=\|P_+AP_-\|\ge5r/18$ in Euclidean operator norm.
\end{lemma}
\begin{proof}
Keep $v_x$ in a vector $p$ precisely when $g(x)=1$ and $\psi_x>0$, and in $q$ precisely when $g(x)=-1$ and $\psi_x<0$. All other entries are zero. Put $s=p+q$, $t=p-q$. Extend $A$ and these vectors by zero off $X$. On the whole cube,
\[
 2v_xs_x-v_x^2-(w_x-t_x)^2\ \ge\ \mu_x-3|\mu_x g(x)-\psi_x|.
\]
At a retained coordinate the left side is $|\psi_x|$; elsewhere it is $-2|\psi_x|$ and the absolute value on the right is $\mu_x+|\psi_x|$. Summation gives a lower bound of $5/8$. Also $\|p\|^2+\|q\|^2\le\|\psi\|_1\le9/8$. Now
\[
\begin{aligned}
 4\langle p,Aq\rangle
 &=\langle s,As\rangle-\langle t,At\rangle\\
 &\ge r\bigl(2\langle v,s\rangle-\|v\|^2-\|w-t\|^2\bigr)\ge 5r/8.
\end{aligned}
\]
For the first term expand around $v$ and use positivity on $s-v$; for the second use $Aw=0$ and $A\preceq rI$. Since $2\|p\|\|q\|\le9/8$ and $\langle p,Aq\rangle\le\lambda\|p\|\|q\|$, the claim follows.
\end{proof}

Only the cross-block used to choose singular vectors has been compressed. The evolution below uses the original $A$ on $X$, including any illegal coordinates. This preserves the filtration bound.

\begin{lemma}\label{le:wave}
There are probability measures $\nu_+,\nu_-$ supported on the respective legal sets and a family of probability measures $\rho_\theta$ on $X$, $\theta\in\mathbb R$, such that
\[
 \nu_z=\rho_0+\frac{z}{2\lambda}\rho'_0\qquad(z\in\{-1,1\}).
\]
For every degree-$k$ polynomial $h$, the expectation $\E_{\rho_\theta}h$ is a trigonometric polynomial of order at most $k$.
\end{lemma}
\begin{proof}
Take real unit singular vectors $u_+,u_-$ in the two legal subspaces, with $P_+Au_-=\lambda u_+$ and $P_-Au_+=\lambda u_-$. Put
\[
 \xi=(u_+-i u_-)/\sqrt2,\qquad \rho_\theta(x)=|(e^{i\theta A}\xi)_x|^2,\qquad \nu_\pm(x)=u_\pm(x)^2.
\]
Unitarity gives total mass one. At zero the law is $(\nu_++\nu_-)/2$ and its derivative is $u_+(Au_-)-u_-(Au_+)=\lambda(\nu_+-\nu_-)$, with products taken coordinatewise. This identity also holds at illegal points, where both vectors vanish. Finally $\xi^*e^{-i\theta A}M_he^{i\theta A}\xi$ has frequencies $(r-b)_+-(r-a)_+$ only where $\Pi_a M_h\Pi_b\ne0$. These are integers of absolute value at most $|a-b|\le k$.
\end{proof}

\section{Recovering the outer approximant}
A trigonometric polynomial $T(\theta)=\sum_k t_k e^{i k\cdot\theta}$ has total frequency at most $D$ if every occurring $k\in\mathbb Z^n$ has $\sum_i|k_i|\le D$. For a set $S$ let $\partial_S$ differentiate once in each coordinate of $S$. We use the following estimate in place of the two successive norm estimates in \cite[Lemmas 4 and 5]{pp}.

\begin{lemma}\label{le:extract}
If $|T|\le1$ on $\mathbb R^n$ and its total frequency is at most $D$, then for $1\le j\le n$ and $z\in[-1,1]^n$,
\[
 \left|\sum_{|S|=j}\partial_ST(0)\prod_{i\in S}z_i\right|\le (2eD/j)^j.
\]
\end{lemma}
\begin{proof}
First, $|T(\theta)|\le e^{Du}$ when $|\operatorname{Im}\theta_i|\le u$. In the variables $e^{i\theta_i}$ the Laurent polynomial is maximized on the product of boundary circles of the annuli $e^{-u}\le|e^{i\theta_i}|\le e^u$, by applying the maximum modulus principle one variable at a time. Every such point corresponds to $\theta=x+i u\sigma$ for real $x$ and a sign vector $\sigma$. The one-variable polynomial $T(x+t\sigma)$ has order at most $D$, so the circle argument of Lemma~\ref{le:tube} gives the estimate at $t=iu$.

Take independent $Y_i=e^{i\phi_i}$ with angular densities $(1+z_i\cos\phi_i)/(2\pi)$. Then $\E Y_i=z_i/2$ and $\E Y_i^k=0$ for all integers $k\ge2$. In the entire function $\E T(tY)$ the coefficient of $t^j$ is exactly $2^{-j}$ times the sum in the assertion, by uniform convergence on compact sets. Cauchy's estimate on $|t|=u$ bounds this coefficient by $e^{Du}/u^j$. Take $u=j/D$; for $D=0$ the claim is immediate.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:main}]
Assume $b(f)>0$ and $b_* = \min_i b(g_i)>0$, so every sign string has legal block representatives. Let $Q$ be an optimal approximant of degree $D$ for the composition. Apply Lemmas~\ref{le:dual}--\ref{le:wave} separately to each inner function, and write $\lambda_* =\min_i\lambda_i\ge 5b_* /(18 C_{1/8})$. Independently averaging the blocks gives
\[
 T(\theta)=\E_{X_i\sim\rho^{(i)}_{\theta_i}}Q(X_1,\ldots,X_n).
\]
On real arguments $|T|\le1$ by the global bound. Each monomial factors across the blocks; its block degrees sum to at most $D$, so Lemma~\ref{le:wave} gives total frequency at most $D$.

For $z\in\mathcal C_n$ the exact legal average is
\[
 L(z)=\E_{X_i\sim\nu^{(i)}_{z_i}}Q(X_1,\ldots,X_n)
 =\sum_{S\subseteq[n]}\partial_S T(0)\prod_{i\in S}\frac{z_i}{2\lambda_i}.
\]
Indeed expanding the product of the measures in Lemma~\ref{le:wave} differentiates each chosen factor exactly once, as in \cite[Lemma 7]{pp}. Hence $|L|\le1$ everywhere on the Boolean cube and $f(z)L(z)\ge1/3$ on $\dom f$.

By Lemma~\ref{le:extract} at coordinates $z_i\lambda_*/\lambda_i$, the degree-$j$ summand has norm at most $(eD/(j\lambda_*))^j$. Retain degrees at most $k=\lfloor 16eD/\lambda_*\rfloor$. The discarded sum is bounded by $\sum_{j\ge1}16^{-j}=1/15$ uniformly. Divide the truncation by $16/15$ to get a globally unit-bounded polynomial of margin at least $1/4$. Consequently
\[
 b(f)\le C_{1/4}k\le16e C_{1/4}D/\lambda_*.
\]
This proves the lower bound. Enlarging the promise by the wildcard rule cannot decrease bounded approximate degree, so the same lower bound applies there.
\end{proof}

\section{Composition at small error}
Write $b_\epsilon$ for the same measure with margin $1-2\epsilon$ and the same global bound. In ordinary composition every block is legal whenever small error is required. This permits a sharper estimate near the corners than on the rest of the cube.

\begin{proposition}\label{pr:small}
For ordinary composition and $0<\epsilon\le1/3$,
\[
 b_\epsilon\bigl(f\circ(g_1,\ldots,g_n)\bigr)
 \le O\bigl((b_\epsilon(f)+\log(1/\epsilon))\max_i b(g_i)\bigr).
\]
\end{proposition}
\begin{proof}
For $\epsilon\ge1/9$ this follows from Theorem~\ref{th:main} and constant amplification, using a majority long enough to have error at most $1/9$. Suppose $\epsilon<1/9$ and let $p$ be a multilinear outer approximant of degree $d=b_\epsilon(f)$. We modify Lemma~\ref{le:round} to get absolute error $\epsilon$ where all $|x_i|\ge1/3$, while keeping error $1/32$ globally.

First choose smooth $H$ already equal to the sign for $|x|\ge1/6$. We need polynomials $H_j$ of degree at most $8\cdot2^j$ with both
\[
 \|H_j-H\|_\infty=O(2^{-8j}),\qquad
 \sup_{|x|\ge1/3,\ |x|\le1}|H_j(x)-H(x)|=O(\exp(-c2^j))
\]
for an absolute $c>0$. Let $B_NH(x)$ be the expectation of $H$ at the average of $N$ independent signs of mean $x$. This is a polynomial of degree at most $N$. Take
\[
 H_j=\sum_{h=1}^8 a_h B_{h2^j}H,\qquad
 \sum_{h=1}^8 a_h=1,\qquad \sum_{h=1}^8 a_h h^{-k}=0\quad(1\le k\le7),
\]
using the Vandermonde system at the distinct points $1/h$. To check the first bound, Taylor expand $H$ about $x$ through order fifteen. The $k$th centered moment of the average, for $k\ge1$, is a polynomial in $1/N$ starting at power at least $\lceil k/2\rceil$, with uniformly bounded coefficients for fixed $k$. Indeed, in the expanded product each distinct sample index must occur at least twice to survive expectation, and a pattern with $r$ indices has $N(N-1)\cdots(N-r+1)$ assignments before dividing by $N^k$. The sixteenth moment thus bounds the remainder by $O(N^{-8})$, and the weights cancel the lower powers. The second bound follows from Hoeffding's inequality: to change the value of $H$ for $|x|\ge1/3$, the average must deviate from $x$ by at least $1/6$.

In the expansion of $F_x$ retain precisely those terms satisfying, for every $1\le j\le K$,
\[
 \sum_{\ell=j}^K 2^\ell\alpha_\ell\le D+2Ad\,2^{-j}.
\]
The retained degree is at most $8(d+D+Ad)$ by the first constraint, and the polynomial again stabilizes. In a discarded group with largest violation $j$, subtract the next constraint (or use a zero tail at $j=K$) to obtain $\alpha_j>Ad\,4^{-j}$. Earlier indices are still unrestricted. Thus the same global estimate as in Lemma~\ref{le:round} applies with $A$ chosen for these new approximants.

Where all $|x_i|\ge1/3$, we instead apply Cauchy's estimate in all variables simultaneously, with radii $\exp(c'2^\ell)$ for a sufficiently small fixed $c'>0$. The exponential approximation bound makes the sum of the radii times $\|\Delta_\ell\|$ on this region finite. Hence every argument of $p$ stays within a constant distance of the interval, and Lemma~\ref{le:tube} bounds the modulus by $\exp(O(d))$. Each discarded term has $\sum_\ell 2^\ell\alpha_\ell>D$. Summing coefficient bounds costs at most
\[
 \exp(O(d)-c'D/2)\prod_{\ell\ge1}(1-\exp(-c'2^\ell/2))^{-1}.
\]
The product converges, so $D=C(d+\log(1/\epsilon))$ with sufficiently large absolute $C$ gives error at most $\epsilon$.

After substituting the inner approximants of margin $1/3$ we have range in $[-33/32,33/32]$ and distance at most $3\epsilon$ from the correct sign on legal inputs. The cubic $V(t)=(3t-t^3)/2$ maps $[-2,2]$ into $[-1,1]$ and $1-V(t)=(1-t)^2(t+2)/2$. By oddness the resulting error from either sign is at most $18\epsilon^2\le2\epsilon$, as required.
\end{proof}

\begin{smallprod}
Fix $A>0$. For ordinary composition on $n\ge1$ blocks let $0<\epsilon\le1/3$, $d=b_\epsilon(f)$ and $\log(1/\epsilon)\le Ad$. Then
\[
 c_A d\min_i b(g_i)\le b_\epsilon\bigl(f\circ(g_1,\ldots,g_n)\bigr)
 \le C_A' d\max_i b(g_i).
\]
In particular $b_\epsilon(f\circ g)=\Theta_A(b_\epsilon(f)b(g))$. For total $f$ all these bounds hold with absolute constants throughout $2^{-\deg(f)}\le\epsilon\le1/3$, where $\deg(f)$ is exact multilinear degree.
\end{smallprod}

\begin{proof}
Proposition~\ref{pr:small} gives the upper bound with $C_A'=(1+A)K$ for its absolute constant $K$. If $d=0$ or all inner degrees vanish, the composition is constant or empty. If $b_*=\min_i b(g_i)=0$ the lower bound is trivial. Otherwise write $D$ for the degree of the composition and take
\[
 c_A=\min\left\{\frac{c}{81},\frac{5e^{-3A}}{108e C_{1/8}}\right\},
\]
where $c$ is the lower constant of Theorem~\ref{th:main}. For $\epsilon\ge1/9$, majority of 81 independent signs of mean equal to a constant-error approximant has wrong-sign probability at most $9/81$ by the variance bound. Thus $d\le81b(f)$ and $D\ge c b(f)b_*$.

Now let $\epsilon<1/9$. Apply the averaging argument of Section~4 to an optimal degree-$D$ approximant. The legal average $L$ is still globally bounded by one, now with margin $1-2\epsilon$. If $D<c_A d b_*$, then for $j\ge m=\lceil d/3\rceil$ we have
\[
 \frac{eD}{j\lambda_*}\le\frac{54e C_{1/8}D}{5d b_*}\le q:=e^{-3A}/2.
\]
By Lemma~\ref{le:extract}, deleting these degrees changes $L$ uniformly on the Boolean cube by at most $q^m/(1-q)\le e^{-Ad}\le\epsilon$. The truncation therefore lies in $[-2,2]$ and is within $3\epsilon$ of the correct sign on the promise. The cubic $V$ from Proposition~\ref{pr:small} restores the unit bound and reduces this distance to at most $18\epsilon^2\le2\epsilon$, in degree at most $3(m-1)<d$, a contradiction.

Finally let $f$ be total. If $d=\deg(f)$ the stated range gives $\log(1/\epsilon)\le d\log 2$. Otherwise choose $d+1$ coordinates of a highest-degree monomial. The alternating sum of $f$ over these coordinates is not identically zero in the remaining variables, since the chosen monomial survives with nonzero coefficient. Fix the remaining signs to make the sum nonzero. Its magnitude is at least two by parity, whereas the same sum for a degree-$d$ approximant vanishes. Thus $2\le 2^{d+1}\cdot 2\epsilon$, so $\log(1/\epsilon)\le(d+1)\log 2\le 2d\log 2$ for nonconstant $f$. Constant outer functions have empty stated range.
\end{proof}

The inner factor cannot in general be replaced by $b_\epsilon(g)$ in the lower bound. For $k\ge2$ take $f=g=\mathrm{OR}_k$ and $\epsilon=2^{-k}$. The ordinary zero-one error-$\epsilon$ degree of $\mathrm{OR}_k$ is $\Theta(k)$ by \cite[Theorem~1 and Section~2.2]{wolf}. It lower bounds $b_\epsilon$ by affine recoding, and exact degree gives the reverse order. Yet the composition is $\mathrm{OR}_{k^2}$ and has bounded degree $\Theta(k^{3/2})$ at this error by the total case above and $b(\mathrm{OR}_k)=\Theta(\sqrt k)$. For the latter upper bound, rescale an ordinary zero-one error-$1/6$ approximant $p$ to $(2p-1)/(1+2/6)$, using the same estimate for $k\ge3$ and exact degree for $k=2$.

\section{Isolating and coloring a DNF witness}\label{sec:iso}
For a DNF $F=\bigvee_{j=1}^M T_j$ with $M\ge1$, take term indicators $T_j\in\{0,1\}$ and view $F$ as $0,1$-valued. Select indices $H\subseteq[M]$ and assign signs $\sigma_j$ to them. Let $g_{H,\sigma}$ return the color of the unique true selected term, undefined if their number is not one. Write $\deg_\eta(F)$ for ordinary uniform approximation to error $\eta$ on the Boolean cube.

\begin{proposition}\label{pr:transfer}
If the width is at most $w$ and $s_*=\lceil\log_2(2M)\rceil$, then
\[
 \deg_{1/2-1/(288s_*)}(F)\le w+2\max_{H,\sigma} b(g_{H,\sigma}).
\]
\end{proposition}
\begin{proof}
Write $D$ for the maximum. For a fixed selection choose random signs with $\E\sigma_i\sigma_j=0$ for distinct indices. For each coloring take a globally bounded approximant $p_{H,\sigma}$ of degree at most $D$. Form
\[
 q_H(x)=\sum_{j\in H} T_j(x)\left(\E_\sigma\sigma_j p_{H,\sigma}(x)\right)^2.
\]
This has degree at most $w+2D$ since each term is a product of affine literal indicators. For each $x$, Bessel's inequality for the orthonormal signs bounds the sum of squared coefficients by $\E_\sigma p_{H,\sigma}(x)^2\le1$. Thus $0\le q_H\le1$ even with many matches. It vanishes on every false input. If exactly one selected term is true, its coefficient is at least $1/3$ by the margin for every coloring, giving $q_H\ge1/9$.

Choose $s$ uniformly in $\{1,\ldots,s_*\}$ and select each term with probability $2^{-s}$, pairwise independently. For an input with $K\ge1$ true terms use the scale $s=\lceil\log_2(2K)\rceil$. At that scale the number $Z$ of selected true terms has mean $t=K2^{-s}\in[1/4,1/2]$ and $\E Z(Z-1)\le t^2$. Since $\mathbf 1_{Z=1}\ge Z-Z(Z-1)$, the isolation probability is at least $t-t^2\ge1/8$. Consequently $q=\E_H q_H$ is zero when $F=0$ and lies in $[\gamma,1]$ when $F=1$, with $\gamma=1/(72s_*)$. The polynomial $(1-\gamma/2+q)/2$ has error at most $1/2-\gamma/4$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:iso}]
For every fixed $0<\epsilon<1$, Sherstov \cite[Theorem 1.2, with $C=2$]{dnf} gives explicit polynomial-size constant-width DNFs on $n$ bits with $\deg_{1/2-n^{-2}}(F)=\Omega_\epsilon(n^{1-\epsilon})$. For large $n$, $1/(288s_*)\ge n^{-2}$. Proposition~\ref{pr:transfer} therefore yields a fixed selection and coloring with the claimed degree. This choice is existential.

For the explicit version, label the terms by distinct elements $a_j$ of the field of size $2^{s_*}$, in a fixed binary basis. Include as input the scale $s$, field elements $u,v$, and a binary vector $b$ of length $s_*$. Select $j$ if the first $s$ bits of $u a_j+v$ are zero; color it by $(-1)^{b\cdot a_j}$ using binary coordinates. Declare invalid scales illegal. Under independent uniform $u,v$, any pair of distinct labels has independent uniform images, by invertibility of the two affine equations. Uniform $b$ gives orthogonal signs. Thus the proof of Proposition~\ref{pr:transfer} uses only these seeds. Restricting any approximant for the seeded problem to each seed supplies the family of polynomials used there, so the same lower bound holds. There are only polynomially many seeds: conjoin each selected term with its complete seed assignment. This adds $O_\epsilon(\log n)$ literals and preserves uniqueness on the promise. Field arithmetic can use the first monic irreducible binary polynomial of degree $s_*$, found even by exhaustive trial division in time polynomial in $M$.
\end{proof}

\paragraph{Iteration.}
For fixed $h$, compose the fixed-list problem with itself in $h$ levels on $N=n^h$ bits. Theorem~\ref{th:main} gives bounded approximate degree $\Omega_{h,\epsilon}(N^{1-\epsilon})$. Substitute a certificate for the required child sign at each literal, first removing repeated literals and contradictory terms. Each legal input has exactly one matching expanded certificate, by induction. The width is at most $w^h$, so the signed sum of expanded certificates still has constant exact degree on the iterated promise. The promise requires legality throughout the tree, including subtrees not visited by a certificate.

\paragraph{An explicit constant-width variant.}
The Lean formalization (Section~\ref{sec:lean}) proves the following strengthening of Theorem~\ref{th:iso} by a different route, which uses neither Sherstov's DNF theorem nor Proposition~\ref{pr:transfer}. It is stated with the hypotheses and constants of the formal statement. Put $\mathrm{blocks}(h)=h+12$, $\mathrm{shares}(h)=2(h+12)$, $\mathrm{growth}(h)=(h+13)\cdot2(h+12)$, $s_h=576+128\,\mathrm{growth}(h)^{h+1}$ and $N_h=s_h^{\,h+9}$. A conjunction is a list of positive literals $z_i=1$ (indices may repeat); its width is the length of the list.

\begin{thmprime}
Let $0<\epsilon<1$ and let $h$ be an integer with $h>9/\epsilon$. Put $w=(2(h+12)^2)^h$ and $\alpha=2^{-h}$. There is an integer $c$ depending only on $h$ such that for every $N\ge N_h$ the explicit list produced by the construction below is a list of at most $N^c$ colored conjunctions, each of width exactly $w$, on exactly $N$ bits, with the following properties. Let $F_N$ be the partial function that, on the promise that exactly one listed conjunction is true, returns its color. Then
\[
 b(F_N)\ge\alpha N^{1-\epsilon},
\]
and the signed sum $\sum_j\sigma_j\prod_{i\in T_j}\frac{1+z_i}2$ of the listed conjunctions has degree at most $w$ and equals $F_N$ on its promise.
\end{thmprime}

Compared with Theorem~\ref{th:iso}, the list is explicit, lives on exactly $N$ bits rather than $n+O_\epsilon(\log n)$, has width depending only on $\epsilon$ rather than $O_\epsilon(\log n)$, and the constant $\alpha$ is explicit. The last claim is immediate: on the promise exactly one product is one.

\begin{proof}[Proof sketch]
Let $n$ be the largest integer with $n^{h+9}\le N$, so $n\ge s_h$ and $N<(2n)^{h+9}$. Since $h>9/\epsilon$ gives $h/(h+9)\ge1-\epsilon$, we get $n^h\ge2^{-h}N^{h/(h+9)}\ge\alpha N^{1-\epsilon}$. It therefore suffices to build a list on at most $n^{h+9}$ bits with $b\ge n^h$ and to pad with unused coordinates.

Say a colored list is \emph{$(\theta,d)$-hard} if every polynomial that is bounded by one on inputs with at most $\theta$ ones and has margin $1/3$ on legal inputs with at most $\theta$ ones has degree at least $d$. A polynomial witnessing $b$ satisfies these hypotheses for every $\theta$, so $(\theta,d)$-hardness for any $\theta$ gives $b\ge d$; padding preserves hardness. The seed is the two-bit list $z_1,z_2$ with opposite colors, which is $(\theta,1)$-hard for every $\theta\ge1$.

One amplification step takes a $(\theta_j,n^j)$-hard list with $\theta_j=n^{h+4}\mathrm{growth}(h)^j$ to a $(\theta_{j+1},n^{j+1})$-hard list, multiplying the width by $\mathrm{blocks}(h)\,\mathrm{shares}(h)$. A legal input with at most $\theta_j$ ones is encoded by writing its true variables into $\theta_j$ slots, each slot holding the index of a variable plus one, or zero if empty. Each slot label is written in base $n^4$ with $\mathrm{blocks}(h)$ digits, and each digit is additively shared modulo $n^4$ into $\mathrm{shares}(h)$ one-hot groups of $n^4$ bits. A new conjunction consists of an old conjunction together with, for each of its literals, a slot and a share pattern whose sums are the digits of that literal's label. Uniqueness on the promise is preserved, and the number of bits is $\theta_j\,\mathrm{blocks}(h)\,\mathrm{shares}(h)\,n^4$.

For the degree, suppose a polynomial $P$ of degree $D<n^{j+1}$ is bounded by one on all new inputs of weight at most $\theta_{j+1}$ and has margin $1/3$ on the legal ones among them. Average over uniform placements of the true variables into slots. For each digit $s$, use the signed measure $\mu_s$ given by the uniform sharing of $s$ plus a correction of mass zero and $\ell_1$ norm at most $2\delta$, where $\delta=n^{-(h+5)}$. A Hahn--Banach argument chooses the corrections so that all moments through degree $3n$ are independent of $s$. Thus a monomial can depend on a digit only if it spends more than $3n$ degrees there. After symmetrization the average is a polynomial of degree at most $D/(3n)$ in the old variables.

To bound the change in the average, fix a placement and expand the product of the signed measures according to the set of corrected digit rows. If more than $D$ rows are corrected, each monomial of $P$ misses at least one of them, so its contribution vanishes by zero mass. Write $R=\theta_j\mathrm{blocks}(h)$ and $T=\mathrm{shares}(h)$. In every remaining summand each uncorrected row has weight $T$ and each corrected row has weight at most $Tn^4$. The total weight is therefore at most
\[
 RT+DTn^4\le RT+\theta_j T=\theta_{j+1},
\]
since $j+1\le h$ and $D<n^{j+1}$. We may now use $|P|\le1$. Summing the absolute contributions of nonempty correction sets gives at most $(1+2\delta)^R-1\le1/32$, since $128R\delta\le1$. The uncorrected average preserves the legal margin. Dividing the corrected average by $33/32$ leaves margin $29/99$ with values bounded by one, and applying the odd cubic $(3t-t^3)/2$ restores margin $1/3$ at three times the degree. By hardness of the old list $n^j\le3\cdot D/(3n)=D/n$, contradicting $D<n^{j+1}$.

After $h$ steps the list is $(\theta_h,n^h)$-hard on at most $n^{h+9}$ bits, with width $w$ and size at most $N^c$ for an explicit recursively defined $c=c(h)$. Padding to $N$ bits completes the proof.
\end{proof}

\subsection*{Linear degree with growing width}
We now encode a whole slot label at once. The key to the weight bound is to use more than the zero mass of each signed correction: a correction contributes nothing until a monomial spends a constant fraction of the slot's groups on it. The additive shares above also have label-independent marginals on proper subsets of the shares; here we use this kind of cancellation \emph{before} bounding the weight of inputs needed for a product of corrections.

\begin{thmlinear}
For every sufficiently large integer $N$ there is an explicit list on exactly $N$ bits of $2^{O(w)}$ colored conjunctions of $w=\exp(O((\log\log N)^2))$ positive literals each. On the promise that exactly one list entry is true, its color $F_N$ satisfies
\[
 b(F_N)>2^{-68}N.
\]
The signed sum is exact on the promise and has degree at most $w$. For each sign $\sigma$, the OR $F_{N,\sigma}$ of the terms of that color extends $\mathbf 1[F_N=\sigma]$ to a total monotone function with $\deg_{1/3}(F_{N,\sigma})=\Omega(N)$. Both ORs have polynomial-size monotone circuits of depth $O(\log\log N)$ with unbounded fan-in. The circuits are constructible in polynomial time in $N$; any indexed list entry can be generated in polynomial time in $N$.
Even with no bound outside the promise, strict sign degree is at least $2w/11$, and approximation at any fixed error below one requires degree at least $w/2$ for sufficiently large $N$. We prove these assertions separately below.
\end{thmlinear}

\begin{proof}
Use $0,1$ coordinates $x_i=(1+z_i)/2$, which preserve degree in both directions. We first give one step of the construction with free parameters, then choose them for each $N$.

\medskip\noindent\textbf{Encoding a label.}
Take positive integers $m,k$ with $4\mid k$ and $k\ge128m$. Choose an $m\times k$ binary matrix $H$ with
\[
 |vH|\ge k/4\qquad(0\ne v\in\mathbb F_2^m),
\]
where bars count ones. Give each nonzero $v$ weight one. For a proposed column $x$, triple the weights with $v\cdot x=0$ and leave the others unchanged. Choose a column minimizing the resulting total, then apply its update. Break ties by the least binary index of the sign word (a positive sign is stored as one and encodes a zero matrix entry, with row zero least significant). Each parity is balanced over the candidate columns, so the average new total is twice the old one. After $k$ steps,
\[
 3^{k-|vH|}\le \sum_{u\ne0}3^{k-|uH|}\le 2^k(2^m-1)<3^{3k/4},
\]
since $m\le k/128$ and $2^{129}<3^{96}$. This proves the distance bound and full row rank. Scoring all columns and updating once at each step takes $k(2^m+1)(2^m-1)$ parity evaluations, with integers of $O(m+k)$ bits.

\medskip\noindent\textbf{Choosing all columns in two passes per step.}
We can avoid the quadratic scan over pairs of masks and candidates without changing a single tie. Write $W_t(v)$ for the weights after $t$ steps, including $W_t(0)=3^t$ for the moment, and put $\chi_v(y)=(-1)^{v\cdot y}$. Start a table $A_0(y)=[y=0]$. Choose $x$ minimizing $A_t(x)$ with the same sign-word tie rule, then write a fresh row
\[
 A_{t+1}(y)=2A_t(y)+A_t(y+x).
\]
Indeed $2^m A_t(y)=\sum_v W_t(v)\chi_v(y)$: this holds initially by character orthogonality, and multiplying each weight by $2+\chi_v(x)$ gives the update. The original score at $y$ differs from $2^m A_t(y)$ by $2\sum_{v\ne0} W_t(v)-3^t$, independent of $y$. In the stored sign indices the initial nonzero entry is the all-ones word and translation is the complement of XOR on exactly $m$ bits.

Each entry lies between zero and $3^t$. Including the final update, there are $k2^m$ candidate visits and $k2^m$ updates, each using $O(k)$ bit operations with random access. Two rows suffice. This computes $H$ in $O(k^2 2^m)$ bit operations, with no transform or signed arithmetic in the implementation.

Let $q\ge32$ be even and $\beta:[q]\to\mathbb F_2$ mark the second half of $[q]$. A slot has $k$ groups of $q$ bits. For $a\in[q]^k$ put $s(a)=H(\beta(a_i))_{i=1}^k$, using a column vector. Under $\mu$ choose $a$ uniformly and in each group $i$ put a single one at $a_i$. The syndrome $s(a)$ is uniform; write $\mu_s$ for the conditional law given $s(a)=s$. These laws agree with $\mu$ on polynomials of degree below $k/4$. Indeed,
\[
 2^m\mathbf 1[s(a)=s]=\sum_{v\in\mathbb F_2^m}(-1)^{v\cdot s}
 \prod_i(-1)^{(vH)_i\beta(a_i)}.
\]
For a monomial touching fewer than $k/4$ groups, each nonconstant character has a factor of mean zero in an untouched group.

\medskip\noindent\textbf{Correcting the moments.}
For each integer $D\ge k/4$ and each $s$ we claim there is a signed measure $u_s$ on the full slot cube satisfying
\[
\begin{aligned}
 \|u_s\|_1&\le\delta:=2^m16^{-k/8}\exp(3D\sqrt{16/q}),\\
 \langle\mu_s+u_s,P\rangle&=\langle\mu,P\rangle &&(\deg P\le D),\\
 \langle u_s,P\rangle&=0 &&(\deg P<k/4).
\end{aligned}
\]
To see this, independently turn on each unplanted bit with probability $p$, obtaining laws $\mu_{s,p}$ and $\mu_p$. Planting one specified bit changes the density relative to product Bernoulli-$p$ by a factor $x_{ia}/p$. Thus for $0<p<1$ the difference of the two densities is
\[
 \sum_{v\ne0}(-1)^{v\cdot s}\prod_{i=1}^k
 \left(\frac1{qp}\sum_{a=1}^q(-1)^{(vH)_i\beta(a)}x_{ia}\right).
\]
Under the product law a factor with $(vH)_i=0$ is nonnegative of mean one. Otherwise it has mean zero and second moment $(1-p)/(qp)$ by balance and independence. By Cauchy--Schwarz and independence between groups, for $a_0=16/q\le p\le1$,
\[
 \|\mu_{s,p}-\mu_p\|_1\le 2^m(qp)^{-k/8}\le2^m16^{-k/8},
\]
including $p=1$ by continuity.

For $P$ of degree at most $D$ bounded by one on the slot cube, the expectation difference is a polynomial in $p$ of degree at most $D$: condition on the planted bits and average each multilinear monomial. Extrapolating from $[a_0,1]$ to zero costs a factor at most
\[
 T_D\left(\frac{1+a_0}{1-a_0}\right)
 \le \exp(3D\sqrt{a_0}).
\]
Indeed, after rescaling the interval to $[-1,1]$ and reflecting, a polynomial of norm at most one cannot exceed $T_D$ in absolute value at a point beyond one. Otherwise scale the polynomial down to agree with $T_D$ there: their difference has that root and a root between each consecutive pair of the $D+1$ alternating extrema. For the inequality use $T_D(\cosh t)=\cosh(Dt)$ and
$2\operatorname{arctanh}\sqrt{a_0}\le2\sqrt{a_0}(1+a_0/(3(1-a_0)))\le3\sqrt{a_0}$ by the power series and $a_0\le1/2$.
Thus the functional $\mu-\mu_s$ on degree-$D$ cube functions has sup-dual norm at most $\delta$. Extend it by Hahn--Banach with that bound and take its representing vector $u_s$. The last identity follows from the uncorrected low moments.

\medskip\noindent\textbf{Transferring sparse hardness.}
Use $(\theta,d)$-hardness as in Theorem~2$'$, with positive integer parameters; a weight bound above the dimension simply includes the whole cube. Suppose the old list uses $I$ bits with $I+1\le2^m$. Give each bit its zero-based address as its $m$-bit label $s_i$, and assign the first unused label $I$ to the dummy $\bot$. The transfer needs only distinct labels. This choice matters for the affine structure below: reserving zero instead and adding one to each real address can introduce carries and changes the promise. Use $\theta$ slots. Replace each occurrence of literal $x_i$ by a choice of a slot $r$ and $a\in[q]^k$ with $s(a)=s_i$, contributing
\[
 \bigwedge_{\ell=1}^k x_{r,\ell,a_\ell}.
\]
List all simultaneous choices for each old conjunction with its original color. For any old input of weight at most $\theta$, pack each true variable into a different slot and fill the rest with dummies. Independently encode the labels by their $\mu_s$. On every such encoding, each old true literal has exactly one matching choice and each false literal has none. Thus matching list indices correspond bijectively, even with repeated literals or syntactically coincident expansions. We do not deduplicate the list.

For $3\mid D$, let $d'=dD/3$. We claim that the new list is $(\theta',d')$-hard provided
\[
 \theta'\ge k\theta+4qd',\qquad (1+\delta)^\theta-1\le1/32.
\]
Suppose a polynomial $P$ of degree $L<d'$ violates this. Shuffle the packed labels uniformly over slots and average $P$ against the product of the signed laws $\mu_s+u_s$ for these labels.

On the old inputs of weight at most $\theta$ this average agrees with a polynomial $A$ of degree at most $\lfloor L/D\rfloor$. Indeed, for a monomial only slots of individual degree greater than $D$ can retain label dependence. For the $r\le\lfloor L/D\rfloor$ such slots one averages a product of $r$ label functions over ordered draws of distinct \emph{positions} from the packed slots. For a single function $f$ the unrestricted sum is
\[
 \theta f(s_{\bot})+\sum_{i=1}^I x_i(f(s_i)-f(s_{\bot})).
\]
Inclusion--exclusion on pairwise coincidences of positions gives products of at most $r$ such linear sums, multiplying the functions within each class forced equal. Divide by the number $(\theta)_r$ of ordered draws, nonzero since $r\le\theta$. This works with repeated dummies and also for $r=0$.

For a fixed shuffle expand the product according to the subset $S$ of slots using $u_s$. If $|S|k/4>L$, each monomial has degree below $k/4$ in some corrected slot, so the entire summand vanishes. For every remaining summand its support has weight at most
\[
 k\theta+|S|kq\le k\theta+4Lq\le\theta'.
\]
Only now use the sparse bound on $P$: each such summand has absolute value at most $\delta^{|S|}$. Hence $A$ differs from the base probability average by at most $(1+\delta)^\theta-1\le1/32$. It is bounded by $33/32$ on the old sparse cube and has margin at least $1/3-1/32$ on its legal part. Dividing by $33/32$ gives margin $29/99>1/4$. The odd cubic $V(t)=(3t-t^3)/2$ is increasing on $[-1,1]$, fixes the endpoints and has $V(1/4)=47/128>1/3$. Applying it contradicts old hardness since $3\lfloor L/D\rfloor<d$.

\medskip\noindent\textbf{Choosing the stages for every large $N$.}
Set
\[
 m=\lceil8\log_2 N\rceil,\qquad k=2^{\lceil\log_2(128m)\rceil},\qquad
 Q_0=2^{32},\qquad B=\left\lfloor\log_2\frac{N}{8Q_0^2}\right\rfloor .
\]
Choose integers $t_1,\ldots,t_h$ such that
\[
 t_j\ge4,\quad t_h=4,\quad 2t_{j-1}\le3t_j-1\ (2\le j\le h),
 \qquad h\log_2 k+\sum_j t_j=B.
\]
For each tentative length the coordinatewise maximum is given backwards by $t_h=4$, $t_{j-1}=\lfloor(3t_j-1)/2\rfloor$. Take the least positive length whose maximum gives at least $B$ on the left of the last equality. The backwards map is at least $5t/4$ for integers $t\ge4$, so $h=O(\log\log N)$. The minimum $h(\log_2 k+4)$ is then at most $B$ for large $N$. Starting with all fours, increase $t_{h-1},t_{h-2},\ldots,t_1$ in order, each up to its allowed maximum, stopping as soon as equality holds. Each unit increase respects the constraints and the process reaches the maximum if not stopped earlier.

Start with the two oppositely colored literals on two bits, hard for $\theta_0=d_0=1$ since a constant cannot have both required signs. At step $j$ put
\[
 q_j=2^{2(t_j+12)},\quad D_j=3k\,2^{t_j},\quad
 d_j=k\,2^{t_j}d_{j-1},\quad \theta_j=8q_jd_j.
\]
The new dimension is $I_j=kq_j\theta_{j-1}$. For $j\ge2$,
\[
 \frac{k\theta_{j-1}}{q_jd_j}=8\cdot2^{2t_{j-1}-3t_j}\le4;
\]
for $j=1$ the ratio is $2^{-3t_1-24}$. This gives the required weight bound. Also $d_j\le d_h=2^B\le N$, $q_j\le2^{24}N^2$, so $\theta_j\le2^{27}N^3$ and $I_j\le2^{51}kN^5\le N^6$ eventually. Thus labels suffice at every stage, and
\[
 \delta_j\le 2^m16^{-k/8}\exp(36k/4096)\le 2^{-61m}\le N^{-20}
\]
by $k\ge128m$. The accumulated error at each step is at most $\exp(N^{-14})-1<1/32$. The transfer therefore gives $(\theta_h,d_h)$-hardness. Since $q_h=Q_0$,
\[
 I_h\le4Q_0^2d_h\le N/2,\qquad d_h>N/(16Q_0^2)=2^{-68}N .
\]
Pad with unused bits to exactly $N$. A global approximant restricts at zero padding to one satisfying the last sparse conditions, proving the lower bound.

\medskip\noindent\textbf{List and circuit costs.}
The width is $w=k^h=\exp(O((\log\log N)^2))$. Each literal at step $j$ has exactly $\theta_{j-1}q_j^k/2^m$ choices by uniformity of the syndrome. Thus the final list length $M_h$ satisfies
\[
 \log_2 M_h=1+\sum_{j=1}^h k^{j-1}
 (\log_2\theta_{j-1}+k\log_2 q_j-m)=O(w).
\]
Indeed $\log_2\theta_{j-1}=O(k)$ and $t_j\le4(3/2)^{h-j}$; after division by $k^h$ the sums are bounded by geometric series of ratios $1/k$ and $3/(2k)$. The last step alone contributes $\Omega(w)$.

Tabulate the $2^k$ binary patterns $b$ in increasing numerical order, appending each to the bucket for $Hb$. Every bucket has $2^{k-m}$ entries. Reuse these buckets at all stages. Start with the seed bit as the most significant part of the index. At stage $j$ append a block of $k^{j-1}$ digits of radix
$\theta_{j-1}2^{k-m}(q_j/2)^k$, with the first old occurrence least significant within the block. Each digit selects a slot, a pattern in the bucket for the current literal's label $s_i$, and one of the $q_j/2$ symbols of each specified bit. Replace the occurrence by the resulting $k$ literals in group order. This indexes the retained terms bijectively, with multiplicity, without scanning rejected candidates.

The last radix is at least $(q_h/2)^k=2^{31k}$, so $M_h\ge2^{31w}$. The index has $O(w)$ bits. Storing each intermediate vector once takes $\sum_{j=1}^h k^j\le2w$ literal writes after the seed. Integer division and remainders on the index take polynomial time in $w$ per digit. The schedule uses integer and power-of-two comparisons, and both the greedy construction and the bucket table take polynomial time in $N$ since $2^m,2^k=N^{O(1)}$. As $w=N^{o(1)}$, this gives polynomial time per indexed term, not for printing the whole list.

\medskip\noindent\textbf{Reading one literal.}
The color and the address at any specified position require only
\[
  1+\sum_{j=1}^h\bigl(\log_2\theta_{j-1}+k-m+\log_2(q_j/2)\bigr)
  = O(\log N\log\log N)
\]
nonadaptive probes of the binary \emph{index}. Indeed, the position fixes a path of group numbers from the seed. Read the seed and, on each edge, the parent's slot and pattern rank and just the chosen child's within-half digit. In the occurrence digit the within-half fields are least significant, in increasing group order, followed by the rank and then the slot. All field widths are fixed since the radices are powers of two. The previous address determines which syndrome bucket to use, not which index bits to read. One lookup in that bucket gives the required half bit and hence the next address. Each summand is $O(\log N)$ by the stage budget. This counts index probes, not preprocessing or table access.

\medskip\noindent\textbf{A compact directory.}
In fact the $2^k$ patterns need not be stored. Let $B(s,r)$ be the word of zero-based rank $r$ in bucket $s$, in the very same numerical order as above. Then
\[
 B(s\oplus s',r\oplus r')=B(s,r)\oplus B(s',r').
\]
To see this, consider any equal-length lists of distinct $k$-bit words in increasing order, indexed by binary labels, for which the XOR of words in lists $s,s'$ belongs to list $s\oplus s'$. Induct on $k$, with the zero-bit case immediate. If list zero contains the word $1$, every list consists of consecutive pairs $2u,2u+1$. Delete the low bit and keep one copy per pair. The resulting lists satisfy the same closure condition, and the deleted bit is the low bit of the rank. Otherwise deletion is injective within every list: a collision would give $1$ in list zero. Apply induction to the projected lists. Closure puts the original XOR in the required list, and injectivity there identifies it from its projection. This proves the identity whenever the three ranks are in range. For the syndrome lists, closure follows from linearity and the length is a power of two.

Thus $B$ is a linear bijection on $k$ bits. Saving its values on the $m$ label and $k-m$ rank unit vectors takes $k^2$ bits for all stages together. The original scan can retain just these entries. Equivalently, eliminate the columns of $H$ from least to most significant, keeping each independent column. The remaining coordinates, in increasing significance, are the rank bits: at the highest coordinate where two solutions differ, the column must depend on lower ones. Hence the free bits determine order, and solving for the pivot bits gives this same directory.

\medskip\noindent\textbf{The high bits are the rank.}
In fact the greedy rule makes elimination unnecessary. Put $M=2^m-1$. In sign-word numbering the first $m$ choices are $0$ followed by $2^i$ for $0\le i<m-1$. Indeed after the first choice the positive entries of $A$ are at $0,M$. After $t+1$ choices, $0\le t<m$, the support consists of the indices below $2^t$ and their $m$-bit complements. If $t+1<m$ the first missing index is $2^t$. The update takes the union with the translate by its complement, doubling both intervals. This proves the assertion by induction.

Thus in binary matrix notation $H=[P\mid R]$ with $P$ consisting of the all-ones column followed by that column plus $e_i$ for $0\le i<m-1$. To solve $Pu=s$, set $u_0=s_{m-1}$ initially. For every $i<m-1$ set $u_{i+1}=s_i\oplus s_{m-1}$ and toggle $u_0$ if that bit is one. Each toggle pair contributes exactly $e_i$. This proves invertibility, also for $m=1$. In increasing numerical order,
\[
 B(s,r)=2^m r+\operatorname{val}\bigl(P^{-1}(s\oplus Rr)\bigr),
\]
where the matrix acts on the binary digits of $r$. Each high-bit block has exactly one word of the desired label. Hence only the $m k$ low-row bits $[P^{-1}\mid P^{-1}R]$ need be stored. After choosing $H$, these take $O(mk)$ bit operations by the toggle rule, with the remaining output bits wired directly from the rank.

\medskip\noindent\textbf{Constructing the directory without scanning the patterns.}
For a general full-rank $H$ without this initial basis there is also an elementary implementation using just counts. Given the columns $H_j$ in increasing significance, let $C_j(s)$ count the words on the low $j$ bits of syndrome $s$. Then
\[
 C_0(s)=[s=0],\qquad C_{j+1}(s)=C_j(s)+C_j(s\oplus H_j).
\]
The first term counts precisely the initial interval of ranks with high bit zero. To unrank, descend from $j+1$ to $j$: if $r<C_j(s)$, output a zero and continue unchanged. Otherwise output a one, subtract $C_j(s)$ and replace $s$ by $s\oplus H_j$. This also works when one of the two intervals is empty. Thus the algorithm returns the same numerical word, not just another representative of the syndrome.

Store all $(k+1)2^m$ counts once, in at most $k+1$ bits each. This takes $k2^m$ additions. Unranking the $k$ unit columns takes $k^2$ descending steps in all. After the greedy choice of $H$, this amounts to $O(k^2 2^m+k^3)$ bit operations with random access to the rows: the addresses, additions, comparisons and subtractions use $O(k)$ bits each. Discard the counts once the directory is built. Unlike elimination this method is exponential in $m$, but it avoids the much larger $2^k$ scan and gives a direct check on the order.

Together the two passes per greedy step and the prefix counts give $O(k^2 2^m+k^3)$ bit operations from the parameters to the directory. Pad each cell to a power-of-two stride so row and column indices concatenate without a multiplication. Since $2^m<2N^8$ and $128m\le k<256m$, the cost is $O(N^8\log^2 N)$. For the greedy matrix the direct inverse instead skips the counts and keeps just $mk$ bits.

\medskip\noindent\textbf{Shared bit expansion.}
With the directory available, a fixed wiring for $N$ generates the \emph{whole} ordered term with at most $2wk$ two-input ANDs and $2wk$ two-input XORs. Keep each previous vector of addresses once. For each new occurrence take the dot product of the corresponding row of the directory with the parent's zero-padded address and the pattern rank. Starting at zero uses $k$ ANDs and $k$ XORs even counting zero coefficients. The low symbol bits come straight from the index, followed in increasing significance by the dot product, the fixed group number and the slot field. These are wires, as is the color. Thus the number of AND--XOR pairs is exactly $k\sum_{j=1}^h k^j$ for this implementation. This counts the data operations, not construction of the matrix or the wiring.

\medskip\noindent\textbf{From a fresh sweep to one ordered term.}
Charge a random-access word operation, including a transfer, $2k+1$ bit units and a binary AND or XOR one unit. Put $S=2^m$. Allow four word operations per initial cell, six per candidate, eight per updated cell, eight more per round and eight per directory column. In the scan, cache the incumbent value and replace it only on strict improvement. In the update, the shift and addition fit the word since their nonnegative result is at most $3^k$. The compact inverse adds $2k(m-1)$ XORs. Thus the combined charge is
\[
 (2k+1)[4S+k(14S+16)]+2k(m-1)+2k\sum_{j=1}^h k^j
 \le 128k^2S+4wk
 \le 2^{31}N^8(\lfloor\log_2 N\rfloor+1)^2 .
\]
Here $m\le k\le2048(\lfloor\log_2 N\rfloor+1)$ and $w\le N$. The schedule and wiring are fixed for $N$. Field extraction, packing, fan-out and the identity rows are wires. The charge does not include synthesizing the wiring or serializing the output.

\medskip\noindent\textbf{Parallel decoding.}
For each fixed position, any fixed Boolean predicate of its address has a polynomial-size depth-three formula on the index, with negations only at the inputs. The color is already the leading bit. The point is that the only part of the new address not given by its slot, group and within-half digit is \emph{one bit}: the half chosen by the lookup.

Guess all $h$ half bits. Check the first against the seed and the first rank. Each later check reconstructs the previous address from the preceding guess, slot and within-half digit, then uses the current rank to check the next guess. Finally test the predicate on the last reconstructed address. Exactly one history passes the transition checks, by induction from the seed. Each of the $h+1$ tests now depends on at most $K=2064\lfloor\log_2 N\rfloor$ fixed bits: replacing a stage's rank by the next rank does not change its width. For each failing local assignment form a clause excluding it. Take the AND of all these clauses for a history and the OR over histories. There are at most $2^h(h+1)2^K\le N^{2066}$ clauses, each of length at most $K$, since $h+1\le 2^h\le N$. Thus even separate copies for all address bits at all $w$ positions have polynomial total size. This is a nonuniform bound; the clauses encode the lookup tables.

The signed sum is exact by uniqueness. For either sign $\sigma$, let $p$ approximate the total OR $F_{N,\sigma}$ to error $1/3$. Put $z=3\sigma(2p-1)/4$. Then $|z|\le5/4$ everywhere and $F_N z\ge1/4$ on the promise. One cubic suffices: $|V(z)|\le1$ by oddness and $1-V(z)=(1-z)^2(2+z)/2$, and on $[1/4,5/4]$ the minimum of $V$ is $V(1/4)=47/128>1/3$. Hence
\[
 \deg_{1/3}(F_{N,\sigma})\ge b(F_N)/3.
\]
This works for any total extension of either color indicator. No quadratic in the centered input $\sigma(2p-1)$ works uniformly: its odd part would be $cx$ with $c\ge1$ by the margins at $\pm1/3$ and $c\le3/5$ by boundedness at $\pm5/3$.

In fact the factor three is sharp for the general comparison, even on a total monotone function. Five-bit majority has ordinary error-$1/3$ degree one: take $1/2+\sum_i z_i/6$ on signed inputs $z_i=2x_i-1$, and no constant works. If a quadratic met the bounded sign conditions, its odd part would be linear, still bounded by one and at least $1/3$ on each cyclic shift of $(1,1,1,-1,-1)$. These five shifts sum to the all-ones vector, forcing value at least $5/3$ there. This proves sharpness for general extensions, not necessarily for the particular colored lists above.

To compute the two ORs, at each step substitute for each old input $i$ the monotone circuit
\[
 \bigvee_{\substack{r\in[\theta_{j-1}],\ b\in\{0,1\}^k\\ Hb=s_i}}
 \ \bigwedge_{\ell=1}^k\
 \bigvee_{\substack{a\in[q_j]\\ \beta(a)=b_\ell}} x_{r,\ell,a}.
\]
Distributivity gives precisely the expanded ORs on the whole cube. Share the inner ORs and each old input's replacement across all occurrences. With $I_0=2$ this adds at most $O(I_j+I_{j-1}\theta_{j-1} k2^k)$ wires and three layers per step. To print even the dense adjacency matrices, number each layer by the displayed tuples, using the numerical order of the binary patterns. An input address determines its slot, group and half; a pattern specifies one half per group in its slot; its syndrome selects the old label. Thus each matrix entry needs only address arithmetic and a bit or syndrome lookup after preprocessing. Since $2^k=N^{O(1)}$, the circuits have the asserted size, construction time and depth.
\end{proof}

Write $Q(f)$ for quantum query complexity at error $1/3$. We use a finite complex register with a fixed basis start, input-independent unitaries, bit queries (with an idle address allowed) and a final basis measurement with Boolean labels. For either color $\sigma$ and \emph{any} extension $G$ of its indicator,
\[
  2^{-69}N<Q(F_N)\le Q(G)\le N.
\]
Indeed, after $T$ queries each amplitude has degree at most $T$: a query selects between two amplitudes by a single input bit. The difference of the two output probabilities has degree at most $2T$, absolute value at most one everywhere by normalization, and signed margin at least $1/3$ on legal inputs. Thus $b(F_N)\le2Q(F_N)$. Relabeling the measurement for $G$ recovers $F_N$ on legal inputs, and reading all bits into fresh cells suffices for the upper bound. In particular both total monotone ORs have linear query complexity, without the factor three from scalar polynomial conversion.

\subsection*{What the addresses of a term reveal}
Here the input is a record from the list, not an assignment to the $N$ variables. Erase the color and keep the $w$ literal addresses in expansion order, with repetitions. A probe returns one entire address. It does not reveal the list index.

\begin{termview}
For the very list of Theorem~2$''$, the records are distinct. There are exactly $2^L$ records for an integer $31w\le L\le80w$, and the most significant index bit is the color. Put
\[
 D_*=(k/4)^h=w/4^h=w^{1-o(1)}.
\]
In binary, the ordered record is an injective affine function of the $L$ index bits. Let $T$ be the least number of fixed positions determining the color. Then $D_*\le T\le (7/11)^h w=o(w)$. One fixed bit per selected address suffices for the upper bound. On a uniform record every deterministic adaptive predictor making fewer than $T$ probes is correct exactly half the time. The signed color is orthogonal to every polynomial of degree below $T$ in arbitrary real features of individual addresses. Its strict sign degree and exact degree in address indicators are both $T$.
\end{termview}

\begin{proof}
All slot counts and digit radices are powers of two. The indexing above therefore splits $L$ independent fair bits into the seed and fixed-length fields, with no rejection. The last stage contributes at least $31w$ bits, and the candidate bound gives the upper limit. In each consecutive block of $k$ addresses read the slot and the $k$ symbols. Their half bits determine the syndrome and thus the old address. They also determine the pattern number in that bucket; the symbols give the within-half digits. Repeating recovers the entire index. This does not assert distinctness after sorting the addresses or collapsing repetitions.

At a fixed position, each new address concatenates the slot, a fixed group number, one bit of $B(s,r)$ and the within-half digit. All fields have dyadic ranges. The label $s$ is the preceding address padded with zeros. Starting from the seed, linearity of the directory therefore makes every address bit affine in the index.

Fix a set of positions. If it does not determine the color, two indices $x,y$ of opposite colors agree there. Translation by $x\oplus y$ preserves those positions on \emph{every} record by affineness and reverses the leading bit. Otherwise the color is an affine function on the projected image, since any three projected records and their bitwise XOR have the same relation among their colors. In particular every transcript on fewer than $T$ positions is balanced. This includes each leaf of an adaptive tree of depth below $T$. Every monomial of degree below $T$ in single-address features also depends on fewer than $T$ positions, so its signed sum vanishes. Strict sign agreement would give a positive sum. Conversely take a determining set of size $T$ and sum the indicators of its realized transcripts weighted by their signs. Each indicator is a product of $T$ single-address indicators, giving the matching exact upper bound.

Mark any inspected leaves of the expansion tree. Working upwards, mark a parent if at least $k/4$ children are marked. If the root stays unmarked there is a permutation of list indices reversing the color while preserving every inspected address. To see this, flip the seed and proceed downwards, keeping the addresses of marked nodes unchanged. At a marked parent copy its expansion digit. At any other parent keep its slot and within-half digits. Match patterns for the old and new parent labels bijectively, agreeing on the marked children. Such a matching exists: for each prescription on fewer than $k/4$ groups the two buckets have equal counts, by the character calculation above applied to binary patterns. Fix a matching for each label pair. Each step is invertible given the preceding choices, proving the permutation claim.

Marking the root requires at least $(k/4)^h$ leaves. Thus no smaller set determines the color, giving $T\ge D_*$. Finally $D_*^r\ge w^{r-1}$ whenever $4^r\le k$, and $k$ tends to infinity.

For the upper bound put $d=\lfloor4k/11\rfloor+1$. Every nonzero row combination of $H$ has weight at least $d$. Indeed if its weight were at most $4k/11$, its final greedy weight would be at least $3^{7k/11}>2^{k+m}$, since $k\ge128m$ and $3^{7\cdot128}>2^{129\cdot11}$. This exceeds the bound on the entire sum.

The top $\log_2 k$ bits of every parent address are zero: the address is below $N^6$, whereas $2^m\ge N^8$ and $k\le N$. Let $P$ be these rows. To read any other bit $i$, we may add any subset of $P$ to row $i$ without changing that bit on the labels in use. Write $a(v)$ for the weight of the sum of the rows in $v$. Across all subsets of $P\cup\{i\}$, each column is either zero throughout or one exactly half the time. Thus
\[
 \sum_{v\subseteq P}\bigl(a(v)+a(v\cup\{i\})\bigr)\le k^2,
 \qquad \sum_{v\subseteq P}a(v)\ge(k-1)d .
\]
Some translated row has weight at most $k-d$, by integrality and $d<k$. A padding bit itself needs no reads.

Start with bit zero of the seed. At each expansion the selected row sum recovers the requested parent bit by taking the parity of the half bits of at most $k-d$ children. The half bit is always bit $2t_j+23$ of the new address, numbered from zero. Repeat with this bit as the new target. All choices of positions are independent of the record, and the final cost is at most $(k-d)^h$. Finally $h$ tends to infinity: for bounded $h$ the backwards recurrence bounds $\sum_j t_j$ by a constant, so $h\log_2 k+\sum_j t_j$ could not reach $\lfloor\log_2 N\rfloor-67$.
\end{proof}

\medskip\noindent\textbf{Computing the threshold up to relative error.}
At a given position the group number is fixed. Call the half bit of its address the signal, and at the root call the seed the signal. At expansion $j$, hold the parent's slot at zero and allow its within-half digit and the new pattern rank to vary freely. At the root only the rank varies. Let $a_j$ be the smallest number of child positions whose signals determine the parent signal in this local experiment. This test compares pairs with arbitrary, possibly different, free fields. The answer is independent of the fixed group number and remains valid at any common slot: these fields cancel from the difference of the two addresses, and the pattern map is linear in the address and rank. Each $a_j$ can be found by enumerating the $2^k$ subsets and comparing local pairs, polynomial work in $N$ since every local field has $O(\log N)$ bits.

\begin{termprice}
Put $A=\prod_{j=1}^h a_j$ and $U=\prod_{j=1}^h(a_j+4)$. With all slots fixed to zero the signal histories have recovery threshold exactly $A$. For the actual records,
\[
 A\le T\le U,\qquad (k-16h)U\le kA.
\]
In particular $T=(1+O(h/k))A$. For each positive integer $q$ with $q+1\le\lfloor\log_2\log_2 N\rfloor$ we have $qU\le(q+1)A$.
\end{termprice}
\begin{proof}
With zero slots the low digits of siblings are independent choices, and so are the ranks chosen at distinct parents. A determining set at the previous level therefore lifts at cost $a_j$ per position. Conversely, call a parent heavy if at least $a_j$ children are inspected. If the heavy parents do not determine the seed, take two opposite histories agreeing there. At equal signals choose identical low digits and ranks. At each different signal there are fewer than $a_j$ inspections, so the definition supplies two choices agreeing on them; interchange the pair if necessary. These choices can all be made simultaneously, since the low digits at the previous level do not affect its signals. This contradicts recovery. Induction from one seed gives $A$. Every such history occurs in the actual list: choose its ranks in order, its low digits as needed at the next step, and the final low digits zero. Agreement of final signals then gives agreement of the complete inspected addresses. Hence $T\ge A$.

For the opposite direction the slot cannot be chosen separately at each child: it is shared by siblings. Maintain a set $S$ of signals determining the seed and representatives $C\subseteq S$ whose \emph{complete} addresses determine all slots needed at $S$, with $k|C|\le4|S|$. Start with the root alone and no representatives. Read the same optimal $a_j$ children of every member of $S$ and all $k$ children of each member of $C$. The latter signals give the representative addresses by the syndrome, hence the shared slots. Equality of those slots suffices for the local tests. Thus the new set has size at most $(a_j+4)|S|$. Keep one selected child per member of $S$ as the new representatives. Each reveals its siblings' common slot, and the new set has at least $a_j|S|\ge k|S|/4$ members by the equal bucket marginals. This proves the invariant and the upper bound.

Finally $a_j/(a_j+4)\ge1-16/k$, so multiplication gives $A/U\ge1-16h/k$. Write $n=\lfloor\log_2\log_2 N\rfloor$. Since $h\le1+4(n+1)$ and $k\ge128m\ge128\cdot 2^n\ge128n^2$ for $n\ge16$, we have $16h(q+1)\le k$ under the stated condition.
\end{proof}

\medskip\noindent\textbf{An exact computation.}
Instead of learning a shared slot, keep track of the parities that must cancel on it. A mask $v$ represents the character $\chi_v(x)=(-1)^{v\cdot x}$ of an $m$-bit address. For a leaf set $P_h(0)=0$ and $P_h(v)=1$ for $v\ne0$: a single probe gives every bit of one address. Work backwards. At expansion $j$ let $y_i(x,a)$ be child $i$'s address for parent label $x$ and draw $a$ (one slot, one pattern rank and $k$ low digits). Use the same formula even at labels which are never reached. Define
\[
 P_{j-1}(v)=\min_{v_1,\ldots,v_k}\sum_{i=1}^k P_j(v_i)
 \quad\text{subject to}\quad
 \prod_i\chi_{v_i}(y_i(x,a))=\epsilon\chi_v(x)
\]
for one fixed sign $\epsilon$ and \emph{all} $x,a$. An empty minimum is infinite.
\begin{termexact}
The root price is
\[
 T=\min_{v:\,\chi_v(1)=-1} P_0(v).
\]
Including construction of $H$, the tables can be computed in $O(N^8\log^2 N)$ random-access bit operations without generating the list of terms.
\end{termexact}
\begin{proof}
On any determining projection the seed is an affine function of the observed address bits: translate the affine image to a subspace and extend the resulting functional to a basis of the ambient space. Thus a product of characters on the selected addresses equals the signed color up to a constant sign. The converse is immediate. In particular the cost counts addresses, not individual bits in a parity.

At any level price such a global product by summing the current table entries. Group the factors by parent. Fix a history and vary just one parent's draw. It cannot affect the color, and no other parent's factors change, so this parent's product is independent of the draw at the resulting label $x_0$. This suffices even for unreachable labels. Indeed the product $R(x,a)$ for that parent satisfies
\[
 R(x,a)=R(x,b)R(x_0,b)R(x_0,a)
\]
for any draws $a,b$, by affine dependence of the addresses on label and draw. Consequently $R(x,a)$ is independent of $a$ everywhere and $R(0,b)R(x,b)$ is a character of $x$. This gives a feasible parent mask. Conversely each local choice expands a parent character, with the constant signs absorbed into the global sign. Costs add over disjoint child groups. Induction leaves one character distinguishing seed addresses zero and one, as stated.

To evaluate the minimum, write $z$ for the $k$ half bits of the selected pattern. The pairs $(x,\text{rank})$ run bijectively through the patterns with $x=Hz$. Thus the coefficient of child $i$'s half bit must be $(vH)_i$. Each child's low coefficients must vanish. The group bits are constant and the padding is zero, so their coefficients are unrestricted. The slot masks must sum to zero by XOR \emph{across} the children. These conditions are also sufficient.

Minimize $P_j$ by half coefficient $b$ and slot mask $s$, subject to the low zeros, obtaining $C_b(s)$. These two tables are the same for every child: the group number affects only the constant sign. Hence only $r=|vH|$ matters. Let $D_{b,0}$ be zero at zero and infinite elsewhere, and compute
\[
 D_{b,n+1}(s)=\min_u\{D_{b,n}(s\oplus u)+C_b(u)\},\qquad
 P_{j-1}(v)=\min_s\{D_{1,r}(s)+D_{0,k-r}(s)\}.
\]
Indeed $D_{b,n}$ prices a prescribed XOR among $n$ children of type $b$, and the two XORs must agree. This includes $r=0,k$ and the first expansion, where the slot has no bits.

Compute all $|vH|$ once by traversing the masks in Gray order and toggling one row at a time. This takes $O(k^2 2^m)$ bit operations even charging $O(k)$ per indexed bit. At each level two scans of the masks suffice to form the $C$ tables and assign prices from the $k+1$ answers. With $S=\theta_{j-1}$ slot masks, the recurrences use $O(kS^2)$ pairs of entries in total. Addresses and finite costs (at most $w$) use $O(k)$ bits. As above, we charge $O(k)$ to compute an address and transfer one contiguous padded cell. Thus the additional cost per level is $O(k2^m+k^2S^2)$ bit operations. Since $S=O(N^3)$, $2^m<2N^8$, $k=\Theta(\log N)$ and $h=O(\log\log N)$, this fits within the bound for constructing $H$.
\end{proof}

\medskip\noindent\textbf{When do the local prices multiply?}
At expansion $j$ call a parent mask admissible if it has coefficient one on the signal and zero on the low digit. At the root only bit zero is prescribed, to one. Let $w_j(s)$ be the least $|vH|$ among admissible masks with slot coefficients $s$; take just $s=0$ at the root. Put $M_j=\arg\min_s w_j(s)$.

In fact $a_j=\min_s w_j(s)$. An admissible mask reads the signal at a fixed slot by a parity on its $|vH|$ selected children, up to a fixed sign. Conversely, the allowed patterns for the local experiment form an affine space: the high bits of their syndrome are fixed, and the signal and low bits are free. If a projection determines the signal, it does so by a parity on those positions. This parity vanishes on $\ker H$ in the difference space, so equals $vH$ for some $v$. The free coordinates force exactly the stated coefficients. Thus the local prices need no enumeration of child subsets.

\begin{termcorrection}
Let $p$ count odd $a_j$ with $2\le j<h$. Then
\[
 1\le T/A\le\left(1+\frac{33}{16k}\right)^p,\qquad
 T=A\quad\Longleftrightarrow\quad
 0\in\operatorname{aff}_{\mathbb F_2} M_{j+1}
 \quad\text{for every such odd }a_j.
\]
In particular the equality test uses only the unweighted local minimizers.
\end{termcorrection}
\begin{proof}
Write $C_{j,b}$ for the two child tables above at expansion $j$. Put $c_j=\min_s C_{j,1}(s)$ and define the surcharge
\[
 e_j=\min\left\{\sum_{i=1}^n(C_{j,1}(s_i)-c_j):
     n\ \text{odd},\quad s_1\oplus\cdots\oplus s_n=0\right\}.
\]
The singleton zero is feasible. For every parent mask $v$, with $r=|vH|$, we claim
\[
 P_{j-1}(v)=F_j(r),\qquad F_j(r)=r c_j+(r\bmod 2)e_j.
\]
Prices are subadditive under XOR: multiply two witnessing products, combining their masks at each leaf and paying at most the sum of their costs. For $r>0$ absorb the masks of all children with half coefficient zero into one child with coefficient one. This preserves the total slot XOR and the low zeros. The other $r-1$ active children are unchanged, and the inactive children now cost zero. Thus it suffices to pay for $r$ active children. For even $r$ take identical pairs of a cheapest mask, including the empty choice for $r=0$. For odd $r$ the displayed price is a lower bound. A shortest collection attaining $e_j$ has independent augmented vectors $(s_i,1)$: any dependence removes an even zero-XOR subcollection without increasing cost. Hence its length is at most $m+1$, which fits since $r\ge d>m$. Fill the remaining places with cheapest pairs. This proves the claim.

At the leaves $c_h=1$ and $e_h=0$. Put $c_0=T$. If $e_j<c_j$ then $F_j$ is strictly increasing on the integers, so
\[
 c_{j-1}=F_j(a_j),\qquad
 C_{j-1,1}(s)=F_j(w_j(s))\quad(j\ge2).
\]
The first identity holds also at $j=1$. To propagate the strict inequality, the padding-row argument gives $d\le a_j\le w_j(0)\le k-d$ since it changes no slot coefficient. For $j\ge2$ use the singleton zero and the equal parity of $d$ and $k-d$ to obtain
\[
 e_{j-1}\le F_j(k-d)-F_j(d)=(k-2d)c_j,\qquad
 \frac{e_{j-1}}{c_{j-1}}\le\frac{k-2d}{d}<\frac34.
\]
This closes the induction. The first slot has no bits, so $e_1=0$. Each odd internal factor therefore increases the ratio by a multiplier at most $1+(k-2d)/d^2\le1+33/(16k)$, and the other factors leave it unchanged. Equality requires and suffices that each charged $e_j$ vanish. This means that some odd collection of minimizing slot masks has XOR zero. By strict monotonicity these masks comprise $M_{j+1}$, giving precisely the affine-span test.
\end{proof}

\begin{termbasis}
Keeping the schedule and address layout, a change of row basis preserves every $a_j$ and can force $T=A$. On the other hand, among matrices satisfying the same distance bound the order $h/k$ of the relative error cannot be improved in general.
\end{termbasis}
\begin{proof}
Number bits from least significant first. Admissibility means that the least set bit is the signal position $i$. Choose a minimizing mask in each such class for row $i$ of $R$, leaving other rows standard. Repeated positions use the same choice. The upper unitriangular map $v\mapsto vR$ permutes every class. With $H'=RH$ the pure signal mask now realizes every local minimum, so zero itself belongs to every minimizing slot set. The row space and distance are unchanged. Keep the address labels fixed: the new ordered directory is $B'(s,r)=B(R^{-1}s,r)$. The preprocessing bound still suffices by the row-weight scan and binary elimination. This changes the list and potentially the promise; it does not prove equality for the original greedy rule.

For the reverse example, for each distinct nonroot parent signal position $i$ designate the mask
\[
 u_i=e_i^{\rm std}+e_{i+1+\log_2 k}^{\rm std},
\]
where $e_i^{\rm std}$ is a unit vector. The second coordinate is the first slot bit, or padding when the slot is empty; it fits by the address bound. Complete these masks by the remaining unit vectors to a triangular basis. Choose their images under $H$ independently, with independent Bernoulli entries of mean $.39$ for designated images and $1/2$ otherwise.

With positive probability every designated weight is odd in $[.38k,.40k]$ and every other nonzero mask has weight at least $.42k$. Indeed each designated event has probability at least $(1-.22^k)/2-2\exp(-.0002k)\ge1/3$ eventually, by the parity identity and Hoeffding's inequality. Their intersection has probability at least $3^{-h}$. Every other nonzero combination has independent entries of mean at least $2(.39)(.61)=.4758$, so the probability of any failure there is at most $2^m\exp(-2(.0558)^2k)=\exp(-\Omega(k))$, since $k\ge128m$. This proves existence and gives the required distance.

At each expansion $j\ge2$ only its own designated mask can be a designated admissible mask. Thus $a_j$ is odd, and for $j\ge3$ the unique minimizing slot mask is nonzero. For $2\le j<h$ an odd zero-XOR collection must therefore include a nonminimizer. By the formula for $F_{j+1}$,
\[
 e_j\ge(.02k-1)c_{j+1},\qquad c_j\le(.40k+1)c_{j+1}.
\]
Each internal factor increases the ratio by at least $1+1/(10k)$ for large $k$, giving $T/A\ge(1+1/(10k))^{h-2}$. These matrices need not arise from greedy tie-breaking.
\end{proof}

\subsection*{Sign degree on legal assignments}
The ordered records need not themselves describe legal inputs. We select a sublist for which they do. This gives a lower bound even when there is no constraint at all outside the promise.

\begin{promview}
For the same $F_N$ and every $0\le\epsilon<1$,
\[
 (\lfloor 4k/11\rfloor+1)^h\le A\le\deg_\pm(F_N)\le u_\epsilon(F_N)\le u_0(F_N)\le w.
\]
Here $\deg_\pm$ asks only for a strictly correct sign, and $u_\epsilon$ for error at most $\epsilon$ on legal inputs with outputs in $\{-1,1\}$. Put
\[
 R=\lfloor N/(2k)\rfloor+2^{32}w=o(N).
\]
On the subpromise consisting of supports of terms routed by occurrence as below, the strict sign degree and the exact interpolation degree are both $A$. There is a fixed set of at most $R$ input bits such that \emph{every} setting of the remaining bits leaves sign degree at least $A$. In particular every polynomial of degree below $A$ has $F_N(x)p(x)\le0$ on at least $2^{N-R}$ legal inputs. Deleting fewer arbitrary inputs preserves the lower bound.
\end{promview}

\begin{proof}
At every stage assign the old occurrences distinct slots in occurrence order, leaving all pattern and within-half choices free. This is possible since $\theta_{j-1}\ge k^{j-1}$, with equality at the seed. Call the resulting terms routed. Their addresses within each term are distinct: the slot and group identify the position.

Set exactly the addresses of a routed term to one. We claim that it is the unique match in the \emph{full} list. This holds at the seed. For any competing match each sibling block uses just one slot, so all its groups match the same routed parent. The symbols recover the old literal by its syndrome. Thus the competitor's old term matches the old routed support and by induction equals the old routed term. Its old addresses are distinct, so each occurrence must use its designated slot. The symbols there force all remaining choices.

On routed supports each input bit is constant or depends on the address at just one fixed position, determined by its slot and group. Consider fewer than $A$ such positions. By the zero-slot product theorem there are two histories with opposite seeds and identical final signals at those positions. Set their final low digits to zero, so their complete addresses agree there. The histories themselves need not give legal assignments.

Instead translate every routed term by the XOR difference of the two histories, field by field on the seed, ranks and low digits. This is a permutation: all ranges are dyadic and the two histories use identical slots, so not a single routing slot changes. By affineness the address change at each position is exactly the XOR of the two history addresses. Thus the selected input bits are unchanged and the color reverses. The signed sum of each monomial of degree below $A$ vanishes on the routed supports, excluding strict sign agreement. Each $a_j$ is at least $\lfloor 4k/11\rfloor+1$ by the row distance. Error below one forces sign agreement, and the signed list gives the exact upper bound on the full promise.

For the matching upper bound on routed supports only, use a minimizing set of $a_j$ children at each expansion. Their signals determine the parent signal because its slot is fixed, even though its low digit is not. Recursing gives $A$ leaf signals determining the color. Each is linear in the input bits: sum the bits in its slot and group with coefficients $+1$ on the second half and $-1$ on the first. Exactly one bit there is set. Interpolating on these $A$ signs gives degree at most $A$.

In the last expansion reserve all bits of the $k^{h-1}$ designated slots, and group zero of every other slot. This costs at most $q_hw+q_h\theta_{h-1}$ bits, at most $R$ since $q_h=2^{32}$ and $2kq_h\theta_{h-1}\le N$. Here $k\to\infty$ and $w=N^{o(1)}$. Keep the routed support values on the reserve. Whatever the other bits, no undesignated slot can contribute a match: its group zero is empty. The same cancellation therefore holds in every restriction. Distinct settings outside the reserve give distinct failures. This counts failures, including zeros; it does not assert a constant error fraction.
\end{proof}

\begin{exactview}
Put $r=k/2$, $K=k^{h-1}$ and $M=(2^K-1)^r$. For the same list and every $0\le\epsilon<1/M$,
\[
  w/2\le u_\epsilon(F_N)\le w.
\]
Put $R'=\lfloor N/(2k)\rfloor+2^{33}w=o(N)$. A fixed reserve of at most $R'$ bits suffices for the lower bound under every fixing of the other bits. Every polynomial of degree below $w/2$ therefore has absolute error greater than $\epsilon$ on at least $2^{N-R'}$ legal inputs. The lower bound survives deletion of fewer inputs.
\end{exactview}

\begin{proof}
The signed list gives the upper bound. We first find a parity restriction on $k/2$ independent bits at the first expansion. The remaining expansions replace each of the two wires per group by a disjoint AND. We will average over the orientations of the wire pairs before taking a parity coefficient.

\medskip\noindent\textbf{Finding the parity.}
Put $d=\lfloor4k/11\rfloor+1$ as above. We claim there is a mask $v$ with $v_0=1$ and
\[
 k/2\le |vH|<2d.
\]
Write $W(v)=|vH|$. On the affine space $v_0=1$ the mean is at least $k/2$. Indeed no column of $H$ is zero: it would triple every positive weight in the greedy step, whereas a minimizing choice costs at most twice the total. Thus each output bit is balanced or constantly one.

On any affine subspace of at least sixteen masks, the mean is at most $k-15d/16\le 2k/3$. Subtract any fixed member: every other member now has weight at least $d$, yet the mean weight after subtraction is at most the old mean number of zeros, since varying columns are balanced and constant columns disappear.

Suppose the claimed interval is missed. Put $b=k/2-1$. Then $W(W-b)\ge(8k/11)(W-b)$ pointwise: either $W\le b$ or $W\ge2d$. If the mean is at least $b+a$, $a>0$, the upper bound gives
\[
 \mathbb E[W(W-b)]\ge(8k/11)a>(17/16)a\,\mathbb E W.
\]
Sum over the columns contributing to $W$. For some column, conditioning its output to be one raises the mean to at least $b+(17/16)a$. This retains an affine space of at least half the size. Starting with $a=1$, after $16\log_2 k$ steps we have $a\ge k$, a contradiction. There is room throughout since $m-1\ge16\log_2 k+4$ for large $N$.

Let $S$ be the support of $vH$. On patterns $z$ satisfying $Hz\in\{0,e_0\}$ the coordinates in $S$ are independent free bits. Otherwise a nonzero parity supported in $S$ vanishes on this space, so it is $uH$ for some $u_0=0$ by taking the row span of the constraints. Then $uH$ and $(u+v)H$ are nonzero disjoint words partitioning $S$, impossible since $|S|<2d$.

Extend $S$ to a maximal independent set of coordinates $D$ on this space. Every assignment on $D$ has exactly one completion: a nonzero kernel vector vanishing there would allow adding any coordinate in its support. Keep $k/2$ coordinates $J\subseteq S$ free, fixing the other coordinates in $D$ to zero. In the sole slot use one symbol per half per group, with all other bits zero. Enable just the specified half on $D$ and both halves outside it. Exactly one term matches, since its pattern must be the unique completion and every chosen half has just one symbol. Its color bit is $vHz$, the parity of the bits in $J$.

At each subsequent expansion give every live \emph{variable}, not every occurrence, its own slot. After $j\ge1$ stages there are $2k^j$ live variables, within the next slot budget $\theta_j=8q_jd_j$. For each such variable fix one word of its syndrome in its slot. Leave the $k$ bits named by that word free and set all other bits to zero. The old variable now reads the AND of these $k$ bits. Indeed, any matching block must use a populated slot and its sole available word. The syndrome recovers the old variable, and the word fixes every choice for that occurrence. Thus matches correspond bijectively to old matches, even for repeated occurrences and unrestricted competing terms.

\medskip\noindent\textbf{Cancelling illegal inputs.}
Each original wire now reads an AND of $K=k^{h-1}$ bits. For each orientation $y\in\{0,1\}^J$ set the block on half $y_i$ of group $i\in J$ to all ones and give the opposite block free bits $x_i\in\{0,1\}^K$. Use constant blocks elsewhere to realize the fixed choices. For an approximant let $p_y(x)$ denote the resulting polynomial and $s(y)$ the signed parity color. Form
\[
 Q(x)=2^{-|J|}\sum_y s(y)p_y(x).
\]
If any $x_i$ is all ones, flipping $y_i$ leaves the input unchanged and negates the sign. Thus $Q$ vanishes there without an error hypothesis. Otherwise the assignment is legal and $|Q-1|\le\epsilon$. Hence $Q$ approximates $\prod_{i\in J}(1-\mathrm{AND}_K(x_i))$ everywhere, without increasing degree.

Write $G$ for this product and $\chi$ for full parity on the $rK$ free bits, normalized by $\chi(\mathbf1)=1$. Then $\sum_x\chi(x)G(x)=(-1)^r$: each block deletes just the all-ones point from a zero sum. Since $Q-G$ vanishes off the support of $G$, the error contributes at most $M\epsilon<1$. Therefore $Q$ has degree at least $rK=w/2$. This argument does not give the same factor for strict signs or constant error.

Finally reserve every bit in the first $2k^{h-1}$ slots of the last stage (or the sole slot if $h=1$), and group zero everywhere else. This costs at most $2q_hw+q_h\theta_{h-1}\le R'$. In each outside fixing, set the reserved bits as in the embedding. The empty group prevents every other slot from contributing a match. Counting one error exceeding $\epsilon$ per fixing proves both remaining assertions.
\end{proof}

\medskip\noindent\textbf{Exact error on complementary pairs.}
Consider just the $r$ pairs of $K$-bit blocks, with exactly one full block per pair and output $s(y)$, where $y$ names the full blocks. At every degree and error budget, approximation on this promise is equivalent to approximating one on the support of $G$ by a polynomial vanishing identically off it. The forward map is the average above. Conversely, for a paired input $z$ let $z_{\bar y}$ select the block opposite $y_i$ in each pair. Given such a polynomial $Q$, use
\[
  \sum_y s(y) Q(z_{\bar y}).
\]
Only the correct orientation survives: a wrong choice selects a full block. This preserves degree and error without any boundedness requirement elsewhere.

In particular, the least error at degree at most $rK-1$ is exactly $1/M$. The lower bound was just proved. For equality take
\[
 Q(x)=G(x)\bigl(1-(-1)^r\chi(x)/M\bigr).
\]
Its top parity coefficient vanishes since $\chi^2=1$ and $\sum_xG(x)=M$. In the multilinear expansion this removes the only degree-$rK$ term. The inverse map attains the bound. This sharpness concerns the paired promise, not the full list.

\subsection*{Degree on the full promise}

The complementary pairs lose their half-width bound at a very small error. The full list does not. The difference is that a slot with an empty group cannot complete a word, even if its other groups contain many ones. We use these assignments rather than just the supports of terms.

\begin{slotview}
For the very same list of Theorem~2$''$, with no bound on illegal inputs,
\[
 \frac{2w}{11}\le\deg_\pm(F_N)\le u_\epsilon(F_N)\le w
 \quad(0\le\epsilon<1),\qquad
 u_\epsilon(F_N)\ge\frac w2
 \quad(0\le\epsilon<k^2/(k^2+1)).
\]
If $\ell=\log_2 k\le3t_1+27$, the strict sign lower bound improves to $w/2$, hence so does the approximation lower bound at every error below one.
Put $R_*=\lfloor N/(2k)\rfloor+2^{\lfloor3B/4\rfloor+32}w=o(N)$. One fixed set of at most $R_*$ bits gives both lower bounds under every fixing of the other bits. Below the respective degree thresholds there are at least $2^{N-R_*}$ legal failures: a wrong sign or zero in the first case, absolute error strictly above $\epsilon$ in the second. Both bounds survive fewer arbitrary deletions.
\end{slotview}

We first isolate the local calculation. A slot has $k\ge1$ groups of $b$ bits each. It is \emph{broken} if a group is empty and is a \emph{word} if each group has precisely one bit set. The gate on $s$ slots is negative if all are broken and positive if one is a word and all others are broken. There are no other legal inputs.

\begin{slotgate}
Suppose $0<a\le1/2$, $ba\ge2$, $\rho>1$ and
\[
 \frac{2a}{1-a}\le\frac{(\rho-1)^2}{2\rho}.
\]
For $s>1024k^2\rho^k$ the gate has strict sign degree, exact degree and approximation degree at every error below one all equal to $k$. Even for $s=1$ the approximation degree is $k$ at every nonnegative error $\delta$ with $\delta(1+\rho^k)<2$.
\end{slotgate}

\begin{proof}
The exact polynomial is twice the sum over slots of the product of group sizes, minus one. Here sizes count set bits.

\medskip\noindent\textbf{Extrapolation from broken slots.}
If $P$ has degree below $k$ and $|P|\le1$ on broken slots, its mean on uniform words has magnitude at most $\rho^k$. Indeed, for $a\le p\le1$ give each group the independent law
\[
 \mu_p=(1-1/(bp))\delta_0+(bp)^{-1}\operatorname{Bern}(p)^{\otimes b}.
\]
Its mass at zero is at least half. Writing $\nu_p=\mu_p-\delta_0$, the measure $\mu_p^{\otimes k}-\nu_p^{\otimes k}$ is nonnegative since $|\nu_p|\le\mu_p$ pointwise. It has mass one, is supported on broken slots and gives the same mean of $P$ as the product law: every monomial misses a group. Thus this mean is bounded by one in magnitude. It is a polynomial of degree below $k$ in $p$: a nonempty group monomial on $j$ distinct bits contributes $p^{j-1}/b$. At zero this gives exactly the uniform word moments. Rescale $[a,1]$ to $[-1,1]$. Zero maps to $-1-2a/(1-a)$, inside or on the ellipse of parameter $\rho$. The polynomial growth bound gives the claim: for a degree-$d$ polynomial $H$ bounded by one on $[-1,1]$, apply the maximum principle to $z^d H((z+z^{-1})/2)$ on the unit disk.

For one slot, a degree below $k$ approximant $P$ at positive error $\delta$ would make $(P+1)/\delta$ bounded by one on broken slots and strictly above $\rho^k$ on all words. Error zero follows by monotonicity.

\medskip\noindent\textbf{No margin needed with many slots.}
Negate a putative strict sign polynomial of degree below $k$ and normalize its maximum on all-broken tuples to one. Call the result $Q$ and a maximizing tuple $x$. For each slot $i$ there is a broken replacement decreasing $Q$ by at least $\rho^{-k}$ at $x$. Otherwise $\rho^k(1-Q)$, with just that slot varying, lies in $[0,1]$ on broken slots and exceeds $\rho^k$ on every word.

Choose these replacements independently with probability $p$. The mean is a polynomial of degree below $k$ in $p$, since each input bit depends on only one choice. It lies in $[0,1]$ throughout $[0,1]$, and its derivative at zero is at most $-s\rho^{-k}$. Markov's polynomial inequality on this interval gives $s\rho^{-k}\le2k^2$, a contradiction. The stated looser constant also follows from the disk estimate used in the formal proof.
\end{proof}

\medskip\noindent\textbf{Exact dependence on the number of slots.}
Put $D=\min(k,2s)$. For $b\ge1152D^2$ the strict sign degree is exactly $D$. Besides the degree-$k$ interpolant we have the strict separator
\[
 \frac12-\prod_{i=1}^s\sum_{g=1}^k
 \left(\sum_{j=1}^b x_{igj}-1\right)^2 .
\]
Each factor is at least one on a broken slot and zero on a word. This second polynomial need not interpolate.

Retain $r=\lceil D/2\rceil$ slots, fixing the rest to zero. Negate a putative separator of degree $d<D$ and apply the broken-slot laws independently with parameters $p_i$ and $a=2/b$. The mean $Q$ is positive on $[a,1]^r$ and negative with any one parameter zero and the rest in the interval: at zero use the uniform word moments. By the group moment formula, $Q$ is a sum of products of univariate factors in which each factor of positive degree $j$ costs at least $j+1$ input bits, with total cost at most $d$. In particular each product misses a coordinate. More generally a product of signed measures, the $i$th killing degrees below $j_i$, annihilates $Q$ if $\sum_{i:j_i>0}(j_i+1)>d$: every product has a factor killed by its measure.

Write $x^T$ for $x$ with the coordinates in $T$ set to $a$. Choose $x$ in the box maximizing
\[
 M=\sum_{T\subseteq[r]}8^{|T|}Q(x^T).
\]
The alternating face sum vanishes by the missing coordinate. Adding eight times this zero to $M$ gives $M\ge9Q(x)$, since all other coefficients remain nonnegative. Fix $i$, let $U=[r]\setminus\{i\}$, $N=r-1$, and write $f_T(u)=Q((x^T)_{i\leftarrow u})$ for $T\subseteq U$. By positivity and maximality,
\[
 \sum_{T\subseteq U}8^{|T|}|f_T(u)-f_T(a)|\le M\qquad(a\le u\le1):
\]
indeed, replacing the absolute value by $f_T(u)+8f_T(a)$ gives the face sum at $x_{i\leftarrow u}$.

\medskip\noindent\textbf{Lowering the section degree.}
Let $W_j=8^j/(j+1)$. For $0\le m<N$ put
\[
 c_m(T)=(-1)^{|T|}
 \sum_{\substack{L\subseteq T\\|L|\le m}}(-1)^{|L|}
 \sum_{\substack{V\subseteq L\\2|V|\le m}} W_{|V|},
 \qquad c_N(T)=W_{|T|}.
\]
The projected section $P_m(u)=\sum_{T\subseteq U}c_m(T)f_T(u)$ has degree at most $2m$. Indeed a product with degree above $2m$ at $i$ spends at least $2m+2$ bits there, so more than $m$ other factors are constant since $d<2r$. This is impossible at $m=N$; otherwise for each $L$ toggle a constant coordinate outside $L$ in the alternating sum over $T\supseteq L$.

For $j=|T|\le m<N$, subset inversion gives $c_m(T)=W_j$ if $2j\le m$, and zero otherwise. For $j>m$ use $W_v\le 2^{j+v}/(j+1)$ whenever $2v<j$, since $j+1\le(v+1)2^{j-2v}$. Summing absolute values gives at most $2^j4^j/(j+1)=W_j$, by assigning each element to $T\setminus L,L\setminus V,V$ with weights $1,1,2$. Thus for $m>0$,
\[
 |c_m(T)-c_{\lfloor m/2\rfloor}(T)|\le 4\cdot 8^j/m.
\]
For $j>m/2$ use twice the envelope; otherwise the change is at most $W_j$ and is zero unless $4j>m$.

\medskip\noindent\textbf{Extrapolating the differences.}
If $\deg q\le n$, $n\ge2$, $an^2\le1/16$ and $|q(u)-q(a)|\le B$ on $[a,1]$, then
$|q(0)-q(a)|\le8an^2B$. Indeed the divided difference is bounded by $B/(n^{-2}-a)$ on $[n^{-2},1]$. The ellipse estimate above with $\rho=1+2/(n-1)$ reaches zero and costs at most $\rho^{n-1}\le e^2<15/2$.
Apply this to $P_m-P_{\lfloor m/2\rfloor}$ with $n=2m$ and $B=4M/m$ by the face oscillation bound. Here $a(2N)^2\le1/16$. The cost is at most $128amM$; summing over successive halvings down to the constant $P_0$ gives $|P_N(0)-P_N(a)|\le256aNM$.

Write $P_{N,i}$ to restore the marked coordinate. Each $P_{N,i}(0)<0$ by the signs and positive terminal weights. Counting each nonempty face once per pinned coordinate gives
\[
 \tfrac89 M\le M-Q(x)=8\sum_i P_{N,i}(a)
 <2048ar(r-1)M\le\tfrac89 M,
\]
since $4r(r-1)\le D^2$. This contradiction includes $r=1$. The weighted estimate is formalized as \texttt{weighted\_impossible} and the gate theorem as \texttt{sharp\_gate} in the \texttt{Slot} development.

\medskip\noindent\textbf{Thresholds, even on two adjacent layers.}
Suppose each of the $s$ slots is either a word or broken. For $1\le t\le s$ let the answer be positive if at least $t$ slots are words. Put $u=s-t+1$ and $D_t=\min(k,2u)$. For $b\ge1152D_t^2$ the strict sign degree is exactly $D_t$, even if the only allowed word counts are $t-1$ and $t$.

Indeed, the sum of the products of group weights counts the words, giving a degree-$k$ test. Alternatively, if $z_i$ is the sum of squared deviations of the group weights from one in slot $i$, use
\[
 \tfrac12-\sum_{\substack{U\subseteq[s]\\|U|=u}}\prod_{i\in U}z_i .
\]
Every product vanishes when there are at least $t$ words; otherwise one product is at least one and the rest are nonnegative. This gives degree $2u$. For necessity, fill $t-1$ slots with fixed words and restrict the other $u$ slots to the original zero-versus-one gate. This restriction lands in the adjacent layers and has degree $D_t$ by the preceding result (\texttt{sharp\_threshold} and \texttt{sharp\_adjacent\_threshold}).

\medskip\noindent\textbf{Shared-pool slots with per-slot Boolean orientations.}
Give each group two binary halves of $b$ symbols each, so inputs lie on $\{0,1\}^{s\times k\times 2\times b}$. A slot is broken if some group is completely empty, and is a word with label $y\in\{0,1\}^k$ if every group has a unique set bit lying in half $y_g$. Assign each slot $i\in[s]$ an orientation promise $o_i$ on $\{0,1\}^k$ of strict sign degree $d_i$, sorted $d_1\ge\cdots\ge d_s\ge2$. On legal inputs, exactly one slot $i$ is a word with label $y\in\operatorname{dom}(o_i)$, every other slot is broken, and the output is $o_i(y)$. Put $D=\min(k,\max_i(d_i+2(i-1)))$. For $b\ge 10^9(s-1)^{13}$ (and for $s=2$, $b\ge 4096D^2$) the strict sign degree is exactly $D$ (\texttt{SharedPool.sharp\_sharedPool\_heterogeneous}, \texttt{sharp\_sharedPool\_homogeneous}, \texttt{sharp\_sharedPool\_two\_heterogeneous}).

For the upper bound, enumerating valid words gives degree $k$, while summing degree-$d_i$ separators lifted to slot $i$ multiplied by $\prod_{j<i}z_j$ with rapidly increasing weights gives $\max_i(d_i+2(i-1))$ (\texttt{SharedPool.sharedPool\_upper}). For the lower bound, restrict to a prefix attaining the maximum, pair each slot with moment-matching distributions below $d_i$ and scaled filtered clouds with parameter $c_j\in[1,C]$ and $t_j\in[a,1]$, maximize a three-point weighted face sum, and extrapolate $t_j\to0$ via \texttt{signed\_pin} and $c_j\to1$ via \texttt{line\_bound}. At degree one the formula fails at $b=1$: two slots with antipodal orientations admit strict sign degree at most $2<3=\min(k,1+2)$ for all $k\ge3$ (\texttt{SharedPool.counterexample\_d1}).

\begin{proof}[Proof of the full-promise theorem]
We use two elementary composition rules. An inner sign degree of at least $d>0$ multiplies both outer sign degree and outer $u_\epsilon$ by at least $d$, without changing the error. Indeed the two output classes admit probability laws matching all moments below $d$; otherwise strict separation of their finite moment hulls gives a lower-degree sign polynomial. Take independent conditional means over blocks. A monomial of degree $D$ depends after averaging on at most $\lfloor D/d\rfloor$ outer bits, and both strict signs and error bounds are preserved. The inner functions may differ. We also use the composition lemma at high precision proved below.

\medskip\noindent\textbf{Embedding.}
Start with the $2k$ wires of the first-stage parity construction above. Their sign degree is at least $k/2$: after substitution each wire reads at most one free bit, and parity is orthogonal to lower degrees. For a subsequent expansion, assign each old live variable a disjoint pool of $s$ slots. In each choose a fixed half pattern of its address syndrome, using $b$ distinct symbols in the chosen half of each group. Set all other bits to zero. On legal gate inputs a broken slot offers no word; a positive pool offers precisely one word for its own address. Thus every matching old term has precisely one extension, including when an address repeats. Conversely every competing match must use such words, so it projects to an old match. This argument imposes no routing restriction on competitors.

\medskip\noindent\textbf{The second stage.}
We cannot assume a large pool per variable here. There are at least $2k$ slots, so give each variable just one. For signs, enable one symbol in each of the two halves in each group as possible wires. Select exactly one of the two by a fresh bit per group. Allow the resulting pattern to have either the old address syndrome (true) or the first unused address syndrome (false). A false word cannot serve any old occurrence. The two uniform syndrome fibers match moments below $d=\lfloor4k/11\rfloor+1$: in the character expansion of a fiber indicator every nonconstant character has weight at least $d$. The two wires read affine functions of the same bit. Hence the degree after two stages is at least $(k/2)d\ge2k^2/11$.

When $\ell\le3t_1+27$, the actual first-stage budget $\theta_1=k\,2^{3t_1+27}$ is at least $k^2$. Give each of the $2k$ seed wires $k/2$ slots, using $b=2^{23}k^8$ symbols per chosen half. The exact slot bound now gives sign degree at least $k^2/2$ after two stages (\texttt{Slot.half\_second}). This condition concerns the allocation, not a necessary condition for half-width on the full list.

One can read off precisely when this allocation fails. Put $j=h-1$, let $S_j$ be the sum of the first $j$ entries of the sequence starting at four and iterating $x\mapsto\lfloor(3x-1)/2\rfloor$, and put $g=B-j\ell-S_j$. Minimality of $h$ gives $g\ge1$. The other $j$ stages sum to at most $S_j$, with equality if $t_1>4$: the filling rule raises $t_1$ above four only after saturating them. Hence $t_1=\max(4,g-\ell)$. Substitution gives exactly the exceptional window
\[
 \ell\ge40,\qquad 1\le g\le\ell+\lfloor(\ell-28)/3\rfloor
 \qquad\text{(\texttt{Slot.exceptional\_window}).}
\]

For approximation use the one-slot gate instead, with $b=2^{23}k^8$. Put $x=k^4$, $a=1/(2^{22}x^2)$ and $\rho=1+1/(768x)$. These satisfy the lemma since $(\rho-1)^2=64a/9$. Take $L=\rho^{2k}$ and $\delta=2/(1+L)$. The lemma gives inner $u_\delta=k$, and
\[
 L^{2k}=\rho^{4k^2}\le\exp(1/(192k^2))\le1+1/k^2 .
\]
By the high-precision lemma the degree is at least $k$ times the seed degree at error $\epsilon L^{2k}<1$, hence at least $k^2/2$. This is the only stage that increases the error.

\medskip\noindent\textbf{Later stages.}
Write $\ell=\log_2 k$. At a stage with parameter $t=t_j$, $j\ge3$, take
\[
 x=\min(2^t,k),\qquad b=2^{23}x^2,\qquad
 s=2^{12}k^2\,2^{\lfloor k/(384\cdot2^t)\rfloor}.
\]
The same $a,\rho$ formulas with this $x$ work. We have $b\le q_j/2$ and $\rho^{384x}\le2$. Since $k<384x(1+\lfloor k/(384\cdot2^t)\rfloor)$, the pool suffices for sign degree $k$. Both lower bounds therefore multiply by $k$ at each remaining step, with no further error loss.

\medskip\noindent\textbf{Space in the actual list.}
Here are details since a new schedule would give a different list. For large $N$, $k\le2080B$ and $h(8\ell+50)\le B/128$. We have $B\le32t_2$ and $t_h,\ldots,t_3$ are strictly increasing in that order. Indeed let $T$ be the next backwards maximum after the first $h-2$ entries. Their sum is at most $4T$ by geometric growth. Minimality of $h$ gives $T<\ell+t_1+t_2$ by comparing the maximum at length $h-1$ with the actual total. Thus
\[
 B\le h\ell+4T+t_1+t_2 < (h+4)\ell+5(t_1+t_2)
\]
and $2t_1+1\le3t_2$ gives the claim. Since $t_2>4$, every entry from $t_h$ through $t_3$ was saturated. Also $q_2/2\ge 2^{23}k^8$.

After stage $j\ge2$ the live bit count is at most $2^{C_j}$, where
\[
 C_j=j(8\ell+50)+\sum_{i=3}^j\left\lfloor\frac{k}{384\cdot2^{t_i}}\right\rfloor .
\]
Indeed the second stage uses at most $\max(4k^2,2^{24}k^{10},2^{23}k^{11})$ bits and each later stage multiplies their count by $skb$. The sum is at most $k/3072$ by distinctness and $t_i\ge4$, so $C_j\le3B/4$. To allocate stage $j\ge3$ we need at most $2^{C_j}$ slots. If $t_j\ge\ell$ the sum vanishes, so $C_j\le B/128\le t_2$. Otherwise all parameters from $j$ onwards are below $\ell$, so $\log_2 d_{j-1}\ge B-2h\ell>3B/4$. In either case $\theta_{j-1}\ge d_{j-1}\ge2^{C_j}$.

Finally reserve group zero in every last-stage slot and all groups in the first $2^{\lfloor3B/4\rfloor}k^{h-1}$ slots (or all if fewer). This costs at most $R_*$ since $I_h\le N/2$. All three embeddings fit there. Set the unused reserved bits to zero: outside slots are broken regardless of the exterior assignment. Each exterior setting therefore gives a distinct legal failure below the relevant degree. The signed sum gives the upper bound.
\end{proof}

The formal proof uses \texttt{Slot.growth}, \texttt{Slot.sign\_gate} and \texttt{Slot.exact\_multiplier} for the local lemma. Instead of Markov's inequality it bounds the change of the mean using a disk around the all-broken endpoint (\texttt{Slot.sensitivity}). The two initial embeddings are \texttt{Slot.second} and \texttt{Slot.approx\_second}; \texttt{Slot.capacity} and \texttt{Slot.packed} check the actual schedule. The conclusion is \texttt{linear\_slot\_degree}, with the common reserve, failure count and deletion bounds in \texttt{Access.slot\_restriction}, \texttt{Access.slot\_failures} and \texttt{Access.slot\_erasure}.

\subsection*{Logarithmic width for quantum queries alone}
The following separate construction adapts the orthogonal-array adversary of Belovs and \v{S}palek~\cite{bs}. It is existential and uses literals of both signs.

\begin{queryonly}
For every sufficiently large $N$ there is a polynomial-length colored list on $N$ bits of width $O(\log N)$ whose unique-match promise has uniform density $\Omega(1)$. Returning the color has $Q=\Theta(N)$ but $b=O(\sqrt{N\log N})$.
\end{queryonly}
\begin{proof}
Use two copies of $n=\lfloor N/2\rfloor$ bits, ignoring any extra bit. Set
\[
 M=n^5,\quad k=1024\lceil\log_2 n\rceil,\quad t=k/16,\quad
 c=2^{-12},\quad r=\lceil\log_2(4096M)\rceil,\quad \ell=2^r.
\]
Choose $M$ sets $S_j\subseteq[n]$ of size $k$ so that every $U$ with $|U|\le cn+1$ meets at most $M/n^2$ of them in at least $t$ elements. Indeed, for one independent uniform set the probability is at most $\binom kt(2c)^t\le(32ec)^t\le n^{-300}$, by sampling without replacement and taking a union over $t$ positions. A union bound over $n^3$ successes and over $U$ costs at most $2^n\binom M{n^3}n^{-300n^3}=o(1)$.

Take an $r\times k$ binary matrix $H$ as above, possible since $k\ge128r$ eventually. Its nonzero row combinations have weight at least $k/4>2(t+1)$. Define $E_j=\{x:Hx|_{S_j}=s_j\}$ in increasing coordinate order. Each event has density $1/\ell$. Write $Z(x)$ for their count. Choose the $s_j$ independently and uniformly for now. In a row sampled by choosing $j$ uniformly and then $x$ uniformly from $E_j$, the expected fraction with $Z(x)>1$ is at most $(M-1)/\ell\le1/4096$, by independence of the other labels. By Markov's inequality this fraction is at most $1/1024$ with probability at least $3/4$. Simultaneously we can ensure $Z(x)\le B=\lceil4n/\log_2 n\rceil$ everywhere: the probability of any violation is at most
\[
 2^n\binom MB\ell^{-B}\le2^n(eM/(\ell B))^B=o(1),
\]
since $B\log_2 B=(4+o(1))n$. Fix such labels. For uniform $x$, let $p_a=\Pr[Z(x)=a]$. Then $p_0\ge1-M/\ell$ and $p_1\ge(M/\ell)(1-1/1024)$ by counting the rows with one match. Since $4096M\le\ell<8192M$, both are bounded below by positive constants.

On each copy list the $2^{k-r}$ satisfying assignments of each event as width-$k$ conjunctions, using opposite colors for the two copies. There are $2M2^{k-r}=n^{O(1)}$ terms. The promise $Z(x)+Z(y)=1$ has density $2p_0p_1$. To bound $b$, put $a=\lceil\sqrt B\rceil$, $L=T_a((B+1)/(B-1))$ and
\[
 P(z)=\frac{L-T_a((B+1-2z)/(B-1))}{L+1}.
\]
Here $L=\cosh(2a\operatorname{arctanh}(1/\sqrt B))\ge\cosh 2>2$. Thus $P(0)=0$ and $1/3\le P(z)\le1$ for $1\le z\le B$. With the first copy positive, $P(Z(x))-P(Z(y))$ is globally bounded by one with the required margin and degree at most $ak=O(\sqrt{n\log n})$.

For the query lower bound let $\Gamma$ map the uniform $L^2$ space of the cube to the orthogonal direct sum of the uniform $L^2(E_j)$ spaces. On the characters $\chi_U(x)=(-1)^{\sum_{i\in U}x_i}$ define its $j$th component by
\[
 \Gamma_j\chi_U=m_j(U)\chi_U|_{E_j},\qquad
 m_j(U)=(1-|U|/(cn))_+\,\mathbf 1[|U\cap S_j|\le t].
\]
For each $j$ the restricted characters with $|U\cap S_j|\le t+1$ are orthonormal. Indeed a character averages to zero on the affine space $E_j$ unless its frequency is supported on $S_j$ and belongs there to the row space of $H$ (translate by a kernel vector flipping the sign otherwise). The symmetric difference of two distinct such frequencies cannot satisfy both conditions by the distance bound. Hence each component is a contraction and $\|\Gamma\|=\sqrt M$, attained on the constant function.

Let $X_i$ multiply by $(-1)^{x_i}$ on both spaces and write $U'=U\triangle\{i\}$. The $j$th component of $(X_i\Gamma-\Gamma X_i)\chi_U$ is
$(m_j(U)-m_j(U'))\chi_{U'}|_{E_j}$. Nonzero terms have $|U'\cap S_j|\le t+1$, so images of distinct frequencies are orthogonal. For $|U|>cn+1$ the difference vanishes. Otherwise the radial factor changes by at most $1/(cn)$, and the indicator can change only if $|U\cap S_j|\ge t$. The choice of the sets gives
\[
 \|X_i\Gamma-\Gamma X_i\|^2
 =\max_U\sum_j|m_j(U)-m_j(U')|^2
 \le 2M/(cn)^2+2M/n^2.
\]
In orthonormal point bases let $\Delta_i$ be the mask for unequal $i$th bits of the row and column inputs. The commutator equals $2X_i(\Gamma\circ\Delta_i)$, where $\circ$ here denotes entrywise product, so $\|\Gamma\circ\Delta_i\|=O(\sqrt M/n)$.

Project the rows onto $Z=1$ and columns onto $Z=0$, obtaining $G$; the retained rows now have unique input labels. Filtered norms cannot increase. The unit constant column vector maps to $\sqrt M$ times the unit constant row vector. The deleted parts of these two unit vectors have norms at most $1/64$ and $1/32$, respectively, by the column and row fractions above. Projecting both in the corresponding bilinear form loses at most $(1/64+1/32)\|\Gamma\|$ by the triangle inequality. Thus $\|G\|=\Omega(\sqrt M)$.

Now $A=G\otimes G^*$ has positive inputs as rows and negative inputs as columns. Its norm is $\|G\|^2$, and filtering any bit acts on only one factor, giving norm $O(\|G\|\sqrt M/n)$. The negative-weight adversary theorem of H{\o}yer, Lee and \v{S}palek~\cite[Theorem 2]{hls}, in the rectangular form of \cite[Theorem 7]{bs}, gives
\[
 Q=\Omega\left(\frac{\|A\|}{\max_i\|A\circ\Delta_i\|}\right)=\Omega(n).
\]
Indeed the Hermitian adversary with off-diagonal blocks $A,A^*$ and diagonal blocks zero vanishes on equal outputs and preserves these norms, including after filtering. An unused bit can be fixed for this lower bound. Reading all bits proves the upper bound.
\end{proof}

\section{Communication and the role of the global bound}\label{sec:global}
This section lifts Theorems~\ref{th:iso} and~2$''$ to communication complexity and records what survives of composition when the global bound is dropped.

\paragraph{Pattern matrices.}
For a function $h$ on $\mathcal C_n$ and $k\ge2$, Alice receives $x\in\mathcal C_{kn}$, split into blocks $x^{(1)},\ldots,x^{(n)}$ of $k$ bits, and Bob receives $J\in[k]^n$ and $\beta\in\mathcal C_n$. Put $z(x,J,\beta)_i=x^{(i)}_{J_i}\beta_i$ and let $[h]_k$ be the matrix with entries $h(z(x,J,\beta))$, with rows indexed by $X=\mathcal C_{kn}$ and columns by $Y=[k]^n\times\mathcal C_n$. For a partial $F$ the partial matrix $[F]_k$, defined where $z\in\dom F$, is the pattern matrix of Sherstov \cite{pattern}. Write $\bar b_a$ for the measure $b$ with margin $a$ in place of $1/3$, so that $b=\bar b_{1/3}$. Let $\gamma_2(R)$ be the least value of $\max_x\|U_x\|\max_y\|W_y\|$ over factorizations $R=UW^{\mathsf T}$, where $U_x$ and $W_y$ are rows.

\begin{proposition}\label{pr:lift}
Let $F$ be a nonconstant partial Boolean function on $\mathcal C_n$, $k\ge2$, $0<\eta<\alpha\le1$ and $r=\bar b_\eta(F)$. Every real matrix $R$ on $X\times Y$ with $|R_{x,y}|\le1$ at every entry and $F(z)R_{x,y}\ge\alpha$ wherever $z=z(x,y)\in\dom F$ satisfies
\[
 \gamma_2(R)\ge\frac{\alpha-\eta}{1+\eta}\,k^{r/2},\qquad \operatorname{rk}R\ge\Bigl(\frac{\alpha-\eta}{1+\eta}\Bigr)^2k^{r}.
\]
\end{proposition}
\begin{proof}
No polynomial of degree at most $r-1$ is bounded by one on $\mathcal C_n$ with margin $\eta$ on $\dom F$. The proof of Lemma~\ref{le:dual}, with this margin and degree in place of amplification, gives a probability measure $\mu$ on $\dom F$ and a vector $E$ with $\|E\|_1\le\eta$ such that $\psi=\mu F-E\perp\mathcal P_{r-1}$. Since $\|\psi\|_1\le1+\eta$, the Fourier coefficients $\hat\psi(S)=2^{-n}\sum_z\psi(z)\chi_S(z)$ vanish for $|S|<r$ and are at most $2^{-n}(1+\eta)$ in absolute value.

Expand $[\psi]_k=\sum_S\hat\psi(S)A_S$ with $A_S=[\chi_S]_k$, whose entries are $\chi_S(x|_J)\chi_S(\beta)$ for $x|_J=(x^{(i)}_{J_i})_i$. Summing over $\beta$ gives $A_SA_T^{\mathsf T}=0$ for $S\ne T$. Summing over $x$ gives $A_S^{\mathsf T}A_T=0$ for $S\ne T$, since the monomials $\chi_S(x|_J)$ and $\chi_T(x|_{J'})$ in $x$ coincide only if $S=T$ and $J,J'$ agree on $S$. In that case
\[
 (A_S^{\mathsf T}A_S)[(J,\beta),(J',\beta')]=2^{kn}\chi_S(\beta)\chi_S(\beta')\prod_{i\in S}\mathbf 1[J_i=J'_i],
\]
which is $2^{kn}\sum_v u_vu_v^{\mathsf T}$ for the $k^{|S|}$ vectors $u_v(J,\beta)=\chi_S(\beta)\mathbf 1[J|_S=v]$. These are orthogonal with squared norm $k^{n-|S|}2^n$. Hence every nonzero singular value of $A_S$ equals $\sqrt{|X||Y|}\,k^{-|S|/2}$, and the matrices $A_S$ have mutually orthogonal row spaces and column spaces. Therefore
\[
 \|[\psi]_k\|=\sqrt{|X||Y|}\max_S|\hat\psi(S)|\,k^{-|S|/2}\le\sqrt{|X||Y|}\,2^{-n}(1+\eta)k^{-r/2}.
\]
For fixed $(x,J)$ the map $\beta\mapsto z$ is a bijection, so each $z\in\mathcal C_n$ has $N=|X||Y|2^{-n}$ preimages. Since $\mu$ vanishes off $\dom F$, $\langle[\mu F]_k,R\rangle\ge\alpha N$. Since $|R|\le1$ at every entry, including legal ones where $E$ may be nonzero, $|\langle[E]_k,R\rangle|\le N\|E\|_1\le\eta N$. Thus $\langle[\psi]_k,R\rangle\ge(\alpha-\eta)N$, and trace duality gives
\[
 \|R\|_{\mathrm{tr}}\ge\sqrt{|X||Y|}\,\frac{\alpha-\eta}{1+\eta}\,k^{r/2}.
\]
Finally $\|R\|_{\mathrm{tr}}\le\sqrt{\operatorname{rk}R}\,\|R\|_F\le\sqrt{|X||Y|\operatorname{rk}R}$, and for $R=UW^{\mathsf T}$ also $\|R\|_{\mathrm{tr}}\le\|U\|_F\|W\|_F\le\sqrt{|X||Y|}\max_x\|U_x\|\max_y\|W_y\|$.
\end{proof}

The bound $|R|\le1$ is required at every entry of $X\times Y$, and not only off the promise, because $E$ may charge legal entries. This is the convention of Anshu et al.\ \cite[footnote 2]{abgjkl}, who observe that without a bound off the promise large separations for partial functions are easy to construct. The convention holds automatically for the acceptance-bias matrix $R$ of a bounded-error protocol, whose entries are acceptance minus rejection probabilities. For an entanglement-assisted quantum protocol with $c$ qubits of communication, the factorization-norm bound of Linial and Shraibman \cite{ls} gives $\log\gamma_2(R)=O(c+1)$. Proposition~\ref{pr:lift} is thus Sherstov's method applied to partial functions under this convention, not a new lifting theorem.

\begin{proposition}\label{pr:upcc}
For every $0<\epsilon<1$ and all sufficiently large $n$, let $F$ be either function of Theorem~\ref{th:iso}, on $n'=n+O_\epsilon(\log n)$ bits, and let $M=[F]_2$ with its promise, so that each party holds $2n'$ bits. Every legal input of $M$ lies in exactly one of $n^{O_\epsilon(1)}$ rectangles, each containing legal inputs of only one output. Thus $M$ has unambiguous nondeterministic communication complexity $O_\epsilon(\log n)$ for both outputs and agrees on the promise with a matrix of rank $n^{O_\epsilon(1)}$. Every $R$ as in Proposition~\ref{pr:lift} with $\alpha=1/3$ satisfies $\log_2\gamma_2(R)\ge b(F)/26-3$. Consequently the entanglement-assisted bounded-error quantum communication complexity of $M$ is $\Omega_\epsilon(n^{1-\epsilon})$.
\end{proposition}
\begin{proof}
A conjunction $T$ of width $w$ reads $w$ coordinates of $z$, in distinct blocks. Fix Bob's values of $(J_i,\beta_i)$ on these coordinates in one of $4^w$ ways. Then $T(z)=1$ is a condition on $w$ bits of Alice, so $\{T(z)=1\}$ is a disjoint union of $4^w$ rectangles. On a legal input exactly one conjunction is true, so exactly one of these rectangles, over all conjunctions, contains the input. Every legal input in a rectangle of $T$ has $T$ as its unique true conjunction and so carries the color of $T$. The number of rectangles is $n^{O_\epsilon(1)}4^w=n^{O_\epsilon(1)}$ in both versions, since $w=O_\epsilon(\log n)$. A protocol for either output guesses a rectangle of that color and checks membership with two further bits; on legal inputs it has exactly one accepting guess or none. The signed sum of the indicator matrices of the rectangles is exact on the promise.

For the lower bound, the odd polynomial $M_{13}$ of the margin paragraph in Section~1 is increasing on $[-1,1]$, and exact computation gives
\[
 M_{11}(1/8)=\frac{725084700673}{2^{41}}<\frac13<M_{13}(1/8)=\frac{200064612382567}{2^{49}}\approx0.355386.
\]
Hence $M_{13}$ raises margin $1/8$ to margin $1/3$ with the unit bound, so $b(F)\le13\,\bar b_{1/8}(F)$. The variance estimate of Section~1 would require $C_{1/8}\ge193$; by direct evaluation of $M_1,M_3,\ldots,M_{11}$ at $1/8$, the degree $13$ is the least odd one that works. Proposition~\ref{pr:lift} with $k=2$, $\alpha=1/3$ and $\eta=1/8$ gives $\gamma_2(R)\ge\frac5{27}2^{b(F)/26}$, and $\log_2(27/5)<3$. Applying this to the acceptance-bias matrix of a protocol, with the bound of \cite{ls}, gives the last claim, since $b(F)=\Omega_\epsilon(n^{1-\epsilon})$ by Theorem~\ref{th:iso}.
\end{proof}

\begin{linearlift}
For $F_N,w$ of Theorem~2$''$, the partial matrix $[F_N]_2$ on $2N$ bits per party has unambiguous nondeterministic communication cost $O(w)$ for each output and a completion of rank $2^{O(w)}$. Every globally unit-bounded matrix $R$ with margin $1/3$ on its promise satisfies
\[
 \gamma_2(R)\ge(5/27)2^{b(F_N)/26},\qquad
 \operatorname{rk}R\ge(5/27)^2 2^{b(F_N)/13}.
\]
In particular its entanglement-assisted bounded-error quantum communication cost is $\Theta(N)$. The same quantum cost holds for the lifts of both total monotone extensions.
\end{linearlift}
\begin{proof}
Fix Bob's gadget choices on the distinct coordinates of each conjunction, giving at most $4^w$ disjoint rectangles per term as in Proposition~\ref{pr:upcc}. Over all terms there are $2^{O(w)}$ rectangles and exactly one covers each legal input. Guessing its index and checking membership proves the two unambiguous bounds. The signed sum of the rectangle indicators is exact on the promise and has rank at most the number of rectangles, with no global bound required.

The $M_{13}$ calculation in Proposition~\ref{pr:upcc} gives $\bar b_{1/8}(F_N)\ge b(F_N)/13$. Apply Proposition~\ref{pr:lift} with $\eta=1/8$, $\alpha=1/3$ and $k=2$ for the displayed bounds. For any other fixed positive margin $\alpha\le1$, taking $\eta=\alpha/2$ and using constant amplification still gives $\gamma_2(R),\operatorname{rk}R\ge2^{\Omega_\alpha(N)}$. Applying \cite{ls} to protocol bias gives the quantum lower bound. A protocol for either total lift would solve the partial problem by restriction and output recoding; sending Alice's input suffices for the upper bounds.
\end{proof}

The two-sided small covers do not carry over to the total lifts. Indeed, let $r$ be the maximum number of zeros in a coordinatewise maximal false input of one total OR. Its deterministic query cost is at most $rw$: while undecided, query all remaining bits of any term not yet falsified. If still undecided after $r$ rounds, take a false completion and increase it to a maximal false input. Each queried term and one still viable term must meet its zero set, at distinct positions since previously queried zeros of the completion rule out later viable terms. This contradicts the definition of $r$. A decision tree gives an exact polynomial of degree at most its depth by summing accepting path indicators, so $r=\Omega(N/w)$. Fixing the ones of a maximizing input leaves the OR of $r$ bits in the $0,1$ convention by maximality. In its lift let Alice repeat a sign $a_i$ in both positions of each free block and Bob use $\beta_i=-b_i$ with $J_i=1$, fixing the other blocks to output $+1$. The restricted function is false exactly when $a=b$. No false rectangle contains two distinct diagonal pairs, so even a possibly ambiguous false cover requires $2^r$ rectangles.

\paragraph{Without the global bound.}
Write $u_\epsilon(f)$ for the least degree of a polynomial $p$ with $|p-f|\le\epsilon$ on $\dom f$ and no condition elsewhere, and $u=u_{1/3}$. Write $u_0(f)$ for the least degree of a polynomial equal to $f$ on $\dom f$, and $\deg_\pm(f)$ for the least degree of a polynomial $p$ with $f(x)p(x)>0$ on $\dom f$. Composition and legality are as in Section~1. By linear programming duality, $u_\epsilon(f)>d$ precisely when some $\psi$ supported on $\dom f$ satisfies $\psi\perp\mathcal P_d$ and $\langle\psi,f\rangle>\epsilon\|\psi\|_1$. Similarly $u_0(f)>d$ precisely when some such $\psi\perp\mathcal P_d$ has $\langle\psi,f\rangle\ne0$, and $\deg_\pm(f)>d$ precisely when some nonzero such $\psi\perp\mathcal P_d$ has $f\psi\ge0$.

Margin and error are interchangeable at constant cost. If $p$ approximates $f$ to error $1/3$ on $\dom f$, then $3p/4$ is bounded by one there with margin $1/2$. Conversely, let $|p|\le1$ and $fp\ge a$ on $\dom f$. The cubic $V$ of Proposition~\ref{pr:small} is odd and increasing on $[-1,1]$, and $V(V(1/3))=13117/19683$. Hence $\frac65V(V(M_{C_a}(p)))$ has error at most $1/3$ on $\dom f$, at degree $9C_a\deg p$.

\begin{proposition}\label{pr:exact}
For nonconstant partial Boolean functions $f,g$,
\[
 u_0(f\circ g)=u_0(f)\,u_0(g).
\]
\end{proposition}
\begin{proof}
Substituting exact polynomials for $g$ into an exact polynomial for $f$ gives the upper bound. For the lower bound put $d_f=u_0(f)$ and $d_g=u_0(g)$, both at least one. Take duals $\psi_f$ on $\dom f$ and $\psi_g$ on $\dom g$ with $\psi_f\perp\mathcal P_{d_f-1}$, $\psi_g\perp\mathcal P_{d_g-1}$ and nonzero correlations. Since $\psi_g\perp\mathcal P_0$, its sums over $g^{-1}(1)$ and $g^{-1}(-1)$ are $\pm\langle\psi_g,g\rangle/2$; rescale so that these are $\pm1$. Put $\phi_+=\psi_g\mathbf 1_{g=1}$ and $\phi_-=-\psi_g\mathbf 1_{g=-1}$, so that both have sum one and $\phi_+-\phi_-=\psi_g$. Define
\[
 \Psi(x^{(1)},\ldots,x^{(n)})=\sum_{z\in\dom f}\psi_f(z)\prod_i\phi_{z_i}(x^{(i)}).
\]
The term of $z$ is supported on legal inputs with inner output string $z$, so $\langle\Psi,f\circ g\rangle=\langle\psi_f,f\rangle\ne0$. Writing $\phi_{\pm}=\mu_0\pm\psi_g/2$ with $\mu_0=(\phi_++\phi_-)/2$ and expanding gives
\[
 \Psi=\sum_{S}\Bigl(\sum_z\psi_f(z)\chi_S(z)\Bigr)\prod_{i\in S}\frac{\psi_g(x^{(i)})}2\prod_{i\notin S}\mu_0(x^{(i)}),
\]
where only $|S|\ge d_f$ contributes. A monomial of total degree below $d_fd_g$ has degree below $d_g$ in some block of such an $S$, where it is orthogonal to $\psi_g$. Hence $\Psi\perp\mathcal P_{d_fd_g-1}$.
\end{proof}

\begin{signedtransfer}
Let $f,g$ be partial Boolean functions with $n$ inputs to $f$. For $\alpha,\epsilon\ge0$, $0<\delta\le1$ and $L=2/\delta-1$,
\[
 \epsilon L^n\le\alpha\quad\Longrightarrow\quad
 u_\epsilon(f\circ g)\ge u_\alpha(f)\,u_\delta(g).
\]
\end{signedtransfer}
\begin{proof}
Suppose both factors are positive. In the preceding product construction take dual witnesses $\psi_f,\psi_g$ for the two degrees on the right, each killing all degrees strictly below the corresponding factor. Their correlations exceed $\alpha\|\psi_f\|_1$ and $\delta\|\psi_g\|_1$, respectively. The two normalized signed measures on the output classes of $g$ each have mass one, and
\[
 \|\phi_+\|_1+\|\phi_-\|_1
 =\frac{2\|\psi_g\|_1}{\langle\psi_g,g\rangle}<2/\delta.
\]
Each norm is at least one, so each is at most $L$. The same support and orthogonality proof applies, and the correlation is still $\langle\psi_f,f\rangle$. Now $\|\Psi\|_1\le L^n\|\psi_f\|_1$, giving correlation strictly greater than $\epsilon\|\Psi\|_1$. This proves the claim without a bound on illegal inputs.
\end{proof}

\begin{proposition}\label{pr:unb}
Let $f,g$ be nonconstant partial Boolean functions and $0<\epsilon<1$.
\begin{enumerate}
\item $u(f\circ g)=O(b(f)\,u(g))$.
\item $u_\epsilon(f\circ g)\ge\max\bigl(u_\epsilon(f),\,u_{\sqrt\epsilon}(g),\,u_\epsilon(f)\deg_\pm(g)\bigr)$. In particular $u(f\circ g)\ge u(g)/9$.
\item If $f$ is total, then $u(f\circ g)=\Theta(u(f)\,u(g))$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $p$ approximate $g$ to error $1/3$, so that $3p/4$ takes values in $[-1,-1/2]\cup[1/2,1]$ with the correct sign on $\dom g$. In the upper bound proof of Theorem~\ref{th:main}, substitute $3p/4$ for the inner approximants. On a legal input every block is legal, so the rounded vector is the inner output string, and the margin is at least $29/99$ with values at most one in absolute value. Convert margin to error as above.

(2) For the first term pick $a_\pm\in g^{-1}(\pm1)$ and substitute $\frac{1+y_i}2a_++\frac{1-y_i}2a_-$ for block $i$. This maps $\dom f$ into the promise of $f\circ g$ without increasing degree. For the third term let $d_f=u_\epsilon(f)$ and $d_g=\deg_\pm(g)$. Take $\psi_f$ on $\dom f$ with $\psi_f\perp\mathcal P_{d_f-1}$ and $\langle\psi_f,f\rangle>\epsilon\|\psi_f\|_1$, and a sign-consistent $\psi_g\perp\mathcal P_{d_g-1}$ on $\dom g$. Now $\phi_\pm$ as in Proposition~\ref{pr:exact} are nonnegative with sum one. The vector $\Psi$ built there has the same orthogonality and correlation, and its terms have disjoint supports and norms $|\psi_f(z)|$, so $\|\Psi\|_1=\|\psi_f\|_1$ and the ratio exceeds $\epsilon$.

For the second term pick $z^\pm\in f^{-1}(\pm1)$ and fix each block $i$ with $z^+_i=z^-_i$ to a legal input with that output. Identify all blocks with $z^+_i=1$, $z^-_i=-1$ with one block $x$, and all blocks with $z^+_i=-1$, $z^-_i=1$ with one block $y$. This does not increase degree. If only $x$ occurs, the restriction is $g(x)$; if only $y$ occurs, it is $-g(y)$. Both give $u_\epsilon(f\circ g)\ge u_\epsilon(g)\ge u_{\sqrt\epsilon}(g)$. If both occur, the restriction agrees with $h(x,y)=g(x)$ on the promise $g(x)\ne g(y)$, which is the composition of $g$ with the anti-diagonal function on $\{(1,-1),(-1,1)\}$ returning its first coordinate. Let $d=u_{\sqrt\epsilon}(g)-1\ge0$ and take $\psi_g$ on $\dom g$ with $\psi_g\perp\mathcal P_d$ and $\langle\psi_g,g\rangle>\sqrt\epsilon\|\psi_g\|_1$. Put $\phi_+=\psi_g\mathbf 1_{g=1}$ and $\phi_-=-\psi_g\mathbf 1_{g=-1}$, with common sum $c>0$ and norms $A,B$, so $2c/(A+B)>\sqrt\epsilon$. Then
\[
 \Psi(x,y)=\phi_+(x)\phi_-(y)-\phi_-(x)\phi_+(y)
\]
is supported on $\dom h$ in two disjoint pieces. It is orthogonal to every $M_1(x)M_2(y)$ of total degree at most $d$, since $\langle\phi_+,M_j\rangle=\langle\phi_-,M_j\rangle$. Its correlation with $h$ is $2c^2$, its norm is $2AB$, and $c^2/AB\ge(2c/(A+B))^2>\epsilon$. Hence $u_\epsilon(h)>d$.

For the last claim let $|p-g|\le1/\sqrt3$ on $\dom g$. Then $gp/(1+1/\sqrt3)\in[2-\sqrt3,1]$ there, and $2-\sqrt3>1/4$. Since $V(V(1/4))=2206321/4194304>1/2$, the polynomial $\frac43V(V(p/(1+1/\sqrt3)))$ has error below $1/3$ on $\dom g$. Thus $u(g)\le9\,u_{1/\sqrt3}(g)$.

(3) For total $f$, $b(f)\le u(f)=O(b(f))$, so the upper bound is (1). For the lower bound let $r=\lceil u(g)/(9C_{1/8})\rceil\ge1$. By the conversion above, no polynomial of degree below $r$ that is bounded by one on $\dom g$ has margin $1/8$ there. Run the proof of Lemma~\ref{le:dual} in the space of functions on $\dom g$ with its own supremum norm. It gives $\mu$ and $\psi$ as in Lemma~\ref{le:dual}, with $\psi$ supported in $\dom g$. Lemmas~\ref{le:compress} and \ref{le:wave} then apply verbatim on $X=\operatorname{supp}\psi\subseteq\dom g$, with $\lambda\ge5r/18$ and all laws supported in $\dom g$. Let $Q$ of degree $D$ be bounded by one with margin $1/2$ on the promise of $f\circ g$. Since $f$ is total, every tuple of legal blocks is legal. So in the lower bound proof of Theorem~\ref{th:main} we still have $|T|\le1$ and $|L|\le1$ on $\mathcal C_n$, and that proof gives $b(f)\le16eC_{1/4}D/\lambda=O(D/u(g))$.
\end{proof}

The constant in part~(2) cannot be raised to one. Let $f$ be the anti-diagonal function above and $g=\mathrm{OR}_2$, which is $-1$ only at the all-ones input. Write $|x|$ for the number of coordinates of $x$ equal to $-1$. The linear polynomial $\frac23(|x|-|y|)$ has error exactly $1/3$ on all six legal inputs, so $u(f\circ g)=1$. On the other hand $u(\mathrm{OR}_2)=2$: the levels $0,1,2$ with weights $-1,2,-1$, spread uniformly within each level, give a dual orthogonal to $\mathcal P_1$ with correlation $2$ and norm $4$. Thus $u(f\circ g)=1<2=u(g)$.

The following proof adapts Sherstov's error correction \cite[Lemma 3.1 and Theorem 6.1]{direct}. We split the inner dual by the \emph{actual output}, not by its sign. For each legal outer string the correction stays on its prescribed fibres, even though the rows are signed. We never need a bound on the approximant at an illegal outer string.

\begin{linearouter}
Let $f$ be an arbitrary partial Boolean function on $n$ bits. For any partial Boolean $g$,
\[
 u(f)^2u(g)\le 848640\,n\,u(f\circ g).
\]
Consequently $n\le K u(f)$ implies $u(f\circ g)=\Theta_K(u(f)u(g))$ for each fixed $K\ge1$.

More generally let $d_i=u(g_i)>0$ and $D=u(f\circ(g_i))$, allowing different block sizes. For every real $t>0$ and every $E\subseteq[n]$,
\begin{align*}
 u(f)&\le 3D/t+\sum_i\min\{1,70720t/d_i\},\\
 \bigl(u(f)-|E|\bigr)_+^2&\le848640\,D\sum_{i\notin E}1/d_i,
 \qquad x_+=\max\{x,0\}.
\end{align*}
\end{linearouter}
\begin{proof}
\emph{Correction on the output fibres.}
First take identical blocks, $\eta>0$, $\delta=2/(2+\eta)$ and $b_*=u_\delta(g)>0$. Let $P$ have degree $L$ and error $\epsilon\le1/3$ on the composition promise. The high-precision lemma's normalized inner measures $\phi_\sigma$ have norm at most $1+\eta$ and agree through degree $b_*-1$. Let $\mu_\sigma$ be the normalized positive part of $\phi_\sigma$ and put $\nu_\sigma=\mu_\sigma-\phi_\sigma$. Removing the negative part and renormalizing costs twice its mass, so $\|\nu_\sigma\|_1\le\eta$. All three measures are supported on $g^{-1}(\sigma)$.

For an outer string $z$, average $P$ against $\bigotimes_i\mu_{z_i}$. Expand each factor as $\phi_{z_i}+\nu_{z_i}$ and retain only the terms using $\nu$ on a set $S$ of size at most an integer $r\ge0$. A monomial of $P$ has block degree at least $b_*$ in at most $\lfloor L/b_*\rfloor$ blocks. Outside these blocks and $S$, its average is independent of $z_i$. Thus the retained sum has degree at most $\lfloor L/b_*\rfloor+r$ in $z$.

Indeed, on the support of the product of the signed rows put $y_i=-\nu_{z_i}(x_i)/\phi_{z_i}(x_i)$. The multiplier for the retained terms is $\sum_{j=0}^r(-1)^j e_j(y)$, with $e_j$ elementary symmetric. For $r<n$ this is the multilinear extension of Sherstov's $p_r(1-2y)/r!$. The same formula extends to $r=n$: in either case, at a Boolean vector of weight $h$ both sides equal $\prod_{j=1}^r(j-h)/r!$.

For legal $z$ the full average has error at most $\epsilon$, and $|P|\le4/3$ everywhere on the product of the indicated fibres. If $(1+17\eta)^n\le 2^{r+1}$, weighting the omitted terms by $16^{|S|}$ bounds the truncation error by
\[
 \frac{4}{3}\,16^{-(r+1)}
 \sum_{S\subseteq[n]}(16\eta)^{|S|}(1+\eta)^{n-|S|}
 =\frac{4}{3}\frac{(1+17\eta)^n}{16^{r+1}}\le\frac16.
\]
In particular $u_{1/2}(f)\le\lfloor u(f\circ g)/b_*\rfloor+r$. No estimate at an illegal outer string was used.

For unequal blocks use separate parameters $\eta_i$ and a common positive integer threshold $b_*\le u_{2/(2+\eta_i)}(g_i)$. On an exceptional set $T$ we require no such inequality: take a point mass on each output fibre and set $\eta_i=0$ there. These fibres exist since $d_i>0$. The same argument gives
\[
 \prod_i(1+17\eta_i)\le 2^{r+1}
 \quad\Longrightarrow\quad
 u_{\epsilon+1/6}(f)\le\lfloor L/b_*\rfloor+|T|+r.
\]
Indeed the exceptional indices can all contribute to the degree, and the weighted sum in the numerator factors coordinate by coordinate. Different block sizes cause no change: one can pad each block with ignored coordinates, then recover its original degree by fixing those coordinates.

\emph{Amplification on the promise.}
We use the linear dependence on inverse margin from \cite[Eq.~(2.12)]{direct}. Here is a self-contained version with constants:
\[
 (1-\delta)u(g)\le1024\,u_\delta(g)\qquad(0\le\delta<1).
\]
Put $x_j=2^j v$, $s_0=v$, $s_{j+1}=2s_j(1-x_js_j)$ and $q_j=\sum_{\ell=0}^j s_\ell$. These are odd polynomials of degree at most $2^{j+1}-1$. For $0<v\le1$ the products $x_js_j$ stay in $[0,1]$ by the recurrence $y\mapsto4y(1-y)$. Also
\[
 x_j-x_j^3/3\le s_j\le x_j,\qquad 0\le q_j\le 2x_j.
\]
Indeed $0\le s_{j+1}\le2s_j$, and subtracting $2x_js_j^2\le2x_j^3$ from twice the previous lower bound gives the next one. Sum the upper bounds geometrically. When $1/2\le x_j\le1$ this gives $q_j\ge1/3$ and $q_j+1/x_j\le4$. Both persist at larger scales since $0\le s_{j+1}\le1/x_{j+1}$.

Choose $j$ least with $2^j(1-\delta)\ge1$. Substitute half a $\delta$-approximant for $v$. On legal inputs $q_j/4$ has absolute value at most one and correct margin at least $1/12$. Five iterations of $V(v)=(3v-v^3)/2$ raise this to $1/2$ (the first three reach $0.12,0.17,1/4$). Multiply by $4/3$ to obtain error $1/3$. The degree factor is at most $3^5\,2^{j+1}\le972/(1-\delta)$.

\emph{Paying for each block.}
First reduce the composition error to $1/9$ in degree $L\le3D$ by the odd cubic $((3+e^2)v-v^3)/2$ at $e=1/3$; the error is at most $e^2$ as in the proof of Theorem~\ref{th:slice}. Choose $b_*=\lceil t\rceil$ and put $\eta_i=2080t/d_i$. Wherever $34\eta_i\ge1$ pay one degree instead, placing $i$ in $T$ and resetting $\eta_i$ to zero. Elsewhere $\delta_i=2/(2+\eta_i)$ satisfies
\[
 1024\eta_i\le2080(1-\delta_i),\qquad
 u_{\delta_i}(g_i)\ge (1-\delta_i)d_i/1024\ge t .
\]
With $r=\lfloor34\sum_i\eta_i\rfloor$ we have $\prod_i(1+17\eta_i)\le\exp(17\sum_i\eta_i)\le2^{r+1}$. Since $1/9+1/6\le1/3$, the unequal-block estimate gives the first inequality with the capped sum.

For any $E$ put $m=u(f)-|E|$ and $H=\sum_{i\notin E}1/d_i$. Then $m\le3D/t+70720tH$. If $m>0$, also $D\ge u(f)>0$ by substituting legal representatives of the two outputs in each block. Take $t=6D/m$ to get $m^2\le848640DH$. For identical nonconstant blocks take $E=\varnothing$; when $u(g)=0$ the desired lower bound is trivial. The matching upper bound for $n\le K u(f)$ follows from Proposition~\ref{pr:unb}(1) and $b(f)\le n$.
\end{proof}

\begin{cubebound}
For a nonempty family of partial inner functions with $m_*=\min_i u(g_i)>0$,
\[
 u(f)m_*^{1/3}\le4668\,u(f\circ(g_i)_i).
\]
The exponent cannot be increased, even for identical blocks. For all integers $k\ge2$ and $d\ge k^2$ there are partial Boolean $f,g$ with
\[
 u(f)=d,\qquad k^3\le u(g)\le200k^3,\qquad u(f\circ g)\le1228dk.
\]
\end{cubebound}
\begin{proof}
\emph{A common interpolation parameter.}
Write $D=u(f\circ(g_i)_i)$. For $0<h\le1$ put $a=1/(1+2h)$ and $b_*=\min_i u_a(g_i)$. Amplification above gives $b_*\ge hm_*/1536$. We show
\[
 u(f)\le3D/b_*+60D\sqrt h.
\]
Taking $h=m_*^{-2/3}$ proves the bound.

As above take a polynomial of degree $L\le3D$ with legal error $1/9$. In each block the two normalized signed measures $\phi_\sigma$ agree below degree $b_*$ and have norm at most $1+4h$. Write $\phi_\sigma=(1+e)\mu-e\nu$ with $0\le e\le2h$ and $\mu,\nu$ probabilities on the indicated output fibre. Thus $\rho_\sigma(w)=\phi_\sigma+w(\mu-\phi_\sigma)$ is a probability for $1\le w\le1+1/(2h)$.

For each outer string $z$ average the polynomial against the product of the rows $\rho_{z_i}(w)$ to get $F_z(w)$ of degree at most $L$. Its coefficient of $w^j$ has degree at most $j+\lfloor L/b_*\rfloor$ in $z$: besides the $j$ changed rows only blocks of degree at least $b_*$ can reveal their signs. For legal $z$ we have $|F_z|\le10/9$ throughout the indicated interval and $|F_z(1)-f(z)|\le1/9$.

Map the interval to $[-1,1]$ by $y=4h(w-1)-1$. On $|w|=32$ the sum of distances from $y$ to the two foci is at most $2+264h$. Thus the logarithm of the ellipse parameter is at most $\operatorname{arcosh}(1+132h)\le20\sqrt h$. Applying maximum modulus to the polynomial in $(\zeta+\zeta^{-1})/2$ divided by $\zeta^L$ outside the unit disk gives $|F_z(w)|\le(10/9)\exp(20L\sqrt h)$. By Cauchy's estimate, truncating after $j=\lfloor20L\sqrt h\rfloor$ at $w=1$ costs at most $(10/9)e^{j+1}32^{-j}/31\le2/9$. This proves the claim without using a bound at illegal strings.

\emph{A gate for the examples.}
Set $h=k^2$, $m=200h$, $r=2d$, $a=128k$ and $q=mk$. With $T_a$ the Chebyshev polynomial, let
\[
 A=T_a(1+1/m)\ge1+a^2/m\ge65,\qquad
 P(t)=\frac{A-T_a(1+1/m-t)}{A+1}.
\]
Then $P(0)=0$ and $31/32\le P\le1$ on $[1/m,1]$. The probability of at least $2r$ successes in $4r$ trials with success probability $P(t)$ is $t^{2r}R(t)$ for a polynomial $R$ of degree at most $4ra$. On this interval the failure probability is at most $2^{4r}32^{-2r}\le1/8$. By uniform continuity on $[-2,2]$, fix $0<\eta\le1$ so that
\[
 |t^{2r}R(v)-1|\le1/6\qquad(1/m\le t\le1,\ |v-t|\le\eta).
\]

\emph{The inner promise.}
Take $m$ disjoint $k$-bit parities $z_i$ and write $\tau(z)=m^{-1}\sum_i z_i$. Add two banks of bits indexed by $b=\pm1$, using the affine $0,1$ convention. In bank $b$ use the linear readout
\[
 A_b=H^{-1}\sum_{x\in\{\pm1\}^m}\sum_{j=1}^N\sum_{l=1}^H \tau(x)V_{b,x,j,l},
 \qquad q\le\eta H,\qquad 4q^2 3^{m+H}\le N/6.
\]
The output is $b$ when $b\sum_i z_i\ge2$ and $|A_b-\tau(z)|\le\eta$; the opposite bank is unrestricted. Exact interpolation of the majority flag on the $q$ parity inputs gives $u(g)\le q$.

Suppose a legal approximant has degree $l<hk$. Averaging on parity fibres leaves a polynomial $F(y,V_+,V_-)$ of degree at most $e=\lfloor l/k\rfloor<h$ in the parity signs $y$ and at most $l$ in the banks, since only complete parities survive. Write $E_j(z)$ for a bank with precisely the $H$ bits at $(z,j)$ set. Fix $b,z$, listing bank $b$ first, and put
\[
 L(y,V)=\sum_{j=1}^N\bigl(F(y,E_j(z),V)-F(y,0,V)\bigr).
\]
If $-b\sum y_i\ge2$ and $V$ is valid for $-b$, then $|L(y,V)|\le4l^2$. Indeed switch each group $(z,j)$ on independently with probability $p$. The average has degree at most $l$ in $p$, norm at most two on $[0,1]$, and derivative $L$ at zero. Apply Markov's inequality.

A degree-$t$ polynomial on $s$ bits bounded by $B$ at weights at most $t$ is bounded by $3^s B$ at the all-ones corner: inclusion-exclusion bounds the coefficient of each set $U$ by $2^{|U|}B$. Erase marks of $V=E_1(y)$; any $l$ erasures preserve validity since $l/H\le\eta$. Applying this observation in the $H$ erasure bits gives $|L(y,0)|\le3^H4l^2$. Next start at the constant $-b$ string and change coordinates towards $z$. Any $e$ changes preserve the opposite sign condition. Extrapolating in these $m$ bits gives $|L(z,0)|\le3^{m+H}4l^2\le N/6$. When $b\sum z_i\ge2$ each $E_j(z)$ is valid for $b$, so averaging in $j$ gives $|F(z,0,0)-b|\le1/2$ for both signs.

Symmetrizing this blank slice and taking its odd part gives an odd polynomial $O$ of degree below $h$ in $t=\sum z_i/2$, with $1/2\le O(t)\le3/2$ at the integers $1,\ldots,100h$. Indeed layer averages of multilinear monomials in the bit convention are falling-factorial ratios. Interpolate $tO(t)$ at $\pm1,\pm9$ by $A_0+B_0t^2$. Then $A_0=(81O(1)-9O(9))/80\in[1/4,2]$ and $|B_0|\le1$. The quotient
\[
 S(t)=\frac{tO(t)-A_0-B_0t^2}{(t^2-1)(t^2-81)}
\]
is a polynomial of degree below $2h$ with $|S(\pm100j)|\le4/(100j)^2$ for $1\le j\le h$. Its centered $2h$-th difference with step $100$ vanishes. Dividing by the largest, central binomial coefficient gives $|S(0)|\le2\sum_{j\ge1}1/(2500j^2)\le4/2500$, contradicting $|S(0)|=A_0/81\ge1/324$. Thus $u(g)\ge hk$.

\emph{The outer promise.}
Choose $K$ bounding $|R|$ on the symmetric interval up to the largest absolute bank readout, then a prime $p>\max\{12dK,d^2\}$. For each polynomial $a\in\mathbb F_p[X]$ of degree below $d$, form the word $c_a(x,\psi)=\psi(a(x))$ indexed by all $x\in\mathbb F_p$ and all sign functions $\psi$ on the field, except that at $x=0$ use $\psi(0)$ for every message. Give this word label $\ell_a=+1$ if $a(0)=0$ and $-1$ otherwise. Averaging over $\psi$ tests equality, so distinct words have normalized inner product at most $\delta=d/p$ by root counting. Evaluations at any $d$ distinct nonzero field points recover the message; equality indicators are affine in individual coordinates, giving degree at most $d$ by summing the corresponding products. For any monomial of degree below $d$, adding $\prod_x(1-X/x)$ over its distinct nonzero evaluation points bijects the zero-secret and one-secret fibres while preserving that monomial. Their expectations therefore agree below degree $d$, proving $u(f)=d$.

\emph{Decoding.}
For candidate $a$ let $S_a,T_a,U_a$ be the normalized inner products of $c_a$ with, respectively, the exact flags, the parity means and the readouts from bank $c_a(i)$ in block $i$. The choice of bank is fixed for each candidate. For the correct message $S_a=1$, $1/m\le T_a\le1$ and $|U_a-T_a|\le\eta$; otherwise $|S_a|\le\delta$. The normalized codewords raised to tensor power $r$ have absolute off-diagonal Gram row sums at most $p^d\delta^r\le1$. Testing against the tensor power of the parity means, normalized by the square root of the word length before tensoring, gives $\sum_a |T_a|^{2r}\le2$. Thus
\[
 \sum_a\ell_a S_a T_a^{2r}R(U_a)
\]
has error at most $1/6+2\delta K\le1/3$ and degree at most $q+2rk+4ra\le1228dk$. No bound off the composition promise is needed.
\end{proof}

In particular the general product lower bound fails: the ratio to $u(f)u(g)$ can be $O(k^{-2})$.

The next proposition shows that Proposition~\ref{pr:unb}(1) fails with $u(f)$ in place of $b(f)$: the upper bound needs the global bound on the outer function.

\begin{proposition}\label{pr:slice}
Let $\mathrm{SLICE}_{2m-1}(z)=\sum_iz_i$ on the promise $\sum_iz_i=\pm1$ in $\mathcal C_{2m-1}$, with $m\ge1$. For $k\ge16$ let $\mathrm{PromiseGapOR}_k(x)$ be $-1$ if $|x|=0$ and $1$ if $|x|\ge\lceil3k/4\rceil$, undefined otherwise. Then $u(\mathrm{SLICE}_{2m-1})=u(\mathrm{PromiseGapOR}_k)=b(\mathrm{PromiseGapOR}_k)=1$, while
\[
 u(\mathrm{SLICE}_{2m-1}\circ\mathrm{PromiseGapOR}_k)=\Theta(\min(k,1+\log m)).
\]
In particular $b(\mathrm{SLICE}_{2m-1})=\Omega(1+\log m)$.
\end{proposition}
\begin{proof}
Write $f=\mathrm{SLICE}_{2m-1}$, $g=\mathrm{PromiseGapOR}_k$ and $a=\lceil3k/4\rceil$. The first three values are witnessed by $\sum_iz_i$, by $-1+\frac{20}{9k}|x|$ and by $-1+\frac2k|x|$; nonconstant functions have positive degree.

For the upper bound let $\ell(t)=(2t-a-k)/(k-a)$. Since $a\ge3(k-a)$, $|\ell(0)|\ge7$. Put $q(t)=1-2T_d(\ell(t))/T_d(\ell(0))$ with the Chebyshev polynomial $T_d$. Then $q(0)=-1$ and $|q(t)-1|\le2/T_d(7)\le4\cdot13^{-d}$ on $[a,k]$. With $d=\lceil\log_{13}(24m)\rceil$, $q(|x|)$ approximates $g$ to error $1/(6m)$; an exact multilinear representative has degree $k$. Summing such an approximant over the $2m-1$ blocks has error at most $(2m-1)/(6m)<1/3$ on the promise.

For the lower bound fix $m-1$ blocks to the all-ones input. The remaining function $H$ on $m$ blocks is $1$ when all blocks are in $g^{-1}(1)$ and $-1$ when exactly one block is the all-ones input and the others are in $g^{-1}(1)$; it suffices to bound $u(H)$. A function $\phi$ on levels $\{0,\ldots,k\}$ with $\sum_t\phi(t)t^j=0$ for $j\le d$ lifts to $\phi(|x|)/\binom k{|x|}$, which is orthogonal to $\mathcal P_d$ on $\mathcal C_k$: averaging a polynomial of degree at most $d$ over permutations gives a combination of $\binom{|x|}j$, $j\le d$.

Let $1\le d\le\lfloor k/8\rfloor$ and $s=\lfloor\lfloor k/4\rfloor/d\rfloor$. Since $\lfloor k/4\rfloor\ge2d$ we have $s\ge2$, and $k\le4\lfloor k/4\rfloor+3<4(s+1)d+3\le8sd$. The nodes $a_j=a+js$, $0\le j\le d$, lie in $[a,k]$. Put $\phi_+(a_j)=\prod_{l\ne j}a_l/(a_l-a_j)$, the Lagrange weights at $0$, and $\phi=\phi_+-\mathbf 1_{\{0\}}$. Then $\phi$ is orthogonal to polynomials of degree at most $d$ in $t$, and $\sum_j\phi_+(a_j)=1$. The part $\phi_+$ has norm
\[
 L=\sum_j|\phi_+(a_j)|\le\sum_j\frac{(k/s)^d}{j!\,(d-j)!}=\frac{(2k/s)^d}{d!}\le\frac{(16d)^d}{d!}\le(16e)^d<44^d.
\]
Lift $\phi$ to a block function $\Phi$, and let $\nu$ be the lift of $|\phi_+|/L$, a probability measure on $g^{-1}(1)$. Define
\[
 \Psi(x^{(1)},\ldots,x^{(m)})=\sum_{i=1}^m\Phi(x^{(i)})\prod_{j\ne i}\nu(x^{(j)}).
\]
It is supported on $\dom H$ and orthogonal to $\mathcal P_d$, since each term is orthogonal in its block $i$. On the inputs with one all-ones block only one term survives; these contribute $m$ to the correlation and $m$ to the norm. On the remaining support $\Psi=L\prod_j\nu(x^{(j)})\sum_iS_i$, where $S_i=\operatorname{sgn}\phi_+(|x^{(i)}|)$. Under $\nu^{\otimes m}$ the $S_i$ are independent with mean $1/L$. This part contributes $m$ to the correlation and
\[
 L\,\E\Bigl|\sum_iS_i\Bigr|\le L\sqrt{m+m^2/L^2}\le L\sqrt m+m
\]
to the norm. Hence the ratio is at least $2m/(2m+L\sqrt m)$, which exceeds $1/3$ when $L<4\sqrt m$. Take $d=\min(\lfloor k/8\rfloor,\lfloor\log(4\sqrt m)/\log44\rfloor)$ when this is positive, so that $L<44^d\le4\sqrt m$ and $u(H)\ge d+1$. Otherwise use $u\ge1$. Since $\lfloor k/8\rfloor\ge k/16$, this is the lower bound. The final claim follows from part~(1) of Proposition~\ref{pr:unb} with $k\ge1+\log m$.
\end{proof}

The two central layers amplify the accuracy required of \emph{any} inner promise. The point is to use all edges between the layers: neither sign of an inner dual witness needs to be supported on a single input.
\begin{theorem}[Central layers]\label{th:slice}
Let $g$ be any partial Boolean function. For each integer $m\ge1$, the degree $D=u(\mathrm{SLICE}_{2m-1}\circ g)$ satisfies
\[
 u_{1/\sqrt{6m}}(g)\le D\le u_{1/(6m)}(g)\le 3D.
\]
\end{theorem}
\begin{proof}
Summing the inner polynomials gives the middle inequality. Put $\delta=1/\sqrt{6m}$ and $r=1/\delta$. Suppose $D<u_\delta(g)$. By finite-dimensional duality there is a real measure $\psi$ on $\dom g$ annihilating degree at most $D$, with $\langle\psi,g\rangle>\delta\|\psi\|_1$. Its positive-label and negative-label restrictions have masses $c,-c$ with $c>0$, since it annihilates constants. Divide each by its own signed mass, obtaining signed measures $\sigma_b$ of mass one on the two fibres $b=\pm1$. They agree on every polynomial of degree at most $D$. Write
\[
 L_b=\|\sigma_b\|_1,\qquad \mu_b=|\sigma_b|/L_b,\qquad
 v_b=d\sigma_b/d\mu_b.
\]
Then $L_++L_-<2r$, and under $\mu_b$ the score $v_b$ has mean one and second moment $L_b^2$.

Let $P$ witness $D$. At a central vertex $z$ of label $b$, sample the blocks independently from $\mu_{z_i}$. For each of the $m$ indices with $z_i=b$, the quantity $\E_z[v_b(X_i)P(X)]$ is unchanged on crossing edge $i$ and using the opposite score there: condition on the other blocks and apply moment agreement. Hence the sum of these quantities over all incidences on one layer equals that on the other.

At $z$, put $V=\sum_{i:z_i=b}v_b(X_i)$. Independence gives $\E_z V^2=m^2+m(L_b^2-1)$. Since $0\le L_b\le 2r$ and $r^2=6m$, squaring gives
\[
 \E_z|V|\le\sqrt{m^2+m(L_b^2-1)}\le m+rL_b/3.
\]
Thus $\E_z[VP]$ differs from $bm$ by at most $(m+rL_b/3)/3$: the sampled inputs are all legal. The two layers have the same positive size, so their equal incidence averages would give
\[
 2m\le (2m+r(L_++L_-)/3)/3 < 2m,
\]
a contradiction.

Finally the odd cubic $A(t)=((3+\delta^2)t-t^3)/2$ reduces error $\delta$ to $\delta^2$. For $|t-1|\le\delta$, twice the distances from the lower and upper endpoints of $[1-\delta^2,1+\delta^2]$ are respectively
$(t+2)(\delta^2-(t-1)^2)$ and $(t+2)(t-1)^2+(2-t)\delta^2$, both nonnegative. Apply this once to an inner approximant and use the first inequality.
\end{proof}

\paragraph{Application to total OR.}
For $\mathrm{OR}_k$, equal to $-1$ only at $|x|=0$, and every $k\ge1$,
\[
 u(\mathrm{SLICE}_{2m-1}\circ\mathrm{OR}_k)=\Theta\bigl(\min(k,\sqrt{k(1+\log m)})\bigr).
\]
Indeed the signed error $1/(6m)$ becomes $1/(12m)$ in the $0,1$ convention. For error $\eta$ from $2^{-k}$ to $1/3$, the small-error degree of OR is $\Theta(\sqrt{k\log(1/\eta)})$ \cite[Theorem~1 and Section~2.2]{wolf}. Below that range use monotonicity at $2^{-k}$ and exact degree at most $k$ (for $k=1$ use nonconstancy). Apply Theorem~\ref{th:slice}.

\subsection{Unequal costs on symmetric promises}\label{sec:weighted}
For two complete Hamming layers with equal coordinate costs, the
degree lower bound goes back to Nayak and Wu
\cite[Theorem~1.1]{nw}. Podder, Yao and Ye
\cite[Theorem~1.14 and Lemma~6.3]{pyy} give the hardest-pair
characterization for arbitrary symmetric promises with equal costs.
We extend this characterization to unequal block costs.

Count $+1$ as a one. Suppose $\dom f$ is a union of whole Hamming layers and $f$ is constant on each, with label $f_a$ on layer $a$. The inner blocks need not have equal sizes or identical functions. Assume both outputs occur in every block and sort the costs $w_i=b(g_i)$ in decreasing order. For any decreasing positive vector $v$ put
\[
 M_v(r)=\sum_{i\le r}v_i+\sqrt{r\sum_{i>r}v_i^2}.
\]
Write $w_{>h}$ for the remaining vector after deleting the first $h$ entries.

\begin{thmweighted}
Let $F$ denote the composition of $f$ with these blocks. For either convention, with absolute constants,
\[
 b(F)\asymp
 \max_{\substack{a<b\text{ promised}\\ f_a\ne f_b}}
 \ \min_{0\le h<b-a}
 \frac{M_{w_{>h}}(\min(b,n-a)-h)}{b-a-h}.
\]
The minimum is over integers and the empty maximum is zero. Equivalently, $b(F)$ is within constant factors of the largest ordinary composition degree on two opposite layers, and of the bounded approximate degree of $f$ charging a multilinear monomial on $S$ the cost $\sum_{i\in S}w_i$.
\end{thmweighted}

For a gap threshold with boundaries $a,b$ just the boundary pair suffices. Thus a gap can allow expensive blocks to be ignored, whereas an adjacent pair allows no deletion. In fact the formula itself gives a common cutoff: delete exactly the costs strictly above its value. Every opposite pair, even after projection, then costs at most $5/4$ times that value. The factor is best possible for this rule.

\paragraph{A lower bound from adjacent layers.}
For any partial outer function let $S_w$ have legal negative rows and legal positive columns, with entry $w_i$ at neighbors differing at $i$ and zero otherwise. Then $b(F)\gtrsim\|S_w\|$. Indeed, let $Q$ approximate the ordinary composition in degree $d$. On the tensor product of the spaces in Lemma~\ref{le:wave} let $B$ be the sum of the operators $A_i$ acting on their respective factors. Every unit-vector matrix coefficient of $e^{itB}M_Qe^{-itB}$ is bounded by one and has frequency at most $d$, by adding the bandwidths in each monomial. The complex growth bound of Lemma~\ref{le:extract} and Cauchy's estimate at radius $1/d$ give $\|[B,M_Q]\|\le ed$ (degree zero is immediate).

Only now compress to the orthonormal family $U_z=\bigotimes_i u_{i,z_i}$ of legal singular vectors. Put $L(z)=\langle U_z,M_QU_z\rangle$. Disjoint supports kill all entries at distance greater than one. For neighbors $z,z'$ differing at $i$ the entry is exactly $\lambda_i(L(z')-L(z))$, by the two singular equations of Lemma~\ref{le:wave}. On the opposite-label rectangle this dominates a positive constant times $S_w$, since $\lambda_i\gtrsim w_i$. The norm comparison follows by testing nonnegative vectors.

For layers $p-1,p$ on $l\ge2p-1$ bits of costs $v$, the incidence norm is at least a constant times
\[
 \sum_{j\le p}v_j+\sqrt{p\sum_{j\ge p}v_j^2}.
\]
For the first term fix the other bits to put the transition at $u,u+1$ on the first $p$, with $u=\lfloor(p-1)/2\rfloor$. Uniform unit vectors give $\sqrt{(u+1)(p-u)}\sum_{j\le p}v_j/p$. For the second, the upward incidence map sends the vector $\prod_{j\in A}v_j$ on $(p-1)$-sets to $p$ times the analogous vector on $p$-sets. Its squared norm ratio is $p^2 e_p(v^2)/e_{p-1}(v^2)$, with $e_j$ elementary symmetric. In $p e_p$ each $(p-1)$-set contributes its product times the sum of remaining squared weights, at least $\sum_{j\ge p}v_j^2$.

\paragraph{Deleting expensive blocks and grouping the rest.}
Let $D$ be the largest ordinary degree on an opposite pair. Assume such a pair exists. Take the same $h=\#\{i:w_i>KD\}$ for every pair, where $K$ is a sufficiently large absolute constant. In each pair approximant average the first $h$ blocks against their central laws $\rho_0$. For arbitrary fixed remaining inputs this differs from averaging at \emph{any} prescribed legal signs with the laws $\nu_\pm$ by at most $1/15$: the positive-degree terms in Section~4 sum to at most $\sum_{j\ge1}(C/(Kj))^j$. The assertion is immediate for $h=0$. The central average still has global bound one and degree at most $D$. It has margin at least $4/15$ on both projected layers, since every retained legal input there admits a completion to the original layer.

Put $N=n-h$ and $v=w_{>h}$. Layer $a$ projects to every count in $[\max(0,a-h),\min(a,N)]$. Opposite intervals cannot meet, so $h<b-a$ for every opposite pair. Label their union by inheritance. Each opposite pair $x<y$ of projected counts has ordinary composition degree $O(D)$ by the preceding averaging and amplification. We claim
\[
 M_v(\min(y,N-x))\lesssim D(y-x). \tag{*}
\]
Complementing all signs if needed, write the counts as $k,k+t$ with $N\ge2k+t$. Write $k=(p-1)t+u$, $0\le u<t$, and $l=\lfloor(N-u)/t\rfloor\ge2p-1$. Group the first $lt$ blocks consecutively in groups of $t$, fixing the rest to legal inputs with exactly $u$ ones. Require each group's outputs to agree and return their common value. By Theorem~\ref{th:main} this new inner function costs at least a constant times $v_{jt}$ in group $j$: the two-point outer promise has degree one. No physical variables have been identified. The group counts are $p-1,p$, so the incidence bound gives
\[
 \sum_{j=1}^p v_{jt}+\sqrt{p\sum_{j=p}^l v_{jt}^2}\lesssim D.
\]
For $r=k+t=pt+u$ we have
\[
 \sum_{i\le r}v_i\le t\left(v_1+\sum_{j=1}^p v_{jt}\right),\qquad
 \sum_{i>r}v_i^2\le 2t\sum_{j=p}^l v_{jt}^2.
\]
Indeed the final remainder after $lt$ has fewer than $2t$ blocks. Now $r<2pt$ and $v_1\le KD$, proving $(*)$. Taking $x=a,y=b-h$ proves that the displayed maximum in the theorem is $O(D)$.

\paragraph{A general upper bound by vectors.}
For any partial outer function suppose that legal strings have real Hilbert vectors $u_{z,i}$ satisfying
\[
 \sum_{i:z_i\ne z'_i}\langle u_{z,i},u_{z',i}\rangle=1
 \quad(f(z)=-1,\ f(z')=1),\qquad
 \sum_i w_i\|u_{z,i}\|^2\le W.
\]
Then even wildcard composition has degree $O(W)$. Indeed apply the vector part of Section~\ref{sec:margins} below with costs $w_i$ and all margins $1/3$ (so the vector budget there is $3W$). Substitute the inner approximants. Defined legal blocks have the required signs, and resolving any subset of wildcards preserves a forced answer. The proof of the vector bound does not use the layer formula.

\paragraph{A sharp common cutoff.}
Let $B$ be the maximum of the minima in Theorem~1$'$. There is nothing to prove if there are no opposite pairs. For the upper bound choose $h=\#\{i:w_i>B\}$, $N=n-h$ and $v=w_{>h}$, independently of any approximating polynomial. Fix an opposite pair $a<b$, put $g=b-a$, $r=\min(b,n-a)$ and choose a minimizing deletion $j<g$. Its numerator is at most $(g-j)B$. Since $r\ge g$, the terms from $j+1$ through $g$ alone would exceed that budget if $h\ge g$. Hence $h<g$.

If $j\le h$, deleting the extra $h-j$ terms saves at least $(h-j)B$ and cannot increase the square root. Otherwise put $d=j-h$, $G=g-j$ and $t=(G+d)/G$. Restoring $d$ terms costs at most $dB$ in the leading sum. The tail sum of squares is unchanged and its multiplier grows by $\sqrt{(r-h)/(r-j)}\le\sqrt t$. Thus
\[
 \frac{M_v(r-h)}{g-h}\le B\frac{t-1+\sqrt t}{t}\le\frac54 B,
\]
where the last inequality is $(\sqrt t-2)^2\ge0$.

Project the layers as before. For projected counts $x,y$ the gap increases from $g-h$ to $y-x$, while the radius increases from $r-h$ to $\min(y,N-x)$ by at most the same amount. The ratio $M_v(q)/q$ is nonincreasing for positive integer $q$: both the prefix average and the square root of the tail sum of squares divided by $q$ decrease. Since the radius starts at least as large as the gap, we get
\[
 M_v(\min(y,N-x))\le\tfrac54 B(y-x). \tag{**}
\]
The same argument at any fixed deletion shows that moving either original boundary outward can only decrease the minimized ratio. This proves the boundary assertion for gap thresholds.

For sharpness take layers $0,4$ and three weights $k+1$ followed by $1+k^2$ unit weights, $k\ge1$. At deletion $j\in\{0,1,2,3\}$ the numerator is $(3-j)(k+1)+1+k\sqrt{4-j}$. Thus $B=k+1$ by taking $j=3$, whereas the strict cutoff deletes nothing and costs $(5B-1)/4$. This tests the specified rule, not the best choice of a common deletion.

\paragraph{One witness for all layers.}
Let $a,b$ be the counts of the negative and positive strings, respectively, not necessarily in increasing order. We give finite real vectors whose inner product is $1/(b-a)$ whenever $|b-a|\ge\delta>0$. Put $L=\lceil\delta/2\rceil$ and $q_j=1/(b-j)$ if $|b-j|\ge L$, zero otherwise. For $0\le j<N+L$ use the two-coordinate blocks
\[
 U_a(j)=\frac{\mathbf 1_{\{a\le j<a+L\}}}{L}
 \left(1,\frac{a+L-1-j}{L}\right),\qquad
 V_b(j)=(q_j,-Lq_jq_{j+1}).
\]
Since $|b-a|\ge 2L-1$, no reciprocal in the row window is cut off. Write $F_j=-(a+L-j)q_j/L$. In the window the block inner product equals $F_{j+1}-F_j$: use $q_j-q_{j+1}=-q_jq_{j+1}$ except at the last site, where the second row coordinate vanishes. Summing gives $q_a$.

The row squared norm is at most $2/L$. Each column block contributes at most $2q_j^2$, and each of the two tails contributes at most $\sum_{k\ge L}k^{-2}\le L^{-2}+L^{-1}\le 2/L$ to $\sum_j q_j^2$. Scaling rows by $\sqrt2$ and columns by $1/\sqrt2$ bounds both squared norms by $4/L\le8/\delta$.
For counts at most $2m$ give zero bits scale $\sqrt{p_i}$ and one bits scale $1/\sqrt{p_i}$, negating the zero scale on the positive side. Put $p_i=1$ on the first $m$ coordinates and $p_i=cv_i$ thereafter, with $c=\sqrt{m/\sum_{i>m}v_i^2}$ when the tail is nonempty. The signed sum over disagreements is $b-a$, which cancels the reciprocal. Before the scalar factor the cost is at most
$\sum_{i\le m}v_i+c\sum_{i>m}v_i^2+2m/c\le3M_v(m)$,
omitting both terms involving $c$ if the tail is empty. Thus each string costs at most $24M_v(m)/\delta$ on this rectangle.

Use separate orthogonal slots for disjoint rectangles of opposite pairs, extending vectors by zero outside each side. Split at $N/2$. For comparisons within the upper half count zeros instead. Within either half, for dyadic $1\le m\le N/2$ split the available counts into bands
\[
 H=[m,2m),\qquad J=[m/2,m),\qquad K=[0,m/2).
\]
Use $H\times H,H\times J,J\times H$ and $H\times K,K\times H$, intersected with the corresponding negative and positive counts. The larger count determines the scale uniquely. In the first three rectangles $(**)$ permits $\delta\gtrsim M_v(m)/B$: for $m\le r$ we have $M_v(m)\le2M_v(r)$ by bounding $\sqrt{m\sum_{m<i\le r}v_i^2}$ by $\sum_{i\le r}v_i$ using monotonicity. Each string participates at only constantly many such scales.

In the last two rectangles take $\delta=m/2$. If $m_0$ is the first nonempty such scale on that half, $(**)$ gives $M_v(m_0)\lesssim Bm_0$. Since $v_1\le B$, this gives $\sum v_i^2=O(B^2m_0)$ by splitting at $m_0$. Thus $M_v(m)/m\le 2\|v\|_2/\sqrt m=O(B\sqrt{m_0/m})$, summable even for a string occurring at every larger scale. For the two cross-half rectangles use $m=N$: the radius in $(**)$ is at least $N/2$, so the total weight is at most twice its leading sum. These slots also cost $O(B)$. Each opposite pair shares exactly one slot. Ignoring the deleted bits therefore gives a witness of cost $O(B)$ on the original promise. Together with $B\lesssim D$ and the restriction lower bound this proves the theorem for both conventions.

Finally replace block $i$ by parity on $w_i$ bits. Its degree is $w_i$ by orthogonality. Substitution and averaging over uniform parity fibres identify ordinary composition degree exactly with weighted bounded degree: only products of complete blocks survive averaging. This gives the last equivalence.
\hfill$\square$

\paragraph{Degenerate blocks.}
An empty inner promise makes ordinary composition empty. Otherwise fix nonempty constant blocks to their legal signs and remove them. For wildcards also universally quantify empty blocks, retaining a string only if every such completion is legal with a common sign. These reductions preserve degree: restrict removed blocks to legal representatives when possible for one direction, and ignore them for the other. Illegal constant blocks only strengthen the completion requirement. Symmetry persists on the remaining coordinates.

\subsection{Unequal margins and square certificates}\label{sec:margins}

For $t\in[-1,1]^n$ read the sign of $t_i$ if $|t_i|\ge\gamma_i$, and allow either sign otherwise. Call $t$ forced if every completion is legal for $f$ with the same label. Charge $t^\beta$ the cost $\sum_i\mu_i\beta_i$, counting repetitions.

\begin{thmmargin}
Let $\mu_i>0$, $0<\gamma_i\le1$, and $w_i=\mu_i/\gamma_i$. For any partial $f$ admitting the disagreement vectors above at cost $W\ge0$ with weights $w$, there is a real polynomial $P$ of cost $O(W)$ with signed margin at least $3/5$ at every forced point and identities
\[
 \frac{1+P}{2}=m^2,\qquad
 \frac{1-P}{2}=\sum_l p_l^2+\sum_i(1-t_i^2)\sum_l q_{il}^2 .
\]
Every summand, including its displayed multiplier, has cost $O(W)$. In particular $|P|\le1$ on the entire real cube.

For a union of complete layers with arbitrary layer labels, index the coordinates so that $w_i$ is nonincreasing, moving $\mu_i,\gamma_i$ together. Let $B$ be the formula of Theorem~1$'$ at these weights. Let $e$ be the least common budget for $P$ and the displayed summands at margin $3/5$ on forced points. Let $d$ be the least cost without certificates, testing margin $1/3$ only when all signs are known and legal, but retaining the bound on the entire cube. Both minima are attained and
\[
 B\lesssim d\le e\lesssim B.
\]
The same comparison holds for any intermediate accuracy requirement, including margin $3/5$ on fully known legal signs alone.
\end{thmmargin}

\begin{proof}
A constant suffices if at most one label occurs. Otherwise $W\ge\min_i w_i$ by Cauchy--Schwarz. We may restrict the vectors to their finite-dimensional span. First require the margin on just a finite set of forced points. The certificates will be polynomial identities from the outset.

\paragraph{From signs to differences.}
For $z=t_i/\gamma_i$ let $(a(z),b(z))$ be the normalization of $(h(1-z),h(1+z))$, where $h(x)=x_+^2$; write $\rho(z)$ for the normalizing denominator. The rotation with rows $(a,-b),(b,a)$ has first column supported on allowed signs, in order $-,+$. We need
\[
 a(z)b(y)-b(z)a(y)=(z-y)\langle L(z),R(y)\rangle
\]
with both squared norms bounded by an absolute constant, independently of the range of $z,y$.

On nonnegative arguments $K(u,v)=uv/(u+v)$, with $K(0,0)=0$, is a Gram kernel on finite sets: eliminating a positive pivot $r$ leaves $K(u,v)(u-r)(v-r)/((u+r)(v+r))$, so use induction. Its diagonal is $u/2$. Directly by signs,
\[
 h(p)-h(q)=(p-q)J(p,q),\qquad
 J(p,q)=p_++q_+-K(p_+,q_-)-K(p_-,q_+),
\]
where $p_-=(-p)_+$. Thus $J$ has bounded left and right factors for $|p|,|q|\le3$, using separate summands for the four terms. For $|z|,|y|\le2$ the required inner product is
\[
 -\big[J(1-z,1-y)b(y)+J(1+z,1+y)a(y)\big]/\rho(z).
\]
Here $\rho(z)\ge1$. For $z>2$ only $y<1$ contributes; use
$-a(y)K((z-3/2)^{-1},(3/2-y)^{-1})$.
For $z<-2$ only $y>-1$ contributes; use
$-b(y)K((-3/2-z)^{-1},(y+3/2)^{-1})$.
The kernel arguments are at most two. Add the transposes of these last two rectangles restricted to $|z|\le2$, placing each indicator on its own side. This also specifies factors at equality without division by zero.

Write $R_t$ for the tensor product of the rotations and $s_t=R_t e_{0^n}$. For negative $t$ and positive $u$ expand $1=s_t^{\mathsf T}R_t R_u^{\mathsf T}s_u$ over supported strings $x,y$ and insert the disagreement identity. For coordinate $i$ and ordered disagreement $(x_i,y_i)$ factor the off-diagonal rotation entry as $(t_i-u_i)$ times the inner product above, splitting $1/\gamma_i$ evenly between the factors and placing the appropriate sign on the left. Tensor the left factor with
\[
 \sum_{x:x_i\ {\rm fixed}}s_t(x)\,u_{x,i}\otimes
 \bigotimes_{k\ne i}R_{t,k}^{\mathsf T}e_{x_k},
\]
and use the corresponding right factor and sum for $u,y$. Use separate slots for the two orientations. The last tensors are orthonormal within a slot, so the resulting vectors satisfy
\[
 \sum_i(t_i-u_i)\langle v_i(t),v_i(u)\rangle=1,\qquad
 \sum_i\mu_i\|v_i(t)\|^2\le C\sum_x s_t(x)^2\sum_i w_i\|u_{x,i}\|^2\le CW
\]
on the respective sides, with $C\ge1$. Vectors on unsupported strings can be set to zero.

\paragraph{A real recurrence with unequal delays.}
Take $\lambda\min_i\mu_i\ge1$, $r_i=\lceil\lambda\mu_i\rceil$ and $W'=2C\lambda W\ge1$. Then $\sum_i r_i\|v_i(t)\|^2\le W'$. Give each coordinate four copies of its vector space with form $\operatorname{diag}(1,1,\delta,\delta)$, $\delta=1-t_i^2$. Writing $x=t_i$, use
\[
 D_x(a,b,c,d)=(-xb-\delta d,-xa-\delta c,-b+xd,-a+xc).
\]
This involution preserves the form, negates $\xi_x=(1,x,0,1)$ and fixes $\eta_x=(-x,1,-1,0)$, both of squared length two. These identities hold even at the semidefinite endpoints.

Adjoin a unit scalar coordinate $e$. Put $\alpha^2=40W'$ and form negative and positive tests $e+v,e+h$, respectively, with
\[
 v_i=-\alpha v_i(t)\otimes\xi_{t_i},\qquad
 h_i=\alpha^{-1}v_i(u)\otimes\eta_{u_i}.
\]
On the scalar and first two copies alone their cross product is zero by the difference identity. There take the constant reflection $A$ negating the span of the restricted negative tests and fixing its orthogonal complement. Extend it by identity on the third copies and negation on the fourth. Thus $A$ negates the full negative tests, fixes the positive ones and preserves every input form.

Start with $s_0=1$ and $b_{i,k}=0$ for $k<0$, using $b_{i,k}$ now for an entire quadruple. Set
\[
 (s_{j+1},b_j)=A\big(s_j,(D_{t_i}b_{i,j-r_i})_i\big),\qquad
 B_{i,j}=\sum_{k=j-r_i}^{j-1}b_{i,k}.
\]
Replacing each oldest entry gives the polynomial identity
$s_j^2+\sum_i\sum_{k=j-r_i}^{j-1}\|b_{i,k}\|_t^2=1$.
At a positive input testing against $e+h$ gives $s_j+\langle h,B_j\rangle_t=1$ by induction. At a negative input testing against $e+v$ gives
$s_j+s_{j+1}=\langle v,B_j-B_{j+1}\rangle_t$.
For either test component $q$, Cauchy--Schwarz gives
\[
 |\langle q,B_j\rangle_t|^2\le
 \Big(\sum_i r_i\|q_i\|_t^2\Big)(1-s_j^2).
\]
On positives $(1-s_j)^2\le(1-s_j^2)/20$, hence $s_j\ge9/10$. On negatives the squared bound is at most $80(W')^2$.

Take $T=\lceil25W'\rceil$, $m=\sum_{j=0}^{T-1}(s_j+s_{j+1})/(2T)$ and $P=2m^2-1$. On negatives telescoping from $B_0=0$ gives $|m|\le 20W'/(2T)\le2/5$; on positives $m\ge9/10$. These imply the stated margin. With trapezoid weights $\theta_0=\theta_T=1/(2T)$ and $\theta_j=1/T$ inside,
\[
 1-m^2=\sum_{j=0}^T\theta_j\big[(s_j-m)^2+(1-s_j^2)\big].
\]
Substitute the energy identity to get the second certificate. Charging $t_i$ weight $r_i$, the first two entries of $b_{i,j}$ have degree at most $j$, the last two at most $j-r_i$ (zero for negative budget), and $s_{j+1}$ at most $j$. Indeed $D$ raises the active budget by at most $r_i$, including the quadratic multiplier on a hidden entry, and $A$ mixes only active and scalar entries. Thus each summand costs at most $2(T-1)$ in these weights, hence at most $2(T-1)/\lambda=O(W)$ in the original weights.

\paragraph{Simultaneous validity.}
Compress each sum of squares separately by factoring its Gram matrix in the allowed root monomials, using at most their number of squares and padding by zeros. On a fixed product grid inside $(-1,1)^n$ with $T$ distinct nodes per axis, the identities bound $m$, every ordinary root and every generator root (for the last, divide by $\sqrt{1-t_i^2}$). Evaluation is injective there since the individual degrees are below $T$. All coefficients thus lie in one compact box independent of the finite set of tests. The identities and each margin constraint are closed. Finite intersection supplies a single certificate for all forced points.

\paragraph{Matching lower bound on layers.}
The vector construction for Theorem~1$'$ uses only positive real costs, giving the upper bound. Minima exist: below any feasible budget there are only finitely many values of $\sum_i a_i\mu_i$ with $a_i$ nonnegative integers. Tighten the budget to the largest monomial cost used, counting squares twice and adding $2\mu_i$ for a nonzero generator multiplier. This also works without certificates.

For the converse let $C$ be the lower-bound constant in $B\le C\,b(F)$ from Theorem~1$'$. Let $m_i=2p_i-1$ be the largest odd integer at most $1/\gamma_i$. Then $1\le4\gamma_i p_i$. On the two central layers $p_i-1,p_i$ of $m_i$ bits, use labels $-,+$ respectively. The bounded degree $d_i$ of this promise satisfies $p_i\le C d_i$ by the unit-weight adjacent-layer bound. Choose $\lambda>0$ with $\lambda w_i\ge1$ for all $i$, and put
\[
 M=\prod_i d_i,\qquad L=M\lambda,\qquad
 k_i=(M/d_i)\lceil\lambda w_i\rceil .
\]
Replace each bit of the central promise by a disjoint $k_i$-bit parity. The resulting inner degrees are exactly $k_i d_i=M\lceil\lambda w_i\rceil$ by parity-fibre averaging. Thus they are already in the required order and dominate $Lw_i$. Also $k_i\le 2Lw_i/d_i\le8CL\mu_i$.

Substitute for $t_i$ the average of these $m_i$ parities. It is bounded by one everywhere and on legal blocks equals the required sign times $1/m_i$, of magnitude at least $\gamma_i$. A weak approximant of cost $D$ therefore gives an ordinary composition approximant of degree at most $8CLD$. Monotonicity and homogeneity of the formula give
\[
 LB\le C\,b(F)\le 8C^2LD.
\]
Only the opposite complete layers used in $B$ are needed for this direction; other inputs can be arbitrary. Boundedness outside the promise matters: at unit margins and costs, layers $0,1$ alone admit the exact affine fit $2\,\mathrm{wt}-1$, whereas the formula gives $\sqrt{n-1}+1$.
\end{proof}

\subsection{Unequal costs on arbitrary promises}\label{sec:profile}
Sherstov \cite[\S3]{weightedprecedent} introduced the same weighted
monomial degree for total outer functions. His composition bounds
use threshold degree or inner approximation at an error depending
on the outer function. Here the prices are the constant-error bounded
approximate degrees of the inner functions. We also ask how much
of the weighted degree can be recovered from the composition
(Section~\ref{sec:unequal-recovery}).

For positive real costs $w_i$ write $\deg_w p$ for the maximum of $\sum_i w_i\alpha_i$ over monomials $x^\alpha$ of $p$, with degree zero for constants. Define $b_w(f)$ by replacing ordinary degree with $\deg_w$ in the definition of $b(f)$. Multilinearization still cannot increase cost.

Suppose $\deg_w p\le d$ with $d>0$. Ignore unused coordinates; in particular no cost above $d$ occurs. For $g=0,1,\ldots$ put
\[
 I_g=\{i:d2^{-g-1}<w_i\le d2^{-g}\},\qquad
 d_g=\max_{x^\alpha\text{ in }p}\sum_{i\in I_g}\alpha_i,\qquad
 K=1+\sum_{g\ge0}2^{-g}d_g,
\]
taking missing degrees to be zero. The maxima may come from different monomials. Always $d_g\le 2^{g+1}$; for multilinear $p$ also $d_g\le n$, so splitting at $g=\lceil\log_2 n\rceil$ gives $K=O(\log(2+n))$. The latter estimate need not hold on the real cube: with costs $w_{g+1}=2^{-g}$, the polynomial $n^{-1}\sum_{g=0}^{n-1}T_{2^g}(x_{g+1})$ has unit bound, weighted degree one and $K=n+1$, where $T_k(\cos\theta)=\cos(k\theta)$.

\begin{thmprofile}
Let $n\ge1$ and $|p|\le1$ on $[-1,1]^n$, with the degree bound above. There are a smooth $H:[-1,1]\to[-1,1]$ equal to $\operatorname{sgn}$ on $|t|\ge1/3$ and a real polynomial $R$ such that
\[
 \|R-p(H(x_1),\ldots,H(x_n))\|_\infty\le1/32,\qquad
 \deg_w R=O(d\log(2K)).
\]
In fact one may replace $K$ by $K_*=1+\sum_{0\le g<G}2^{-g}d_g$ with $G=\lceil 2\log_2 n\rceil$, giving degree $O(d\log\log(4+n))$ even without multilinearity. For any prescribed smooth map $H:[-1,1]\to[-1,1]$ and any $\epsilon>0$ the same error is attainable in degree $O_{H,\epsilon}(dK_*^\epsilon)$.

In particular, if $w_i=b(g_i)>0$, then for either composition convention and any partial $f$,
\[
 b\bigl(f\circ(g_1,\ldots,g_n)\bigr)
 \le O\bigl(b_w(f)\log\log(4+n)\bigr).
\]
For $d=b_w(f)>0$ the sharper $O(d\log(2K_*))$ bound holds with the profile of any optimal multilinear approximant for $f$.
\end{thmprofile}

\begin{proof}
We treat classes $g<G$ together within each class, but the very cheap coordinates $w_i\le d2^{-G}\le d/n^2$ one at a time. This lets us pay an additive degree in each cheap coordinate rather than charging its full class maximum. We use the same rounding function for both parts.

\paragraph{A small smooth correction.}
Put $\delta=2^{-20}/K_*$. We first arrange a polynomial $B$ of degree at most $L=O(\log(1/\delta))$ and a smooth rounding $H$ such that
\[
 H=B+\sum_{j\ge0}\Delta_j,\qquad
 \deg\Delta_j\le 2^j,\qquad
 \|\Delta_j\|_\infty\le 2^{-20}\delta^3\,2^{-8j}.
\]
Take $B=M_L$ for odd $L$, and let $\chi$ be a fixed smooth cutoff in $[0,1]$, zero for $|t|\le1/4$ and one for $|t|\ge1/3$. Set $H=(1-\chi)B+\chi\operatorname{sgn}$. On each of the two intervals $|t|\ge1/4$ Hoeffding's inequality gives $|B-\operatorname{sgn}|\le 2e^{-L/32}$. Iterating Markov's polynomial inequality on each interval through nine derivatives gives
$\|H-B\|_{C^9}\le C L^{18}e^{-L/32}$.
Use the Chebyshev series of $H-B$, grouping degrees zero and one in $\Delta_0$ and degrees $(2^{j-1},2^j]$ in $\Delta_j$ for $j\ge1$. Nine integrations by parts as in Lemma~\ref{le:round} give the required bounds for a sufficiently large absolute multiplier in $L$.

\paragraph{Truncation in one class.}
Let $P$ be the current polynomial, with real-cube norm $M$. Processing other classes does not increase its degree in any unprocessed class. In class $g<G$ substitute
\[
 B(x_i)+\sum_{\ell=0}^J z_\ell\Delta_\ell(x_i)
 \quad(i\in I_g),\qquad m_g=\max(d_g,2^{g/2}).
\]
Keep powers $z^\alpha$ with $\alpha_j\le u_j=\delta m_g4^{-j}$ for every $j$, then put all $z_j=1$. As in Lemma~\ref{le:round} this stabilizes for large $J$ and the untruncated substitution converges uniformly to the exact one.

Group discarded terms by the largest violating index $j$. Set earlier variables to one before taking absolute values, and use circles of radii $r_\ell=128\cdot2^\ell/\delta$ for $\ell\ge j$. Each varying argument is within
\[
 \sum_{\ell\ge j}(1+r_\ell)\|\Delta_\ell\|_\infty
 \le 131\cdot 2^{-20}\delta^2\,2^{-7j}
\]
of $H(x_i)$. Fixing all other coordinates real, Lemma~\ref{le:tube} bounds the modulus by $M2^{u_j}$ since $\sqrt{262}\,2^{-10}<\log 2$ and $d_g\le m_g$. With $N=1+\lfloor u_j\rfloor$, Cauchy's estimate bounds the group by
\[
 M2^N r_j^{-N}\prod_{\ell=j}^J(1-r_\ell^{-1})^{-1}
 \le M\,\frac{\delta}{32}2^{-j}64^{-\lfloor u_j\rfloor}.
\]
Here the product is at most two since the sum of inverse radii is at most $1/64$. Using $64^{-\lfloor u\rfloor}\le\min(1,1/u)$ and splitting the sum at $2^j=\sqrt{\delta m_g}$ gives error at most $M\eta_g$, where
\[
 \eta_g=\frac{\delta}{8}\min\{1,(\delta m_g)^{-1/2}\},\qquad
 \sum_{g<G}\eta_g\le\frac{\delta}{8}\bigl(2\log_2(1/\delta)+8\bigr)<10^{-5}.
\]
Indeed, after $g=2\log_2(1/\delta)$ the bound from $m_g\ge2^{g/2}$ decays geometrically with ratio $2^{-1/4}$.

\paragraph{Very cheap coordinates.}
Set $m=32n$. For one such coordinate expand $P=\sum_{k\ge0}a_k T_k(x_i)$, with coefficient polynomials in the remaining variables. Chebyshev orthogonality gives $\|a_k\|_\infty\le2M$. Leave $T_0$ unchanged. For each $k\ge1$ approximate $T_k(H(x_i))$ by the same truncation, now with $u_j=(k+m)4^{-j}$ and $r_\ell=128\cdot 2^{4\ell}$. The distance bound becomes
\[
 \sum_{\ell\ge j}(1+r_\ell)\|\Delta_\ell\|_\infty
 \le138\cdot2^{-20}2^{-4j}.
\]
Thus the modulus bound is at most $2^{k4^{-j}}\le 2^{u_j}$ by Lemma~\ref{le:tube}, and the inverse radii still sum to less than $1/64$. The resulting polynomial has degree at most $Lk+\sum_j2^ju_j=(L+2)k+2m$. Writing $a=k+m$, its error is at most
\[
 \frac1{32}\sum_{j\ge0}16^{-j}64^{-\lfloor a4^{-j}\rfloor}
 \le \frac{1}{32a^2}\left(\frac43+\frac{16}{15}\right)
 <\frac1{8a^2}.
\]
For $4^j\le a$ use $64^{-\lfloor u\rfloor}\le u^{-3}$ for $u\ge1$ and sum $4^j/a^3$; for $4^j>a$ sum $16^{-j}$. The error for the coordinate is therefore at most $(M/4)\sum_{k\ge1}(k+m)^{-2}\le M/(4m)$.

\paragraph{Combining the substitutions.}
Each exact substitution is a contraction in the uniform norm. A step with relative error bound $\eta$ increases the current norm by a factor at most $1+\eta$. Telescoping against the exact substitutions therefore bounds the final error by
\[
 \prod_{g<G}(1+\eta_g)\,(1+1/(4m))^n-1
 \le \exp(10^{-5}+1/128)-1<1/32.
\]
For the degree, follow any original monomial through these linear operations. Expanding a power in the Chebyshev basis never increases its degree. The base factors in the classes and the terms proportional to $k$ in the cheap coordinates together cost at most $(L+2)d$. The additional cost is at most
\[
 \sum_{g<G} d2^{-g}\sum_{j\ge0}2^j\delta m_g4^{-j}
   +2m\sum_{w_i\le d2^{-G}}w_i
 \le 2d\delta(K_*+4)+64d,
\]
since $\sum_{g\ge0}2^{-g/2}<4$. This gives the claimed degree, as $K_*\le\min(K,1+2G)$.

For prescribed $H$, take $B$ to be its Chebyshev truncation through degree $L$. For every fixed $s>0$, $\|H-B\|_{C^9}=O_{H,s}(L^{-s})$: the coefficients decay faster than every inverse power, and Markov's inequality bounds the first nine derivatives of $T_k$ by $O(k^{18})$ for $k\ge1$. Taking $s>3/\epsilon$ and $L$ a sufficiently large multiple of $K_*^\epsilon$ gives the same correction bounds. Nothing else in the argument changes.

\paragraph{Composition.}
The case $b_w(f)=0$ is immediate. Otherwise apply the freely chosen rounding to an optimal multilinear outer approximant. Substituting inner approximants of degrees $w_i$ costs at most $\deg_w R$ in ordinary degree. Divide by $33/32$ to restore the unit bound. Legal coordinates round to their exact signs; on a forced wildcard input multilinear interpolation averages over completions with the same legal label. Thus the margin is at least $(1/3-1/32)/(33/32)=29/99$ under either convention. Amplify as in Section~1. For zero-cost blocks first use the reductions at the end of Section~\ref{sec:weighted}; they do not require symmetry.
\end{proof}

\paragraph{A joint profile.}
The maxima $d_g$ can exaggerate the cost of processing any one monomial. Write $b_g(a)$ for the degree of $x^a$ in class $g$, and put
\[
 J_*=\min\left\{K_*,\ 1+\left(\max_{a:x^a\text{ in }p}
        \sum_{g<G}2^{-g}\sqrt{b_g(a)m_g}\right)^2\right\}
\]
with empty maximum zero. Both degree bounds of Theorem~1$''$ hold with $J_*$ in place of $K_*$. Indeed, take $\delta=2^{-20}/J_*$. The error estimates use only $\delta\le2^{-20}$. In each surviving term from $x^a$ we have both $\sum_j\alpha_j\le b_g(a)$ and $\alpha_j\le\delta m_g4^{-j}$. Thus
\[
 \sum_j2^j\alpha_j\le4\sqrt{b_g(a)\delta m_g}.
\]
Omit zero classes and split at $2^j=\sqrt{\delta m_g/b_g(a)}$. Below the split use the total count, above it sum $\delta m_g2^{-j}$, also when the split lies below one. Hence the extra class cost is at most $4d\sqrt{\delta J_*}$ when the second expression defines $J_*$; otherwise use the original bound. For example, take $2^g$ variables of cost $2^{-g}$ in group $g$, $0\le g<G_0$. Let each monomial use a full group and $\lceil2^{g/2}\rceil$ variables in every other group, with every group full in some monomial. Take $d=8$, so group $g$ lies in class $g+3$. The geometric sum bounds $J_*$ by a constant even though $K_*$ grows linearly in $G_0$.

\paragraph{A limitation of scalar truncation.}
One might encode all integer costs by a single variable and flatten $z^w$ at one by replacing it with $2z^w-z^{2w}$. A growth estimate $\exp(Cr|1-z|)$ on the unit disk, even with a unit bound on $[0,1]$, does not by itself justify truncating at degree $O(r)$ to recover the value at one. Indeed, for $r=2^J$ let
\[
 \Phi(z)=\prod_{j=0}^J(2z^{2^j}-z^{2^{j+1}})^{r/2^j}.
\]
We have $0\le\Phi\le1$ on $[0,1]$ and $\Phi(1)=1$, but the vanishing order at zero is $(J+1)r$. For $|z|\le1$ use $2u-u^2=1-(1-u)^2$ to obtain
\[
 |\Phi(z)|\le\exp\left(\sum_{j=0}^J\frac{r}{2^j}
       \min\{4,2^{2j}|1-z|^2\}\right)
 \le\exp(Cr|1-z|),
\]
by splitting at $2^j|1-z|=1$. This only obstructs an argument using these scalar bounds; it gives no lower bound on the loss in weighted rounding.

\begin{adaptiveprofile}
Let the $g_i$ be total and nonconstant. Set $w_i=b(g_i)$, $W=b_w(f)$ and $D=b(f\circ(g_i)_i)$. Fix a multilinear witness $P$ of price $W$ before choosing the precisions. Ignore unused wires and now use increasing bins $I_j=\{i:2^j\le w_i<2^{j+1}\}$, with $J$ the occupied indices. Put $d_j=\max_{S\in\operatorname{supp}\widehat P}|S\cap I_j|$. For arbitrary $0\le\delta_j\le1/64$ put $b_i'=b_{\delta_j}(g_i)$ in bin $j$, $H_j=\max_{i\in I_j} b_i'/w_i$ and $H=\max_{j\in J}H_j$. Then
\[
 D\le267HW+192\sum_{j\in J}H_j 2^j d_j\sqrt{\delta_j}
 \le W\Bigl(267H+192\sum_{j\in J} H_j\sqrt{\delta_j}\Bigr).
\]
In particular the common precision $1/(64|J|^2)$ gives $D\le291HW$ for nonempty $J$. Ordinary and wildcard composition coincide here.
\end{adaptiveprofile}
\begin{proof}
Empty maxima are zero and the constant case is immediate. Put $N=\lfloor\log_2 W\rfloor$. Choose degree-$b_i'$ witnesses $u_i$. Totality gives $1-2\delta_j\le|u_i|\le1$ on every input. In one bin substitute
\[
 h_i(t)=u_i(1-(1-u_i^2)t)^{-1/2},\qquad
 k_j=\lceil16d_j\sqrt{\delta_j}\rceil+9+N-j.
\]
Truncate the whole bin polynomial in the common parameter $t$ through $k_j$ and evaluate at one. For $\delta_j=0$ take $k_j=0$. Without truncation the substitution gives the exact signs.

On $|t|\le2$ the binomial series gives
$|h_i(t)-\operatorname{sgn}u_i|\le2\delta_j+(1-8\delta_j)^{-1/2}-1\le12\delta_j$.
Thus $h_i=(\zeta_i+\zeta_i^{-1})/2$ with $1\le|\zeta_i|\le1+10\sqrt{\delta_j}$. A class polynomial of degree $d_j$ and cube norm $M$ then has modulus at most $M(1+10\sqrt{\delta_j})^{d_j}$. Indeed apply maximum modulus on the product of annuli with reciprocal radii, using inversion to move each boundary point to its outer circle. On the common radial line $\zeta_i=\lambda e^{\mathrm i\theta_i}$ divide by $\lambda^{d_j}$ and apply maximum modulus outside the unit disk. Cauchy's estimate bounds the discarded sum at one by $M2^{j-N-9}$ since $10\le16\log 2$.

Every step preserves multilinearity and the degree bounds in the remaining variables, and exact substitution is contractive. Thus the total uniform error is at most $\prod_{j\in J}(1+2^{j-N-9})-1\le e^{1/256}-1\le1/128$. The result has norm at most $33/32$ and legal signed value at least $1/3-1/128$. Applying $(3v-v^3)/2$ restores norm one and margin $1/3$.

The coefficient of $t^s$ in $h_i$ has degree at most $(1+2s)b_i'$. Thus before the cubic the degree is at most $HW+4\sum_j H_j 2^j k_j$. Use $\sum_{j=0}^N 2^j(10+N-j)\le22W$ and $2^j d_j\le W$ to obtain the two inequalities.
\end{proof}

\subsection{Fractional changes on arbitrary promises}\label{sec:packing}

For a legal input $x$ of a partial Boolean function $f$, place masses $\lambda_z\ge0$ on legal inputs of opposite value. Put $c_i=\sum_{z:z_i\ne x_i}\lambda_z$. Write $B(f,x;a)$ for the maximum total mass subject to $c_i\le a_i$, for nonnegative capacities $a_i$. Empty opposite sets give zero. Each change touches a coordinate, so this finite maximum exists.

\paragraph{A support-sensitive bound.}
For any multilinear approximant $Q$ in the definition of $b(f)$,
\[
 \sum_z\lambda_z\le \frac{3\pi^2}{4}
 \left(\max_{S\in\operatorname{supp} Q}\sum_{i\in S}\sqrt{c_i}\right)^2.
\]
Here the support consists of monomials. In particular $B(f,x;(w_i^2)_i)\le (3\pi^2/4)b_w(f)^2$. No adjacent pair need be legal.

\begin{proof}
We adapt the Chebyshev interpolation in \href{https://github.com/anthropics/crypto-notes/blob/main/notes/000140-aaronson-ambainis-proof/tex/certificates.tex}{the fractional-certificate argument} to unequal coordinate loads. Orient $p=(1\pm Q)/2$ so $p(z)-p(x)\ge1/3$ at every opposite input. Repeat each change $\lfloor M\lambda_z\rfloor$ times, giving each copy a selection bit. At coordinate $i$ touched by some copy put $D_i=\lceil\pi\sqrt{M c_i}/2\rceil$. If $u_i$ selected copies touch this coordinate, independently flip its bit from $x_i$ with probability
\[
 \frac{1-T_{D_i}(1-u_i(1-\cos(\pi/D_i)))}{2}.
\]
Indeed $u_i\le M c_i$ and $1-\cos v\le v^2/2$ put the argument in $[-1,1]$. The probabilities for zero and one are respectively zero and one. Untouched bits stay fixed and cost zero. The expected value of $p$ has degree at most $d_M=\max_S\sum_{i\in S}D_i$ in the selection bits, taking $D_i=0$ for untouched bits. Multilinearize and select each copy independently with probability $t$. The resulting polynomial of degree at most $d_M$ maps $[0,1]$ into $[0,1]$ by the global bound, even for illegal intermediate strings. Its derivative at zero is at least $\sum_z\lfloor M\lambda_z\rfloor/3$ by the singleton experiments, and at most $d_M^2$ by Markov's inequality after rescaling both axes. Divide by $M$ and let $M\to\infty$.
\end{proof}

\paragraph{Exact composition of the packing costs.}
For a legal tuple $u=(u_i)_i$ with $x_i=g_i(u_i)$ and arbitrary physical capacities $a_{ij}$, set $B_i=B(g_i,u_i;a_{i\cdot})$. Under the ordinary composition convention,
\[
 B(f\circ(g_1,\ldots,g_n),u;a)= B(f,x;(B_i)_i).
\]
Indeed, push a physical packing to the outer output strings. Its marginal on block $i$ restricted to changed outputs is a legal inner packing of total mass $c_i$, so $c_i\le B_i$. Conversely distribute each outer mass independently over optimal inner packings normalized by $B_i$ in its changed blocks, fixing the other blocks at $u_i$. If $B_i=0$, no positive mass changes that block. Otherwise each physical load is at most $c_i a_{ij}/B_i\le a_{ij}$. This proves equality. With $a_{ij}=w_{ij}^2$ the outer optimum therefore lower bounds the squared weighted composition degree up to the factor $4/(3\pi^2)$, also for the wildcard convention by restriction. This does not substitute $b(g_i)^2$ for $B_i$: for parity on $m$ bits with unit capacities the two are $m^2$ and $m$.

\subsection{The price of using independent linear maps}\label{sec:filter}

For a fixed envelope of class degrees, the proof of Theorem~1$''$ can choose the same cutoffs and the same rounding map for all inputs. Its linear operations then act separately on each class. We show that the worst-case loss is optimal in this model, even for approximation only on the sign plateaus $P=[-1,-1/3]\cup[1/3,1]$.

\begin{filterbound}
Fix costs $0<w_i\le d$ and the classes $I_g$ above. Fix integer caps $0\le d_g\le\min(|I_g|,2^{g+1})$ and let $K=1+\sum_g2^{-g}d_g$. Suppose $A=\bigotimes_g A_g$, where $A_g$ is a linear map from multilinear polynomials on its class to real polynomials on the same variables. Suppose that for every multilinear $p$ of real-cube norm at most one, weighted degree at most $d$ and class degrees at most $d_g$,
\[
 \deg_w Ap\le Bd,\qquad
 \sup_{x\in P^n}|(Ap)(x)-p(\operatorname{sgn}x)|\le1/32 .
\]
Then $K=O((B+1)2^B)$. In particular for $G$ classes of $2^g$ variables each of cost $d2^{-g}$, $0\le g<G$, with full caps, the optimal factor is $\Theta(\log(2+G))=\Theta(\log\log(4+n))$.
\end{filterbound}

\begin{proof}
Divide all costs by $d$. Write $\chi_S(z)=\prod_{i\in S}z_i$ and $w(S)=\sum_{i\in S}w_i$. At fixed plateau points the images $A_g1$ are nonzero, by the guarantee for $1$. For a local test multiply $A_g$ by the product of the other constant images at these points. The resulting operator $T$ inherits the local approximation guarantee whenever the input meets the caps. This normalization does not change degrees. We do not assume that $A_g1$ is constant.

\paragraph{A moment test.}
For $\lambda\ge0$ take $\ell=\lceil\lambda/2\rceil$ and $r=2\ell+1$. There are random variables $X\in P$, $Z\in\{\pm1\}$ with
\[
 \E ZX^j=0\quad(0\le j<r),\qquad
 \E Z\operatorname{sgn}X=b,\qquad
 b=\frac{2^{-\lambda/2}}{64\sqrt{\lambda+4}},
\]
and we may decrease $b$ by an independent sign multiplier. Indeed put $t=|2+e^{i\theta}|/3$, weight uniform angle proportionally to $|\cos(\ell\theta)|/t$, and take
$X=\sigma t,\ Z=\sigma(-1)^\ell\operatorname{sgn}\cos(\ell\theta)$ for an independent fair sign $\sigma$. Even moments vanish by symmetry. For $j=2k+1<r$ use orthogonality of $\cos(\ell\theta)$ to $t^{2k}$. In the binomial expansions of
\[
 t^{-1}=\tfrac32(1+e^{i\theta}/2)^{-1/2}(1+e^{-i\theta}/2)^{-1/2}
\]
all terms at frequency $\ell$ have sign $(-1)^\ell$. Keeping the first and using normalizer at most three gives bias at least $2^{-\ell-1}\binom{2\ell}{\ell}4^{-\ell}$. This suffices: the central ratio is one at zero and at least $1/(2\sqrt\ell)$ for $\ell\ge1$ by induction, since $(2\ell+1)^2\ge4\ell(\ell+1)$.

Take independent copies on $N=d_g$ chosen coordinates of one class, fixing all its other coordinates at plateau points. Define a linear functional on Boolean functions, identified with their multilinear extensions, by
\[
 \nu(p)=\E\bigl(T[p(Z\odot\,\cdot\,)]\bigr)(X).
\]
On each admissible unit-bounded input this differs by at most $1/32$ from expectation under independent signs of mean $b$: condition on the realized $X,Z$ when applying the pointwise approximation. If $\nu(\chi_S)\ne0$ then
\[
 \deg_w A_g\chi_S\ge r w(S).
\]
Indeed every surviving monomial has exponent at least $r$ at each member of $S$, by independence and the vanishing moments.

\paragraph{A signed distribution cannot concentrate at low degree.}
On $m$ signs a signed measure within $\ell_1$ distance $1/32$ of independent signs of mean $\beta\ge1/2$ has a nonzero Fourier coefficient of order $\Omega(m)-O(1)$. To see this, write its density relative to uniform measure as $f$, of Fourier degree $k$. Then $\|f\|_2\le3^k\|f\|_1$. Indeed,
$\|f\|_4^2\le\sum_S3^{|S|}\widehat f(S)^2$ by induction: writing $f=a+x_m c$ bounds its fourth moment by $(\|a\|_4^2+3\|c\|_4^2)^2$ by Cauchy--Schwarz. Interpolate $\|f\|_2\le\|f\|_1^{1/3}\|f\|_4^{2/3}$. The event $\sum_i x_i\ge\beta m/2$ has uniform probability at most $e^{-\beta^2m/8}$ and biased probability at least $1-e^{-\beta^2m/8}$ by Hoeffding. Consequently
\[
 1-1/32-e^{-\beta^2m/8}\le (1+1/32)3^k e^{-\beta^2m/16}
\]
by Cauchy--Schwarz, proving the claim.

\paragraph{A sparse local test.}
We need a contributing monomial small enough to pack with other classes. Set $s=\lceil4/b^2\rceil$ and split the $N$ coordinates into $m=\lfloor N/s\rfloor$ disjoint blocks of size $s$, ignoring leftovers. On a block take the Taylor polynomial through degree $D=\lceil4\pi/b\rceil$ of
\[
 \sin\left(\frac{\pi\sum_i z_i}{2sb}\right),
\]
multilinearize on signs and divide by $17/16$. The Taylor remainder before division is at most $(e/8)^{D+1}<1/16$ by the factorial bound. The result $h$ is bounded by one, odd and of degree at most $4bs$. Its biased expectation is at least $1/2$: before approximation the sine has expectation at least $1-\pi^2/(8sb^2)$ by the variance bound and $\cos t\ge1-t^2/2$.

Suppose $8b\le1$. For every bounded Boolean-cube test $p$ of norm at most one on $m$ signs, $p(h_1,\ldots,h_m)$ is multilinear, unit-bounded and uses at most $4bN$ variables per monomial, of cost at most $8b$. Hence $p\mapsto\nu(p(h_1,\ldots,h_m))$ gives a signed measure within $\ell_1$ distance $1/32$ of a product of bias at least $1/2$, by independence and multilinearity. Expand a nonzero coefficient supplied by the preceding paragraph. Since $h$ has no constant term, some $S$ satisfies
\[
 c b^2N-O(1)\le |S|\le4bN,\qquad
 \deg_w A_g\chi_S\ge r w(S)
\]
for an absolute $c>0$. This also covers $m=0$ by using the empty monomial.

\paragraph{Choosing the slope.}
Let $q=1/(B+2)$. In each class use as options the subsets of its chosen coordinates with $x_g=w(S)\le q$, and write $v_g=\deg_w A_g\chi_S$. Their images are nonzero by approximation on the plateaus. Whenever $\sum_g x_g\le1$, we have $\sum_g v_g\le B$: the product is admissible and the output degrees add exactly on disjoint variables.

Put $M_g(\lambda)=\max_S(v_g-\lambda x_g)$ over these options and minimize
\[
 (1-q)\lambda+\sum_g M_g(\lambda)\qquad(\lambda\ge0).
\]
The maxima are nonnegative by the empty option, so the minimum exists. At an interior minimum the smallest and largest total weights of maximizing selections straddle $1-q$, by the right and left derivatives. Switch tied options one class at a time from the lightest to the heaviest; each step costs at most $q$, so some maximizing selection weighs between $1-q$ and one. At a boundary minimum take the lightest maximizing selection, of weight at most $1-q$. In either case the minimum is at most $B$. Thus $\lambda\le B+1$ and $\sum_g M_g(\lambda)\le B+1-\lambda$.

Use this slope in the moment test and decrease $b$ to the smaller of its displayed value and $q/8$. The sparse test is now an option in each class. Since $r-\lambda\ge1$ it gives
\[
 M_g(\lambda)\ge w(S)\ge c' b^2 d_g2^{-g}-O(2^{-g}).
\]
Summing the geometric error and rearranging gives
\[
 K\le O\left((B+O(1)-\lambda)
       \max\{(\lambda+4)2^\lambda,(B+2)^2\}\right)
   =O((B+1)2^B),
\]
using boundedness of $(1+t)2^{-t}$ for $t=B+1-\lambda\ge0$ and absorbing the cubic polynomial. For the matching upper order use Theorem~1$''$ with the fixed caps in place of the class maxima and a common $H,B$ and cutoffs for all inputs. Here $B$ in the construction denotes its base polynomial.
\end{proof}

The quantifier over a single tensor product matters. The theorem gives no lower bound of this order for coupled linear maps, for choosing a rounding separately for each polynomial, or for composition itself.

\subsection{Which Fourier degrees approximate a product law?}\label{sec:law}

The moment test above leads to a question independent of rounding. On the sign cube let $\mu$ have independent coordinates of means $b_i$, and give coordinate $i$ arbitrary cost $w_i>0$. We identify measures with densities relative to uniform measure. A Walsh character $\chi_J$ costs $w(J)=\sum_{i\in J}w_i$. Let $E(d)$ be the least $\ell_1$ error in approximating $\mu$ by a real density of Walsh degree at most $d$, meaning that all characters of cost above $d$ have zero coefficient. We allow four conventions, imposing either, both or neither of nonnegativity and mass one. The error is not divided by two. Put
\[
 s_i=\sqrt{1-b_i^2},\quad W=\sum_i w_i,\quad R=\sum_i w_i s_i,\quad
 S=W-R,\qquad T^2=\sum_i w_i^2b_i^2 .
\]
By reflections take $b_i\ge0$. Write $\Phi$ for the standard Gaussian distribution function.

\begin{lawbound}
Under each convention, for $0<\epsilon<1$ the least degree at error at most $\epsilon$ lies in
\[
 \left[S-\frac{\pi T}{\sqrt{2(1-\epsilon)}},\quad S+\sqrt{4/\epsilon^2-1}\,T\right].
\]
For a sequence of such problems with $T>0$ put $h_i=w_i/T$. Suppose
\begin{equation}\label{eq:lawL}
 \sum_{h_i>\delta s_i}h_i^2b_i^2\longrightarrow0\qquad\text{for every }\delta>0.
\end{equation}
Then at every fixed real $z$,
\[
 E(S+zT)\longrightarrow
 \begin{cases}\Phi(-z)&\text{without a mass constraint},\\
 2\Phi(-z)&\text{with mass one}.
 \end{cases}
\]
In particular the $T$ scale is necessary even for identical fixed biases in $(0,1)$ and unit costs.
\end{lawbound}

\paragraph{A finite test.}
Let $C(D)$ be the maximum correlation with parity under $\mu$ of a real function bounded by one of Walsh degree at most $D$. Multiplication by parity complements every support. Thus $E(d)\ge C(D)$ when $d+D<W$, by testing the difference against parity times the function. In fact without either constraint finite-dimensional norm duality gives equality with the supremum using costs strictly below $W-d$.

For one sign put $a=b/(1+s)$ and $F_a(x,z)=(a+xz)/(1+axz)$, using the constant one when $a=1$. At $z=e^{iv}$ this has modulus one; for $a<1$ its absolutely convergent power series has nonnegative frequencies, with frequency at least one for dependence on $x$. For $s>0$ write
\[
 \phi_s(v)=\E_b[xF_a(x,e^{iv})]=\frac{s-ib^2\sin v}{s\cos v-i\sin v},\qquad
 |\phi_s(v)-e^{isv}|\le b^2v^2/2 .
\]
Indeed the numerator minus $e^{isv}$ times the denominator vanishes at zero and has derivative $ib^2\cos v(e^{isv}-1)$; the denominator has modulus at least $s$. At $s=0$ the expectation is one.

Let $p_A$ be the squared modulus of the unitary Fourier transform of the $L_2$-normalized cosine $\cos(\pi v/A)\mathbf 1_{|v|\le A/2}$, $A>0$. It is a probability density with second moment $\pi^2/A^2$ by Plancherel, and its transform is supported on $[-A,A]$ by autocorrelation. Take the real part of
\[
 \int p_A(t)e^{-itR}\prod_i F_{a_i}(x_i,e^{itw_i})\,dt .
\]
The norm is at most one. A support $J$ requires frequency at least $w(J)$ before centering, so this has degree at most $R+A$. Telescoping the expectation gives
$C(R+A)\ge1-\pi^2T^2/(2A^2)$. This proves the finite lower estimate by taking $A$ strictly between the required gap and $S-d$ whenever $d$ violates the bound.

For the upper bound let $u=\prod_i\sqrt{1+b_ix_i}$, so $u^2$ is the density. Under its squared Walsh coefficients the cost is a sum of independent weights with inclusion probabilities $(1-s_i)/2$, of mean $S/2$ and variance $T^2/4$. Project onto costs at most $(S+A)/2$ and normalize to a unit vector $v$. Cantelli's inequality bounds the lost squared norm by $T^2/(T^2+A^2)$. The probability density $v^2$ has degree at most $S+A$ and error at most $\|u-v\|_2\|u+v\|_2=2\sqrt{1-\langle u,v\rangle^2}$. This gives the stated estimate; $T=0$ is immediate. For these finite estimates only, one can remove deterministic coordinates from $T$ by taking their factors exactly in the upper bound and using their constant tests in the lower bound.

\paragraph{A tilted version.}
For $t\ge0$ put $v_i=\min(tw_i,\operatorname{arctanh}s_i)$, allowing infinity for the second argument. Define
\[
 G=\prod_i(\cosh v_i-s_i\sinh v_i),\qquad R_t=-\partial_t\log G=\sum_i w_i q_i,
 \quad q_i=\tanh(\operatorname{arctanh}s_i-v_i)
\]
with $q_i=1$ at $s_i=1$. Write $k_i=q_i/s_i$ (zero at $s_i=0$), $V_t=\sum_i w_i^2(k_i-q_i^2)$. Then
\begin{equation}\label{eq:lawtilt}
 C(D)\le e^{tD}G,\qquad C(R_t+A)\ge e^{t(R_t-A)}G\left(1-\frac{\pi^2 V_t}{2A^2}\right).
\end{equation}
Indeed multiplication by a feasible function is a contraction $M$ in Walsh coordinates, zero between sets with symmetric difference of cost above $D$. Let $H$ be diagonal with entries $\sum_{i\in J}v_i$. Then $e^{-ztD}e^{zH}Me^{-zH}$ is bounded analytic in the right half-plane and contractive on its boundary, hence throughout by the bounded maximum principle applied to matrix coefficients. Evaluate at one and use $\|e^{-H}\chi_{[n]}u\|_2\|e^Hu\|_2=G$ by multiplication over coordinates.

For the reverse inequality use parameter $a_i/r_i$ when $r_i=e^{-tw_i}>a_i$, and a constant one otherwise. Filter as above about $R_t$, before attenuation, retaining the complex values. As a function of a common translation of the arguments $w_i y$ by $w_i y_0$, this has norm at most one and finitely many frequencies in $[R_t-A,R_t+A]$. Attenuating frequency $\xi$ by $e^{-t\xi}$ costs norm at most $e^{-t(R_t-A)}$, by the same maximum principle after subtracting the left endpoint. This replaces $e^{iw_i y}$ by $r_i e^{iw_i y}$ inside the filter. For an active coordinate use
\[
 F_{a/r}(x,rz)=\frac{a(1-r^2)+(r^2-a^2)F_a(x,z)}{r(1-a^2)} .
\]
The local parity expectation divided by the corresponding factor of $G$ is $1-k_i+k_i\phi_{s_i}(w_i y)$; it is one on inactive coordinates. Its distance from $e^{iq_iw_i y}$ is at most $(k_i-q_i^2)w_i^2y^2/2$, using the phase estimate and the variance of a random variable taking $s_i,0$ with probabilities $k_i,1-k_i$. Integrate, rescale to norm one and take the real part. For example, for unit costs, fixed $0<b<1$ and $0<\rho<s$, this gives
\[
 \lim_{n\to\infty}n^{-1}\log C(\rho n)
 =-D_{\rm KL}\left(\frac{1+\rho}2\,\middle\|\,\frac{1+s}2\right),
\]
using natural logarithms and binary relative entropy. Take $t=\operatorname{arctanh}s-\operatorname{arctanh}\rho$ for the upper bound and replace $\rho$ by $\rho-n^{-1/3}$ for the lower with $A=n^{2/3}$.

\paragraph{Reduction for the limiting curve.}
Choose $\delta\downarrow0$ slowly enough that the sum in \eqref{eq:lawL} is $o(\delta^2)$. Among the exceptional coordinates with $s_i\ge1/2$, set $b_i=0$: their total squared bias is $o(1)$, so the change of law is $o(1)$ in $\ell_1$ by the second moment $\prod(1+b_i^2)$ of their density. On the rest of the exceptional set replace $s_i$ by $h_i/\delta$. There $\sum(h_i/\delta)^2=o(1)$, so the sum of changes of biases is $o(1)$. In both operations the change in $S$ is $o(T)$, by $1-s_i\le b_i^2$ and Cauchy--Schwarz on the first set and $\sum h_i^2/\delta=o(1)$ on the second. The new variance is $(1+o(1))T^2$. Unbiased signs can be marginalized and restored at no cost. By squeezing at $z\pm\eta$ it suffices to handle
$H=\max_i h_i/s_i\to0$; then $S/T\ge 1/(2H)$.

\paragraph{Projection at the critical degree.}
On a single coordinate write $u_i=\sqrt{1+b_ix_i}$ and let $A_i=s_i I-\mathrm{flip}_i$, $B_i=s_i/(1+b_ix_i)-s_i$ acting by multiplication in the latter case. In state $u_i$ both have mean zero and variance $b_i^2$. The sum $A_i+B_i$ annihilates $u_i$, with eigenvalues $0,2/s_i$. Thus
\[
 \left|\frac{d}{dt}\langle e^{itA_i}u_i,e^{-itB_i}u_i\rangle\right|
 \le (2/s_i)\|(e^{itA_i}-1)u_i\|_2\|(e^{-itB_i}-1)u_i\|_2\le 2t^2 b_i^2/s_i .
\]
Set $K=\sum_i h_i A_i$ and $X=\sum_i X_i$, $X_i=h_i B_i$. Their spectral laws in $u$ tend to the standard Gaussian by the independent array central limit theorem: total variance one, summands bounded by $2H$. Multiplying the preceding inner products at times $h_i t$ shows $\|e^{itK}u-e^{-itX}u\|_2\to0$ for each $t$, since $\sum h_i^3b_i^2/s_i\le H$. Fourier inversion gives the same comparison for smooth compactly supported functions, hence for the indicator of $(-\infty,z]$ by the two spectral limits and Gaussian continuity. Since $K$ has Walsh eigenvalues $(2w(J)-S)/T$, the projection onto costs at most $(S+zT)/2$ differs in $L_2$ by $o(1)$ from $u\mathbf1_{X\ge-z}$. Squaring gives error $\Phi(-z)+o(1)$; normalizing the square gives $2\Phi(-z)+o(1)$.

\paragraph{A bounded dual test for unequal costs.}
We need a uniform bound on the cube, not just convergence in probability. For smooth $0\le f\le1$ compactly supported in $(-\infty,-z)$ we construct a real test of expectation $\E_\mu f(X)+o(1)$ with values in $[-o(1),1+o(1)]$ and all Walsh costs strictly above $S+zT$.

Use the continuous phase $\theta_i(v)$ of $x_i F_{a_i}(x_i,e^{iv})$ starting at zero. Its derivative is $s_i/(1+b_ix_i\cos v)$. Resolving this two-valued function into its biased mean and centered parts gives
\[
 \theta_i(v)-s_iv=B_i L_i(v)+m_i(v),\quad
 L_i'(v)=\frac{\cos v}{1+(b_i/s_i)^2\sin^2v},\quad L_i(0)=0,
 \quad |m_i(v)|\le b_i^2 |v|^3/(6s_i).
\]
Indeed the mean derivative minus $s_i$ is $-s_i b_i^2\cos v(1-\cos v)/(1-b_i^2\cos^2v)$.

Put $p_i=((h_i/H)^2,(b_ih_i/(s_iH))^2)$, whose entries sum to at most one. For each nonzero two-dimensional multi-index $\lambda$ put $d_\lambda=(1+|\lambda|)^{-3}$ and take independent $Y_\lambda$, each the difference of two independent copies of a real variable with smooth compactly supported density of finite Fisher information (for instance a normalized square of a smooth bump). Their characteristic functions are nonnegative. Write
\[
 U(p)=t+H\sum_{\lambda\ne0}d_\lambda Y_\lambda p^\lambda,\qquad v_i=h_i U(p_i).
\]
Take the real part of the average over $Y$ of
\[
 \frac{1}{2\pi}\int \widehat f(t)\exp\left(i\sum_i(\theta_i(v_i)-s_i v_i)\right)\,dt,
 \qquad \widehat f(t)=\int f(y)e^{-ity}\,dy .
\]
The translations do not change frequencies in $t$. Before multiplication by parity, a Walsh support $J$ has frequencies at least $(w(J)-R)/T$ after centering. Fourier inversion and the support of $f$ give $w(J)<R-zT$ for every surviving term; parity takes complements. All expansions here converge absolutely for each finite cube.

To check the uniform bound put $a_\lambda=\sum_i X_i p_i^\lambda$ and $\beta_\lambda=H d_\lambda a_\lambda$. Uniformly for bounded $t$, the total phase is
\[
 tX+\langle\beta,Y\rangle+E_0+O(H),\qquad
 \|E_0\|_{L_2(Y)}+\sup_{\|v\|_2=1}\|\partial_v E_0\|_{L_1(Y)}\le C H\|\beta\|_2 ,
\]
where directions have finite support. The last $O(H)$ is the sum of the $m_i$. For the other error expand $L_i(h_i U)/h_i$ about zero. Beyond $U$ the terms are
$c_\alpha H^{2|\alpha|}p_i^\alpha U^{2|\alpha|+1}$ with $\alpha\ne0$ and $|c_\alpha|\le C^{|\alpha|}$. This follows by integrating the power series of $\cos v/(1+(b_i/s_i)^2v^2(\sin v/v)^2)$ in the two arguments $v^2,(b_i/s_i)^2v^2$.

For $l=2|\alpha|+1$, expansion of $U^l$ gives sums of
$a_{\alpha+\lambda_1+\cdots+\lambda_l}\prod_j D_{\lambda_j}$, where $D_0=t$, $D_\lambda=Hd_\lambda Y_\lambda$ otherwise. Split according to the largest index in total degree among $\alpha,\lambda_1,\ldots,\lambda_l$, breaking ties by position. If $\alpha$ is largest the first factor is bounded by $(1+(l+1)|\alpha|)^3\|\beta\|_2/H$. Otherwise hold the other indices fixed and sum over the largest $\lambda_j$. Its $Hd_{\lambda_j}$ cancels the reciprocal weight of the combined index up to $(l+1)^3$. Orthogonality of the centered $Y_{\lambda_j}$ then bounds this sum in $L_2$ by $C(l+1)^3\|\beta\|_2$ before multiplication by the other bounded factors, since the combined indices are distinct. If this factor is differentiated, use Cauchy--Schwarz with the direction instead. All other factors sum absolutely, also when one is differentiated, since $\sum d_\lambda<\infty$. Thus polynomial factors in $l$ times a constant to the power $l$ suffice, and summing with $H^{2|\alpha|}$ gives the claimed estimate.

For $\beta\ne0$ choose a finite-support unit direction $v$ with $\langle\beta,v\rangle\ge\|\beta\|_2/2$. Integrate by parts in the first copies defining $Y$ along $v$ on $e^{i\langle\beta,Y\rangle}(e^{iE_0}-1)$. The directional logarithmic derivative of their joint density has bounded $L_2$ norm by independence and finite Fisher information. The expectation has modulus at most $2(C\|E_0\|_2+\|\partial_v E_0\|_1)/\|\beta\|_2=O(H)$. At $\beta=0$ the estimate is immediate. Truncating the integrable Fourier tail therefore gives the test uniformly as
$f(X)\E_Y e^{i\langle\beta,Y\rangle}+o(1)$. The multiplier is in $[0,1]$ and tends to one in mean since $\E_\mu\|\beta\|_2^2\le H^2\sum d_\lambda^2$. This proves the test claim. Use the Gaussian limit of $X$ and exhaust the half-line. For mass one use twice the test minus one, since the difference of the two densities integrates to zero. This proves both lower constants.\hfill$\square$

\paragraph{Converse and moderate deviations.}
Assume $\max_i h_i b_i\to0$. For any one of the four conventions, convergence to the stated curve at every fixed $z$ implies \eqref{eq:lawL}. Also, if $x\to\infty$ and $x\max_i(h_i/s_i)\to0$, then under all four conventions
\[
 \log E(S+xT)=-(1/2+o(1))x^2 .
\]
Here and below $h_i/s_i=+\infty$ for deterministic signs.

We first give a smoothing estimate. Work in units of $T$ on any subset of coordinates; in this paragraph $K,u,S$ refer to that subset, $V=\sum h_i^2b_i^2\le1$, and $H=\max h_i/s_i$. Fix $0<\eta<1/8$, $B=4e^4/\eta$ and take $x\ge2$, $xH\le c$ sufficiently small in terms of $\eta$. At degree $S+(1-\eta)xT$ a probability density achieves error
\begin{equation}\label{eq:smoothLaw}
 O_\eta\left(\exp\bigl((-1+V/2+3\eta)x^2\bigr)\right).
\end{equation}
Let $m=\lceil x^2\rceil$, let $U$ sum $m$ independent uniforms on $[0,\eta x/m]$, and set $\rho(k)=\Pr((1-2\eta)x+U\le k)$. Use the square of $(1-\rho(K))u$, which fits the degree budget by spectral support. Its error before normalization is at most
$2\E_{\rm unif}u|\rho(K)u|+\|\rho(K)u\|_2^2$; normalizing at most doubles this.

For $\zeta=x+iy$, $|y|\le Bx$, we have
\[
 \log\E_{\rm unif}u|e^{\zeta K}u|\le V x^2/2+C V H|\zeta|^3\le(V/2+\eta)x^2 .
\]
Indeed put $D=(e^{\zeta h_i A_i}-1)u_i/u_i$ pointwise. Then $\|D\|_\infty\le C h_i|\zeta|/s_i$ since $u_i\ge s_i/\sqrt2$, and $\E_{\mu_i}|D|^2\le C h_i^2 b_i^2|\zeta|^2$ by spectral averaging. In $|1+D|=1+\Re D+(\Im D)^2/2+O(|D|^3)$ the two expectation corrections are
$h_i^2b_i^2(x^2-y^2)/2$ and $h_i^2b_i^2y^2/2$, up to $O(h_i^3b_i^2|\zeta|^3)$. To see this average $e^{xh_i A_i}\cos(yh_i A_i)-1$ and $e^{2xh_i A_i}\sin^2(yh_i A_i)/2$ in state $u_i$, using reality and $|A_i|\le2$. Bound the cubic by $\|D\|_\infty\E_{\mu_i}|D|^2$ and multiply. At all $y$ Cauchy--Schwarz gives $\|e^{xK}u\|_2\le e^{2x^2}$: for $t\ge0$ the spectral log moment generating function is at most $Vt^2 e^{2Ht}/2$ by the centered Taylor bound.

The transform of $e^{-xk}\rho(k)$ at $y$ is
\[
 \frac{e^{-\zeta(1-2\eta)x}}{\zeta}
 \left(\frac{1-e^{-\zeta\eta x/m}}{\zeta\eta x/m}\right)^m .
\]
Invert and multiply by $e^{xk}$. After extracting $e^{-(1-2\eta)x^2}$, the integral of the absolute transform costs at most $2B$ on $|y|\le Bx$ and at most $(2/m)(4/(B\eta))^m$ outside, by bounding the numerator by two. The preceding bounds therefore control the first error term, and spectral Markov at $x$ controls the second, proving \eqref{eq:smoothLaw}.

Suppose \eqref{eq:lawL} fails, with variance fraction at least $v>0$ on $\lambda_i=h_i/s_i>\delta_0$ along a subsequence. If some band $\delta\le h_i\le L$ retains positive variance along a further subsequence, its biases tend uniformly to zero. For each large fixed $m$, split it into $m$ groups with squared bias sum at least $c_0/m$ each. In each group use the odd sign of the difference between the law and its reflection, zero on ties. Its expectation is their total variation, at least $1-\prod s_i\ge c_1/m$ by the square-root affinity. Its uniform mean is zero. Multiply these tests by the finite parity-times-filter test on the complement with $A=2\pi T$. The band contributes at most $T/\delta$ to $S$, and each group costs at least $\delta T$ in every term. Thus at $z=m\delta-1/\delta-2\pi-1$ the error is at least $(7/8)(c_1/m)^m$, contradicting either Gaussian curve for sufficiently large fixed $m$.

Otherwise take $\eta=v/32$ and $c$ from the smoothing estimate. For arbitrarily large \emph{fixed} $x$ with $c/x<\delta_0$ we can pass to a further subsequence with
\[
 \sum_{\lambda_i>c/x}\frac{h_i^2 b_i^2}{x\lambda_i}\le\eta/2 .
\]
Indeed the sum over dyadic $x$ is at most $2/c$ per row, so use more than $4/(c\eta)$ successive choices and pigeonhole. Replace all $h_i\ge c/(2x)$ by fair signs at $o(1)$ error: on bounded bands the squared bias mass vanishes and the part above $L$ contributes at most $L^{-2}$. This only decreases the center. Keep the remaining $\lambda_i>c/x$ signs exactly. They have $s_i<1/2$, so their extra cost over their center divided by $T$ is $\sum h_i s_i\le (4/3)\sum h_i^2b_i^2/\lambda_i\le\eta x$. The rest have $V\le1-v$. Applying \eqref{eq:smoothLaw} gives limiting upper error at $z=x$ at most $O_v(e^{-(1/2+v/4)x^2})$, again impossible.

Finally in the moderate deviation regime apply \eqref{eq:smoothLaw} with $V=1$ and then let $\eta\downarrow0$. For the reverse bound scale costs to $T=1$, take $t=x+5$, $A=4$ in \eqref{eq:lawtilt}. All coordinates are active eventually. For $0\le u\le t$, $\Delta(u)=R-R_u$ satisfies $1\le\Delta'(u)=\sum_i h_i^2(1-q_i(u)^2)\le e^{2tH}$ by the hyperbolic tangent formula, and $V_t\le\Delta'(t)$. Thus $R_t+4<R-x$ and the log error is at least $-4t-\int_0^t u\Delta'(u)\,du+O(1)$, as required.\hfill$\square$

\section{Recovering unequal costs: the losses and their witnesses}\label{sec:unequal-recovery}

Here the ratio is in the direction opposite to the upper bound of
Section~\ref{sec:profile}. Write
\[
 D=b(f\circ(g_j)_j),\qquad w_j=b(g_j),\qquad W=b_w(f),\qquad P=\sum_j w_j.
\]
Use ordinary composition unless specified otherwise. Assume that the inner
domains are nonempty. Substitute constant inner outputs in the outer promise
and remove those wires before defining $W$ and $P$. We assume
every remaining block attains both signs. In particular every legal outer
input is reachable. Let $I_i=\{j:v_i\le w_j<2v_i\}$, $v_i=2^i$, and let $G$
count the occupied bins. We use increasing prices here. The same arguments
allow nominal dyadic prices within fixed factors of actual prices, with
constants depending only on those factors.

\begin{theorem}[Reverse comparison]\label{th:unequal-recovery}
For arbitrary partial functions,
\begin{equation}\label{eq:unequal-main}
 W=O\left(\min\{GD,\ D\log(2+D),\ D^{2/3}P^{1/3}\}\right).
\end{equation}
The bounds on $W$ also hold with the wildcard degree in place of $D$.
The linear loss in $G$ is sharp even if all functions are total. With a
partial outer and total inners the loss can be $\Omega(\log(2+D))$.
There are also all-total examples with $n$ outer wires, $n=D^{O(1)}$, and
$W/D=\Omega(\sqrt{\log D})=\Omega(\sqrt{\log n})$.
\end{theorem}
The last example will have a simultaneous lower bound on the number of
selected coordinates in every expensive suffix of a character. We give a
matching ceiling for that type of witness. This does not close the gap
between $\sqrt{\log D}$ and $\log D$ for unrestricted total functions.

\subsection{A price bound from individual Walsh layers}\label{sec:price-density}

Let $L_i$ average physical inputs in bin $i$ by the independent legal laws
of Lemma~\ref{le:wave}, conditional on the signs. Write $\Pi_k$ for the
uniform Walsh projection on the signs in this bin onto characters of size
$k$. The proof using Lemma~\ref{le:extract}, applied just in this bin,
gives on the subspace of physical degree at most $h$
\begin{equation}\label{eq:layer-transfer}
 \|\Pi_k L_i\|_{\infty\to\infty}\le (C h/(v_i k))^k\qquad(k\ge1).
\end{equation}
Only the lower bound on prices is needed here. The exact product average
$L$ has unit norm and preserves legal margins. We can ignore a constant
outer function, so $D\ge1$. Combine all bins with $v_i>BD$ into a single
group and retain just its constant projection. By \eqref{eq:layer-transfer}
this costs error at most $\sum_{k\ge1}(C/(Bk))^k<1/500$ on degree $D$,
for a fixed sufficiently large $B$. This step needs no sensitive edge in
the outer promise. In each remaining bin retain degrees at most
$m_i=\lceil C_0D/v_i\rceil$. The discarded errors sum to less than $1/500$
for sufficiently large absolute $C_0$: the tails are bounded by
$\sum_{k>m_i}(C/C_0)^k$, and $D/v_i$ increases geometrically downwards
from at least $1/B$. Such estimates telescope on disjoint factors: fixing
all other arguments, an operation in one bin does not raise the degree in
any still physical variables. The product error is bounded by the product
of one plus the individual errors, minus one. Rescale and apply a fixed
margin amplifier. Each retained bin costs $O(D)$, proving the first two
bounds in \eqref{eq:unequal-main}.

For the last bound, keep the single constant projection on the very
expensive group. In a remaining bin of size $n_i$ put
\[
 \tau_i=1+\lceil\log_2(BD/v_i)\rceil,\qquad
 h_{ik}=\left\lfloor c v_i k^{3/2}/\sqrt{n_i}\right\rfloor.
\]
For each $\tau_i\le k\le n_i$ extend each scalar output row of $\Pi_k L_i$
from physical degree at most $h_{ik}$ to all physical functions by
Hahn--Banach. Its norm is at most $(Cc\sqrt{k/n_i})^k$. Project the
extension back onto the \emph{exact} $k$-th Walsh layer. This keeps the
agreement on the specified subspace. By Parseval and Cauchy--Schwarz the
projection has norm at most $\binom{n_i}{k}^{1/2}\le(en_i/k)^{k/2}$.
Thus the resulting map $E_{ik}$ has full operator norm at most $e^{-8k}$
for a small absolute $c$. Subtract $\sum_{k\ge\tau_i}E_{ik}$ from $L_i$.
The total errors sum to less than $1/500$ since the $\tau_i$ are distinct
positive integers. In particular one does not pay a constant error per bin
for the first layer.

In a surviving tensor of output layers $k_i$ on a physical monomial
spending $d_i$ bits in bin $i$, each $k_i\ge\tau_i$ forces $d_i>h_{ik_i}$.
Indeed no other extended layer projects onto that one. For this set of
indices $J$, H\"older gives
\begin{equation}\label{eq:layer-holder}
 \sum_{i\in J}v_i k_i
 \le\left(\sum_{i\in J}\frac{v_i k_i^{3/2}}{\sqrt{n_i}}\right)^{2/3}
       \left(\sum_{i\in J}v_i n_i\right)^{1/3}
 \le (D/c)^{2/3}P^{1/3}.
\end{equation}
The smaller layers cost at most $\sum v_i(\tau_i-1)\le4BD$ in nominal
prices, by $\sum_{l\ge0}(l+1)2^{-l}=4$. Actual prices cost less than twice
as much. As before, rescale and amplify. If $P<D$ use instead $W\le P$ by
extending the outer labels arbitrarily. This proves the asserted universal
bounds; wildcard lower bounds follow by restriction. For example if
$P=O(GW)$ the loss is at most $O(\sqrt G)$.

\paragraph{A test with many representations.}
Consider a forest of complete binary trees with $L$ leaves in all and $G$
levels. Price the signs at level $i$ from the leaves within fixed factors
of $2^i$. Require every parent to be the product of its children and return
the parity of the roots. On consistent inputs substituting every vertex by
the product of its descendant leaves gives $W=\Omega(L)$ by parity
orthogonality; also $P=O(GL)$. Hence $D=\Omega(L/\sqrt G)$, both on this
promise and if inconsistent assignments are all given the label $+1$.
Yet a character equal to the leaf parity on the promise can use any one
whole level alone. The weighted obstruction need not give a positive
minimum count at each expensive threshold.

\subsection{Quotient prices and populations}\label{sec:price-quotient}

We give a version of the price bound which need not count all the wires.
Suppose $f$ is total and delete irrelevant wires. Then $w_j\le D$ by
fixing the other blocks to a sensitive edge. There is a signed measure
$\varphi$ of total variation one with $\langle\varphi,f\rangle>1/2$
annihilating every character of price less than $W$. Otherwise finite
uniform-norm duality gives a polynomial of smaller price with absolute
error at most $1/2$; division by $3/2$ contradicts the definition of $W$.
For a partial outer the following witness argument still applies if such a
measure on legal labels and the price cap are given, but neither is
assumed for the first part of Theorem~\ref{th:unequal-recovery}.

Identify characters with subsets under symmetric difference, write
$\psi(S)=\langle\varphi,\chi_S\rangle$, and let $K$ be any subgroup of the
character group. Put
\begin{equation}\label{eq:price-quotient}
 W_K=\min\{w(S):\psi(S+Z)\ne0\text{ for some } Z\in K\}.
\end{equation}
For a local subset $U\subseteq I_i$ let $\rho_i(U)$ be its class modulo
$K$, and $\ell_i(c)$ the minimum size of a local representative of $c$.
Call $S$ active if $\psi(S)\ne0$ and $\ell_i(\rho_i(S\cap I_i))\le m_i$
for every $i$, with $m_i=\lceil C_0D/v_i\rceil$ for a sufficiently large
absolute $C_0$. These are caps on minimum lengths, not on all representatives.
Let $R_{ik}$ count the classes of minimum length $k\ge1$ occurring in this
bin among active $S$, and $B_i=\max_k kR_{ik}^{1/k}$, zero if none.

\begin{proposition}\label{pr:price-quotient}
For every such $K$ and witness,
\begin{equation}\label{eq:price-active}
 W_K=O\left(D^{2/3}\left(\sum_i v_iB_i\right)^{1/3}\right).
\end{equation}
If each element of $K$ agrees up to sign on $\operatorname{supp}\varphi$
with some character of price at most $A$, then $W\le A+W_K$. If there are
$h_i$ distinct nonzero one-wire classes in bin $i$, then $B_i\le e h_i$.
\end{proposition}
\begin{proof}
The last assertion follows since a shortest representation has no zero or
repeated letters, so $R_{ik}\le\binom{h_i}{k}$. The discount $A$ is charged
just once in \eqref{eq:price-quotient}, since a sum of discounts from
different bins is still in $K$.

Projection onto a union of $r$ local cosets has norm at most $\sqrt r$,
independently of their sizes. Indeed for $N=\ker\rho_i$ its convolution
kernel under normalized counting measure is
$|N|1_{N^\perp}\sum_{c}\chi_{U_c}$ with one representative per coset.
On $N^\perp$ these characters are orthonormal, so the asserted bound
follows by Cauchy--Schwarz. This is the usual Fourier projection estimate
on a quotient; compare the Boolean projection setting of
\href{https://arxiv.org/abs/2302.00233}{Defant et al.}

Amplify the physical polynomial to error at most $1/16$ on legal inputs in
degree $d=O(D)$ and pretruncate each $L_i$ through $m_i$ as above, writing
$U_i$ for the result. Put $\tau_i=1+\lceil\log_2(D/v_i)\rceil$. For a
nonempty set of the $R_{ik}$ active cosets at length $k\ge\tau_i$, take
all those cosets together. On physical degree
$h=\lfloor c v_i k R_{ik}^{-1/(2k)}\rfloor$ the full ordinary Walsh tail
from $k$ through $m_i$ of $L_i$ has norm at most
$(C' c R_{ik}^{-1/(2k)})^k$ by \eqref{eq:layer-transfer}. Extend its rows
and project to the indicated union of cosets. The resulting map has norm
at most $e^{-8k}$ for small enough $c$, and agrees there with the projection
of $U_i$ on degree at most $h$: the union contains no character smaller
than $k$. Subtract these maps from $U_i$. Extensions can introduce larger
ordinary sizes, but only within cosets of capped minimum length. As before
the product output differs from the legal average by less than $1/32$ and
therefore pairs nontrivially with $\varphi$.

Take one contributing character and one contributing physical monomial.
For its local minimum lengths $k_i\ge\tau_i$ we have
$d_i>c v_i k_i R_{ik_i}^{-1/(2k_i)}\ge c v_i k_i^{3/2}/\sqrt{B_i}$.
Replacing each local pattern by a minimum representative changes the full
character by an element of $K$. Hence $W_K\le2\sum_i v_i k_i$; applying
\eqref{eq:layer-holder} with $B_i$ gives the desired estimate plus $O(D)$.
If $\sum v_iB_i<D$, use $k_i\le B_i$ directly to remove that term.
\end{proof}

\begin{proposition}[Independent populations]\label{pr:price-populations}
Suppose each occupied bin is a union of at most $h$ populations and the
outer promise and labels are invariant under permutations within each
population independently. Then $W=O(D\log(2+h))$.
\end{proposition}
\begin{proof}
Average the pretruncated output in each bin over the permitted permutations;
this preserves the promise guarantee and is contractive. As above discard
all bins above $BD$ together. In bin $i$ let $r_i$ be the dimension of
the invariant polynomials through degree $m_i$. Give this space a Euclidean
norm between the sup norm and $r_i$ times the sup norm, using the
coefficient norm in an Auerbach basis multiplied by $\sqrt{r_i}$. Project
orthogonally to the successive increments of the ordinary degree filtration.
Each projection has sup norm at most $r_i$ and kills all smaller degrees.
For physical degree at most $c v_i k$, the $k$-th increment of the
symmetrized pretruncation thus has norm at most $r_i e^{-8k}$ by dropping
all smaller degrees in \eqref{eq:layer-transfer} and taking $c$ small.
Extend in an Auerbach basis of that increment: each coefficient extends by
Hahn--Banach and summing costs at most another factor $r_i$. Subtract the
extensions for $k\ge C(1+\log r_i+\log(BD/v_i))$.
The errors sum geometrically as before. Each surviving tensor has cost
$O(D+\sum_i v_i\log r_i)$; one may instead leave any bin merely
pretruncated, paying $O(D)$ for it.

The orbit of a monomial is determined by the counts in the populations,
so $r_i\le\binom{m_i+h}{h}$. Leave the $O(\log(2+h))$ bins with
$v_i>D/h$ merely pretruncated. For the rest,
$\log r_i\le h\log(C'D/(h v_i))$ and $\sum v_i\log r_i=O(D)$ by the
dyadic series. Rescale and amplify to finish. The proof needs no
permutation symmetry of the physical blocks.
\end{proof}

\subsection{A logarithmic loss for the lower bound}\label{sec:price-code}

We now give examples for actual compositions, not obstructions to linear
maps. Let $G$ tend to infinity, $d=4^G$, $v_i=2^i$ for $0\le i<G$, and
$L=\lfloor10^{-5}Gd\rfloor$. We first construct a polynomial $p$ with
\begin{equation}\label{eq:price-annulus}
 \begin{gathered}
 \|p\|_{[-1,1]^G}\le1,\qquad \deg p\le8d,\qquad
 v\cdot\alpha>L\quad(t^\alpha\text{ occurring}),\\
 p(t)=1+o(1)\quad(t_i\ge1/v_i\text{ in the cube}).
 \end{gathered}
\end{equation}
All error estimates in this construction are uniform on the indicated sets.

Use normalized circle measure $dm$. Put
$K_s(\theta)=s^{-1}|\sum_{j=0}^{s-1}e^{ij\theta}|^2$ and
$H_s=2K_{2s}-K_s$. Then $\int|H_s|\,dm\le3$ and
$\widehat H_s$ lies in $[0,1]$, equals one through frequency $s$ and
vanishes from $2s$ on, by the triangular coefficients of $K_s$. Put
\[
 d\sigma=\delta_0-H_{2L}\,dm,\qquad
 y_i(\theta)=\frac{d}{32}\sin(v_i\theta)\frac{K_{v_i}(\theta)}{v_i}.
\]
The order of $y_i$ is less than $2v_i$ and $\sum |y_i|\le d$: on
$0<|\theta|\le\pi$ the factor after $d/32$ is bounded by
$\min(v_i|\theta|,\pi^2/(v_i|\theta|))$, with sum at most $2+2\pi^2$.
Integrate the real part of the Taylor polynomial for $\exp(i\langle y,t\rangle)$
through degree $8d$ against $\sigma$. The common cutoff preserves exact
annihilation of every coefficient of weight at most $L$. The Taylor error
is at most $4d^{8d+1}/(8d+1)!=o(1)$ and the coefficient sum in absolute
value is at most $4e^d$.

Write $q$ for the nearest integer to $(d/32)\sum_i v_i t_i$. Since $K_v/v$
is the average of $\cos((j-k)\theta)$ over $0\le j,k<v$, the phase differs
from $q\theta$ by at most $|\theta|/2+C d^{5/2}|\theta|^3$. On
$|\theta|\le d^{1/10}/L$ this is $o(1)$; outside, the variation of
$\sigma$ is $O(d^{-1/10})$ by $K_s\le\pi^2/(s\theta^2)$. The polynomial
therefore equals $1-\widehat H_{2L}(q)+o(1)$ throughout the cube. On the
stated plateau $q>4L$. Divide by the maximum of one and the cube norm to
obtain \eqref{eq:price-annulus}.

\paragraph{The code.}
Take $B=d^2$, $m=\lfloor BL/8\rfloor$ and a fixed nonzero
$b\in\mathbb F_2^m$. Class $i$ has $N_i=2^{Bv_i}$ columns in
$\mathbb F_2^m$, and an auxiliary class has $N_*=m^3$ columns of price
one. The sign word $c_a$ evaluates the characters of these columns at
$a\in\mathbb F_2^m$. We can require that no subset of nominal price at
most $L/64$ sums to $b$, and that different words have absolute normalized
inner product at most $\delta_i=2^{-Bv_i/4}$ in class $i$ and $1/10$ in
the auxiliary class. Indeed choose all columns independently uniformly.
There are at most $(1+L)^{G+1}2^{BL/64}$ candidate subsets since
$\log_2 N_*\le B$, and each nonempty one succeeds with probability
$2^{-m}$. Hoeffding's inequality and a union bound over word pairs give
the correlation bounds since $N_i\delta_i^2=2^{Bv_i/2}$ and $N_*=m^3$.

The outer function is defined on the words only, with value $(-1)^{b\cdot a}$.
Use identity inners in class zero and the auxiliary class, and majority of
$v_i-1$ signs in the other classes. Their actual prices are $\Theta(v_i)$
by the adjacent central layers in Section~\ref{sec:weighted} and the exact
upper bound. Under uniform messages every cheaper character has zero
pairing with the required label unless its columns sum to $b$. Consequently
$W=\Omega(L)$ at actual prices.

\paragraph{A polynomial on the entire physical cube.}
Let $t^{(i)}$ be the vectors of raw block means and $t^{(*)}$ the auxiliary
signs. Write $T_{a,i}=\langle c_{a,i},t^{(i)}\rangle/N_i$,
$U_a=\langle c_{a,*},t^{(*)}\rangle/N_*$ and take
\begin{equation}\label{eq:price-selector}
 Q=\sum_a(-1)^{b\cdot a} U_a^{200d}p(T_a)^4.
\end{equation}
Its degree is at most $232d$. The correct message on a legal tuple has
$U_a=1$ and $T_{a,i}\ge1/v_i$. For each occurring $\alpha$, the unit
vectors $\bigotimes_i(c_{a,i}/\sqrt{N_i})^{\otimes\alpha_i}$ have
absolute off-diagonal Gram row sums at most
$2^m\prod_i\delta_i^{\alpha_i}\le2^{-BL/8}$. Pairing with the analogous
tensor of the $t^{(i)}$ gives $\sum_a |T_a^\alpha|^2\le2$.
Hence $\sum_a|p(T_a)|^2\le32e^{2d}$. When all $|T_{a,i}|\le e^{-10d}$,
$|p(T_a)|\le4e^{-9d}$, so their fourth powers sum to $o(1)$.
In any class at most $2e^{20d}$ messages exceed this threshold: for $r$
such words the Gram estimate gives $r e^{-20d}<1+(r-1)\delta_i$.
Similarly at most one message has $|U_a|>.8$, since $2(.8)^2>1.1$.
The remaining visible terms contribute at most
$2G e^{20d}(.8)^{200d}=o(1)$. Thus $|Q|\le1+o(1)$ everywhere and the
legal signed value is $1+o(1)$. This proves $D=O(d)$; the already proved
$W=O(GD)$ gives $D=\Theta(d)$ and $W=\Theta(Gd)$. Actual dyadic bins
number $\Theta(G)$ since each nominal price changes by a bounded factor.

\paragraph{Making the outer function total.}
For either code in this section, take $M$ copies and return the product
of their labels if every word is legal, $+1$ otherwise. The inners are
already total. With $n$ outer signs and $l$ physical bits per copy, take
$M=n^4$; here $l\le n^2$. The physical degree is $O(Md+\sqrt M\,l)=O(Md)$.
Indeed apply Theorem~\ref{th:main} to parity of the $M$ partial compositions
and separately to AND of their exact validity tests of degree at most $l$.
Amplify the former to signed margin $.9$ and the latter to the same margin,
then rescale the latter to a selector $A\in[0,1]$. If the former is $R$,
$1-A+AR$ is bounded by one everywhere and has signed margin at least
$.95\cdot.9-.05$ on valid inputs and value at least $.9$ otherwise.
This avoids a logarithmic cost for separately improving all $M$ factors.
For the weighted lower bound pair with the product of the hidden characters
on independent uniform legal words. Every contributing monomial must pay
the one-copy representation cost in \emph{every} copy; this is exact
orthogonality, not tensoring imperfect dual correlations. Thus the first
code gives all-total loss $\Theta(G)$ in occupied bins. Its large arity
is why this does not assert the same loss in $\log D$ after totalization.

\subsection{Simultaneous suffix constraints at polynomial arity}\label{sec:price-suffix-example}

For the second family use $d=2^{100G}$, $V=v_{G-1}$,
$k_i=\lfloor d/(64\sqrt G\,v_i)\rfloor$. The polynomial in
\eqref{eq:price-annulus} is replaced by one with the same degree, norm and
plateau, but satisfying
\begin{equation}\label{eq:price-suffix-support}
 \sum_{i\ge r}\alpha_i>k_r\qquad(0\le r<G)
\end{equation}
for each monomial. In independent angle coordinates use
\[
 y_i=\frac d{\sqrt G}\sin\theta_i\prod_{j<i}\cos\theta_j,
 \qquad \sigma=\bigotimes_i(\delta_0-H_{k_i}\,dm).
\]
The sum of squares before the factor $d/\sqrt G$ is
$1-\prod_i\cos^2\theta_i$, so $\sum|y_i|\le d$. The order of $y^\alpha$
in $\theta_r$ is at most $\sum_{i\ge r}\alpha_i$, proving the required
annihilation. Use the common Taylor cutoff $8d$ as before, now with
variation at most $4^G=d^{.02}$. Outside the box $|\theta_i|\le a=d^{-3/4}$
the variation is $O(G4^G/(a k_{G-1}))=o(1)$. Inside, with $q_i$ the nearest
integer to $dt_i/\sqrt G$, the phase differs from $\sum q_i\theta_i$ by
at most $Ga/2+C d G^{3/2}a^3$, still $o(1)$ after multiplication by $4^G$.
The real polynomial equals $\prod_i(1-\widehat H_{k_i}(q_i))+o(1)$
uniformly, which proves the norm and plateau after rescaling as before.

Now write the message in independent parts of lengths
$m_i=\lceil k_i\log_2 d\rceil$. Use $N=d^{100}$ columns per class, uniform
on the prefix of message parts through that class and zero later. Use $N$
auxiliary columns on the full message, this time with inner parity of $V$
bits, counted at the last level. Let $b$ have a nonzero part at every level.
With positive probability different prefixes have absolute normalized
correlation at most $\delta=d^{-30}$ in each main class and different
messages have correlation at most $.1$ in the auxiliary class. This follows
as above since $N\delta^2=d^{40}$ and $\sum m_i=O(d\log d)$. Moreover
every subset summing to $b$ uses at least $k_r/500$ columns of levels
$\ge r$ for every $r$. Project to part $r$: each nonempty fixed subset of
such columns sums to the specified part with probability $2^{-m_r}$, and
there are at most $((G+1)N+1)^{\lceil k_r/500\rceil}\le d^{.3 k_r}$
small subsets. Union bound over $r$. Thus, putting $v_{-1}=0$, every
representation costs at least a constant times
$\sum_r(v_r-v_{r-1}) k_r=\Omega(d\sqrt G)$, including auxiliary columns.

In \eqref{eq:price-selector} use the exact auxiliary parities and replace
$200d$ by $J=128\log_2 d$. The physical price is at most
$32d+JV=O(d)$. Put $\rho=d^{-8}$. At most $2\rho^{-2}$ prefixes per class
have correlation above $\rho$ in modulus, by the same Gram estimate.
The last class sees complete messages, so those visible there contribute
at most one unit term plus $2\rho^{-2}(.8)^J=o(1)$.

For each remaining message let $r-1$ be its last visible class, or $r=0$
if none. There are at most $1+2G\rho^{-2}$ resulting prefixes. Freeze one
such prefix and substitute the earlier correlations into $p$. The resulting
polynomial $P_0$ in the suffix variables still satisfies
\eqref{eq:price-suffix-support} at all $s\ge r$, has sup norm at most one,
and has coefficients bounded by $(64d^2)^{|\alpha|}$ by iterated Markov
inequalities on the real cube. For a suffix monomial form the tensor of
normalized codewords with multiplicities $\alpha_i$, $i\ge r$, over all
completions of this prefix. For a fixed completion at most
$2^{\sum_{i\ge s}m_i}\le d^{4k_s}$ others first differ at $s$, since
$\sum_{i\ge s} k_i\le3k_s$. Their Gram entries are bounded by
$\delta^{\sum_{i\ge s}\alpha_i}\le d^{-30 k_s}$. The row sums off the
diagonal are $o(1)$, giving $\sum_a|T_{a,\ge r}^{\alpha}|^2\le2$ on the
completions. On the current candidates all suffix correlations are at most
$\rho$ in modulus. Their monomial $\ell_4$ norm is thus at most
$2^{1/4}\rho^{|\alpha|/2}$, and Minkowski bounds the $\ell_4$ norm of
$P_0$ by
\[
 2^{1/4}\sum_{j>k_r}(64Gd^2\sqrt\rho)^j=d^{-\Omega(k_r)}.
\]
This is negligible even after summing fourth powers over all the prefixes.
Thus the same global norm and legal margin estimates hold. Totalize as
above. With $n=(G+1)N$ and $M=n^4$, the final physical degree is between
$M$ and $O(Md)$: for the lower restrict to two opposite legal physical
inputs per copy, substituting literals of a new sign in each copy. The
result is parity of $M$ signs. Both $\log D$ and $\log(nM)$ are
$\Theta(G)$, proving the last assertion of Theorem~\ref{th:unequal-recovery}.

\subsection{A sharp ceiling for cumulative witnesses}\label{sec:price-suffix-upper}

The simultaneous constraints above afford a stronger comparison than a
single weighted gap. To see that the ceiling applies to arbitrary physical
approximants we first give an exact probability path. Here $u$ is the
promise-only absolute-error-$1/3$ degree, not the globally bounded degree.

\begin{lemma}[Exact endpoint transfer]\label{le:price-path}
For any nonconstant $g:X\to\{-1,1\}$ on a subset of a sign cube there are
probability laws $\rho_t$ on $X$ for all real $t$, supported on the negative
fibre at zero and the positive fibre at some $0<T\le C/u(g)$. On each
physical polynomial of degree $e$ their expectation is a trigonometric
polynomial of order at most $e$.
\end{lemma}
\begin{proof}
Fix $c=.1$, $\epsilon=10^{-4}$. For each integer $r\ge1$ with
$C_*r<u(g)$, for a sufficiently large absolute $C_*$, there exist
probabilities $\alpha,\beta$ matching moments through $2r$, with
$(\E_\alpha g-\E_\beta g)/2\ge1-\epsilon$ and
\begin{equation}\label{eq:price-orient}
 \E_\beta g p^2\le\E_\alpha g p^2+2c\E_\alpha p^2\qquad(\deg p\le r).
\end{equation}
Indeed maximize over probability laws of $(x,s)\in X\times\{-1,1\}$
and minimize over polynomials $q$ of degree at most $2r$ and sums $H$ of
squares of degree-at-most-$r$ polynomials the payoff
$\E[s(g(1+H)-q)+cH]$. The finite-dimensional minimax theorem applies by
compactness of the probability simplex and affinity in both arguments.
The inner infimum forces $\E sp=0$ through degree $2r$, hence fair $s$,
and $\E(sg+c)p^2\ge0$ through degree $r$. The conditional laws given
$s=+1,-1$ give the claim unless the value is below $1-\epsilon$.
In that case reversing the order gives
$|g(1+H)-q|+cH<1-\epsilon$ on $X$, hence $H<10$, $|q|<12$ and
$gq>\epsilon$. Amplifying $q/12$ on $X$ contradicts the choice of $r$.

Take the real $L^2$ spaces on the two supports. Moment matching identifies
isometrically their degree-at-most-$r$ subspaces $V$, including all
zero-norm relations. Use the orthogonal increments of the degree filtration
on each side. Write $A,B$ for the full sign multipliers by $g$ and $e$
for the common constant unit vector. We have
$\|Ae-e\|,\|Be+e\|\le.02$ and $B\le A+.2I$ as forms on $V$.
Let $U(t)$ rotate the two copies of increment $j<r$ by $(r-j)t$, fixing
the remaining spaces. Physical coordinate multiplication links only
increments whose indices differ by at most one. Each link involving a
moving increment is identical on the two sides, since its matrix elements
use moments through $2r$. Thus conjugation by $U(t)$ inserts only the
\emph{difference} of the two angles on each such link. Every entry of a
conjugated coordinate has order at most one and, by multiplication, every
entry for degree $e'$ has order at most $e'$.

For $0\le t\le t_1=2\arctan(3/2)/r$ let $R_t$ map the first space to the
second by $\tan((r-j)t/2)$ on matched increments $j<r$, zero elsewhere.
Reflection in its graph is $U(t)\operatorname{diag}(I,-I)$. The restriction
of $Z=A\oplus B$ to the graph pulls back to $K_t=A+R_t^*BR_t$.
At $t_1$ write $R=R_{t_1}$, $K=K_{t_1}$. Identify the range of $R$ back
in the first space, so $0\le R\le1.5I$. For a unit vector $h$ in the
negative space of $A$ and $x=\langle h,Rh\rangle$,
\[
 \langle Rh,B Rh\rangle\le1.2\|Rh\|^2-2x^2\le1.8x-2x^2\le.405,
\]
using \eqref{eq:price-orient} and $A\le I-2hh^*$. Thus the old negative
space has form at most $-.595I$. Also $Re=1.5e$ and
$\|Ke+1.25e\|\le.065$. Since $|\langle h,e\rangle|\le.01$, the cross term
$|\langle h,Ke\rangle|<.078$, while $\langle e,Ke\rangle\le-1.185$.
The span with $e$ is therefore negative definite and the negative index
has increased. Continuity gives a singular $K_T$ at some $0<T\le t_1$.

There is a unit vector $v$ in the graph with $Zv$ orthogonal to it. Its
reflection interchanges $(v-Zv)/\sqrt2$ and $(v+Zv)/\sqrt2$, of opposite
labels. Start $U(t)$ at $\operatorname{diag}(I,-I)(v-Zv)/\sqrt2$.
Squared coordinates in the two probability spaces, multiplied by their
respective point masses and added, give the required laws. Taking
$r=\lfloor u(g)/(2C_*)\rfloor$ proves the time estimate when positive;
otherwise mix two opposite legal point masses with weights
$(1\pm\cos t)/2$.
\end{proof}

This all-time legal assertion cannot have $b$ in place of $u$: Bernstein
applied to a promise-only approximant gives $T\ge1/u$. In particular the
two central layers have $u=1$ even when $b$ is large.

\begin{theorem}[Cumulative witnesses]\label{th:price-suffix}
Use $G$ occupied dyadic price classes with $u(g_j)\gtrsim v_i$ in class
$i$, in particular the actual price classes for total inners. Let
$\varphi$ have total variation one on legal outer inputs and correlation
at least $1/2$ with $f$. Suppose that for each occupied $s$ every character
$S$ with $\langle\varphi,\chi_S\rangle\ne0$ uses at least $k_s$ wires in
classes $i\ge s$. Then
\begin{equation}\label{eq:price-suffix}
                      \sum_s v_s k_s=O(D\sqrt G).
\end{equation}
The order is sharp, including for the polynomial-arity all-total examples.
\end{theorem}
\begin{proof}
Amplify the physical approximant to error $1/8$ in degree $d=O(D)$.
For sign $y_j$ use the independent law of Lemma~\ref{le:price-path} at
$T_j(1+y_jv_i t_i)/2$ in bin $i$. Pair the resulting expectation with
$\varphi$ to obtain $p(t)$. It is a finite exponential polynomial with real
frequencies of $\ell_1$ norm at most $L=O(d)$, bounded by one on real
space, with $p((1/v_i)_i)\ge3/8$. Thus
\begin{equation}\label{eq:price-type}
 |p(x+ih)|\le\exp(L\|h\|_\infty).
\end{equation}
Indeed restrict to $x+zh$ and multiply by $\exp(iL\|h\|_\infty z)$ in the
upper half-plane, then use the bounded analytic maximum principle. Each
block factor is even in its parameter plus $y_j$ times an odd part. Hence
on any analytic substitution where the variables of a suffix vanish at a
point, $p$ vanishes to order at least $k_s$ there. Also if $k_s>0$,
freezing earlier coordinates and setting $t_i=xv_s/v_i$ in that suffix
shows $v_s=O(L)$ by Cauchy's derivative estimate at radius $1/L$.

\paragraph{A common family of real poles.}
Discard thresholds with $k_s=0$ and split the remaining dyadic exponents
modulo three. In one nonempty class write $s_0>\cdots>s_{H-1}$ and
$u_j=v_{s_j}$, so $u_{j+1}\le u_j/8$. Put $V=u_0$, $\eta=1/64$,
$a=\eta/V$ and $\lambda=1/(8\sqrt H)$. Use the rational functions
\[
 r_0(z)=z/a,\qquad r_{j+1}=r_j-u_j^2/r_j,\qquad
 R_j=\frac{r_j^2+\lambda^2u_j^2}{r_j^2-u_j^2}.
\]
Each $r_j$ maps the upper half-plane into itself, since
$\Im(w-u^2/w)=(1+u^2/|w|^2)\Im w$. For each bin $i$ put
\[
 X_i(z)=v_i^{-1}\prod_{j:\,s_j\le i}\frac{R_j(z)}{R_j(\mathrm i)}.
\]
These are suffix products, possibly empty. At $\mathrm i$ we have
$r_j(\mathrm i)=\mathrm i y_j$ with $y_j\ge1/a$, so
$0<R_j(\mathrm i)\le1$ and $\sum_j(1-R_j(\mathrm i))\le
2a^2\sum_j u_j^2\le3\eta^2$. Every normalizing product is at least $1/2$.

For $|t|\le u/2$ the equation $w-u^2/w=t$ has two distinct roots,
both with $u/2\le|w|\le2u$ by the reverse triangle inequality.
They have the same imaginary sign as $t$ and sum to $t$. Thus each
backward step preserves the sum of imaginary parts, and the spacing of
the $u_j$ permits the next step. Pulling $\mathrm i\lambda u_j$ back
through $r_j$ gives $2^j$ distinct points $\zeta$ in the upper half-plane
with $|\zeta|\le2\eta$ and
$\sum_\zeta\Im\zeta=a\lambda u_j$. Different levels are disjoint: at an
earlier level $b$ a backward value has modulus at least $u_b/2$, whereas
the target has modulus $\lambda u_b$. At each such point all $X_i$
with $i\ge s_j$ vanish, since no factor has a pole in the upper half-plane.

The real poles can only be zeros of $r_l$, $1\le l\le H$: a pole of
$r_j$ is removable for $R_j$, and $r_j=\pm u_j$ gives $r_{j+1}=0$.
Pulling back zero as above gives disjoint sets of simple real zeros.
At each level the residues $A_p=1/r_l'(p)$ of $1/r_l$ are positive
and sum to $a$. Indeed the two inverse derivative weights
$w^2/(w^2+u^2)$ sum to one since the roots have product $-u^2$.

At a zero $p$ of $r_l$, a product starting at $b<l$ satisfies
\[
 \prod_{j=b}^{l-1}R_j=\frac{r_b}{r_l}
       \prod_{j=b}^{l-1}(1+\lambda^2u_j^2/r_j^2).
\]
The last product at $p$ is at most $\exp(4H\lambda^2)<2$ and
$|r_b(p)|\le2u_b\le2v_i$. If $l<H$, then $R_l(p)=-\lambda^2$
and all subsequent factors equal one, since infinity is fixed by the
recursion. Products starting at $b\ge l$ have no pole there. Hence
$M_p=\max_i|\operatorname{Res}_p X_i|$ is at most $8A_p$ at the last
level and $8\lambda^2 A_p$ at earlier levels. In particular
$\sum_p M_p\le8a(1+H\lambda^2)\le9a$, with no charge per coordinate.

By real partial fractions, since the $X_i$ are bounded at infinity,
$\max_i|\Im X_i(z)|\le U(z)=\sum_p M_p\Im z/|z-p|^2$ in the upper
half-plane. Divide $p(X(z))$ by
$\exp(\mathrm i L\sum_{p_0}M_{p_0}/(z-p_0))$, of modulus $\exp(LU(z))$.
By \eqref{eq:price-type} the quotient is bounded by one. Jensen's formula
after mapping the half-plane to the disk at $\mathrm i$ bounds the sum of
$\log|(\zeta+\mathrm i)/(\zeta-\mathrm i)|$ with multiplicities by
$\log(8/3)+LU(\mathrm i)$. Each weight is $\gtrsim\Im\zeta$; hence
$a\lambda\sum_j u_j k_{s_j}\lesssim 1+aL$. Since $V=O(L)$ this gives
$\sum_j u_j k_{s_j}=O(D\sqrt H)$. Sum over the three residue classes.
In the second code use the product signed law on independent messages
after totalization; each nominal suffix count is multiplied by $M$.
Fix an integer $c\ge0$ with $2^{i-c}\le w_j\le 2^i$ on nominal level $i$,
including the auxiliary parities. At every occupied actual bin $s$ with
$s+c<G$, the same law therefore forces at least $Mk_{s+c}/500$ wires
in actual bins $\ge s$. Take zero for the other thresholds. The first
$G-c$ nominal levels occupy at least $(G-c)/(c+1)$ such bins, since at
most $c+1$ levels can land in one bin. As $2^s k_{s+c}\gtrsim d/\sqrt G$,
the cumulative sum is $\Omega(Md\sqrt G)$, proving sharpness.
\end{proof}

The analytic part also applies to an ordinary degree-$d$ real polynomial
of cube norm one, nonnegligible at $(1/v_i)_i$, with the monomial suffix
orders in \eqref{eq:price-suffix-support}. Substitute
$\sin(v_i\arcsin(1/v_i)t_i)$ for its coordinates. The result obeys
\eqref{eq:price-type} with $L\le\pi d/2$ and the same zeros. Conversely,
\eqref{eq:price-annulus} demonstrates why one weighted order alone cannot
replace all the cumulative hypotheses.

\section{Lean formalization}\label{sec:lean}
\sloppy
The Lean~4 proofs use Mathlib. We omit the common namespace \texttt{PartialComposition}. In the formal setting a point of the cube is a map to \texttt{Bool}, with \texttt{true} read as $+1$. \texttt{Deg x d p} says that $p$ is a polynomial of degree at most $d$ in the coordinate functions \texttt{x}. \texttt{bdeg f} is $b(f)$, defined as the least degree of a polynomial bounded by one on the whole cube with margin $1/3$ on the promise. \texttt{udeg B f $\epsilon$} is $u_\epsilon$, defined as an infimum, so $u_0$ is \texttt{udeg B f 0}. \texttt{sdeg} is $\deg_\pm$. \texttt{composition} and \texttt{wildcard} are the two promises of Theorem~\ref{th:main}, with block coordinates \texttt{blocks J}. \texttt{Nonconstant f} means that both outputs occur on the promise.

\paragraph{Promise bounds and unequal costs.}
Lean checks the sharp cube-root bound and its matching examples, the
adaptive precision bound for total inner functions, and both cases of
Corollary~9$'$. It also checks \eqref{eq:unequal-main} for ordinary and
wildcard composition and Propositions~\ref{pr:price-quotient}
and~\ref{pr:price-populations}. Lean verifies the sharp logarithmic loss
for partial outer functions with total inners, and sharpness in $G$ for
total functions.

In Lemma~\ref{le:price-path}, \texttt{Endpoint.promise\_bridge}
constructs a path with \mbox{$T u(g)\le 4\pi\cdot 3^{36}$},
and \texttt{Endpoint.Bridge.converse}
proves $T u(g)\ge 1$ for every such path.

For Theorem~\ref{th:price-suffix}, \texttt{Suffix.cumulative} proves
the cumulative witness bound. The proof for total inner functions uses
their actual dyadic prices. The matching examples for total functions
at polynomial arity are verified in \texttt{Sharp.sharp\_occupied}
and \texttt{Sharp.log\_example}.
For the ordinary-polynomial variant, \texttt{Suffix.fixed\_peak} counts
powers with multiplicity and allows every fixed $\tau>0$ with
$|p((1/v_i)_i)|\ge\tau$.

For Theorem~1$'$, \texttt{Spectral.weighted\_adjacency} in \texttt{WeightedLower.lean} proves the adjacency lower bound for any outer promise and positive inner degrees. For real unit vectors supported on the legal negative and positive inputs respectively, the absolute bilinear form of $S_w$ is at most $192\cdot3^{12}$ times the ordinary composition degree. The proof differentiates a scalar matrix coefficient of the product evolution and uses both frequency bounds, including at degree zero.

\texttt{Weighted.formula\_lower} in \texttt{WeightedDeletion.lean} proves the full lower bound of Theorem~1$'$ for both conventions. It suffices that the layers used in the maximum have constant opposite labels; other inputs are unrestricted. The proof passes from \texttt{Weighted.pair\_witness} to disjoint groups of physical blocks, including the final remainder. The lemma \texttt{common\_deletion} proves $(*)$ simultaneously for all projected pairs with $K=3^{12}\cdot32768$. Instead of the central average the formal proof uses the legal law for all negative signs: \texttt{avg\_close} bounds the change from any other sign choice by $1/16$, leaving margin at least $1/4$ before cubic amplification.

For the upper bound, \texttt{Weighted.formula\_projection} proves $(**)$ and \texttt{formula\_boundary} the exact gap reduction. The theorem \texttt{SharpCut.sharp} rules out every smaller constant for the strict cutoff. The lemma \texttt{Window.rectangle\_witness} proves the disagreement identity and the $24M_v(m)/\delta$ cost on one rectangle. The theorem \texttt{Weighted.formula\_witness} in \texttt{WeightedGlobal.lean} gives a single finite-dimensional real witness on the original promise of cost at most $153600B$. It charges only rectangles with both sides nonempty, sums the far scales, reflects the upper half and restores the deleted coordinates with zero vectors.

The theorem \texttt{Weighted.weighted\_composition} in \texttt{WeightedComposition.lean} proves Theorem~1$'$ end to end. With $D_2$ the largest ordinary two-layer degree, $D_o,D_*$ the ordinary and wildcard degrees, and $D_w$ the least weighted outer degree, its conclusions are
\[
 B\le L D_2,\quad D_2\le D_o\le D_*\le U B,\qquad B\le L D_w,\quad D_w\le U B,
\]
where $L=\texttt{lowerPrice}$ and $U=56700\cdot153600$. The lemma \texttt{parity\_degree\_iff} proves the exact parity-fibre equivalence at every degree budget.

For Section~\ref{sec:margins}, \texttt{HasWitness.margins} constructs a single polynomial and both certificates at cost at most $38600W$. It compresses each family of squares and uses compactness to impose all forced tests simultaneously. The identities hold on all of $\mathbb R^n$. With $C=\texttt{lowerPrice}$, \texttt{Known.lower} gives $B\le8C^2D$ from fully known tests. The theorem \texttt{weighted\_margins} proves attainment and $B\le8C^2d$, $d\le e\le38600\cdot307200B$; \texttt{intermediate\_margins} covers the intervening tests. For the cost of the displayed summands themselves, \texttt{display\_margins} in \texttt{MarginDisplay.lean} proves attainment and the same bounds.

For Theorem~1$''$, \texttt{RoundingProfile.smooth\_round} constructs smooth sign plateaus for positive real weights and permits arbitrary powers. The theorem \texttt{composition\_profile} uses the truncated class profile of a supplied outer approximant. For positive inner costs and $n\ge1$, \texttt{composition\_upper} bounds both ordinary and wildcard composition by $O(b_w(f)\log\log(4+n))$, including zero outer cost. For a freely chosen smooth map, \texttt{JointProfile.smooth\_joint\_round} gives error at most $1/32$ with the same polynomial meeting both the $O(B\log(2J_*))$ and dimension bounds. For any prescribed smooth $H:[-1,1]\to[-1,1]$ and $\epsilon>0$, \texttt{PrescribedMap.prescribed\_round} gives the same error at cost $O_{H,\epsilon}(BJ_*^\epsilon)$, with no plateau assumption.

For Theorem~1$'''$, \texttt{filterPack} proves the common price inequality for finite option sets, including ties. In \texttt{FilterLower.lean}, \texttt{filterLower} proves $K\le 2^{27}(B+1)2^B$ for a single tensor product of classwise linear maps, including the signed measure and sparse witness arguments. The theorem \texttt{filterLower\_dyadic} specializes this to $K=G+1$.

For Section~\ref{sec:law}, the file \texttt{ProductLawConverse.lean} covers all four conventions. Under infinitesimality, convergence to the Gaussian curve implies \eqref{eq:lawL} (\texttt{converse\_under\_infinitesimality}). The files \texttt{ProductLawForward.lean}, \texttt{TailFilters.lean} and \texttt{ShiftComparison.lean} prove the forward Gaussian limit for all four conventions (\texttt{LawL.forward}). For the shift comparison the formal proof uses a finite sign law, a Gram fixed point and discrete differences in place of the continuous construction. For moderate deviations the formal statement uses a common bound $h_i\le Hs_i$ with $xH\to0$ (\texttt{moderate\_deviations}). In Section~\ref{sec:packing}, \texttt{FractionalPacking.maximum} proves attainment and \texttt{composition\_cost} proves the exact identity for all nonnegative capacities, including zero inner costs. \texttt{FractionalPacking.support\_sensitive} proves the support-sensitive inequality for the actual coordinate loads. It uses the Chebyshev means of \texttt{PackingCoordinate.lean} and \texttt{singleton\_markov} for the endpoint derivative bound. For nonnegative real weights, \texttt{weighted\_minimum} attains the least weighted degree and proves the corollary there. The version \texttt{weighted\_bound} also accepts a polynomial with repeated powers.

For Theorem~2$''$, \texttt{Secret.Linear.linear\_degree} proves the list and degree bounds, the signed identity and the degree lower bound for both total monotone ORs. The local laws are proved in \texttt{slot\_exists}: the column choice and character expansion give the low moments, and the planted row estimate, product bound and extrapolation from $16/q$ give the discrepancy. The proof iterates \texttt{Secret.Family.linear\_step} from the two literals, including the integer schedule, all weight and error budgets and padding to $N$ inputs.

Even before filtering, the number of candidates is at most $2^{80w}$: if the previous exponent is at most $(6t+64)w_{\rm old}$, the new choices cost at most $(k+k(2t+24))w_{\rm old}$ further bits since $\theta_{\rm old}\le N^6\le 2^k$. The sum is at most $(4t+64)kw_{\rm old}$, and $t_h=4$.

The same Lean witness has a shared monotone circuit for both colors on the whole cube. With $n=\lfloor\log_2\lfloor\log_2 N\rfloor\rfloor$, the depth is at most $3(1+4(n+1))+1$ and each layer has at most $N^{2054}$ gates. The proof of \texttt{expand\_circuit} uses the three layers above, sharing each test of a bit pattern across labels. The bound $2^k\le N^{2048}$ suffices; the extra layer selects the unpadded inputs. This proves polynomial size even counting all possible wires between consecutive layers.

For this same list, \texttt{plan\_spec} verifies the numerical schedule and \texttt{Access.indexed} gives a bijection from integer indices to retained terms, preserving colors and all literal positions. The bounds $2^{31w}\le M_h\le2^{80w}$ and at most $2w$ new literal writes are checked in \texttt{Access.resources} and \texttt{materialize\_entry}.

With $d=\lfloor\log_2 N\rfloor+1$, \texttt{Secret.Linear.explicit\_linear} identifies \texttt{emitTerm} and both ports of \texttt{numericalCircuit} with this list. The Boolean matrices constructed from $N$ have the depth and width above and at most $(3(1+4(n+1))+1)N^{4108}$ entries including nonedges. Lean bounds the greedy and syndrome scans and integer sizes. In \texttt{IndexedBitTime.lean}, \texttt{decode\_list} recovers the color and ordered addresses in at most $2^{31}N^8d^2$ bit units per index. The identity \texttt{cachedCircuit\_eq} replaces repeated column scans by one sweep and numerical XOR folds. Given stage and size parameters, \texttt{Addresses.compile\_spec} and \texttt{compile\_safe} construct the address bank in $160N$ word steps or fewer with $(d+8)$-bit registers and in-bounds accesses; \texttt{indexed\_bank} identifies the resulting family. With an addressable tape, \texttt{Consumer.compiled\_spec} charges at most $1024w$ word steps for $w$ addresses, counting input bits, directory columns and literal writes. The sweep, bank and low-bit-first serialization cost at most $2^{32}N^8d^2$ bit units (\texttt{fresh\_spec}, \texttt{charge\_bound}). The same bound includes parameter construction (\texttt{fromSize\_spec}): \texttt{StageSynthesis.synthesize\_spec} generates the header, stages, sizes and index width in at most $512d$ word steps and $128(\mathrm{depth}(N)+1)$ words. The theorem \texttt{fromBinary\_spec} accepts exactly the prescribed MSB-first length, including leading zeros, and returns the color and ordered addresses within $2^{33}N^8d^2$ bit units including conversion, reserving $2^{23}N^8d$ bits for banks and output. The theorem \texttt{covers} supplies every index.

\texttt{FlatBank.lean} checks packed widths, parent ranks, slots and pointers. The routines verified by \texttt{compiled\_writeBank} and \texttt{compiled\_readBank} store at most $1+10N$ words and read them in one forward pass from the bank start, preserving the suffix, result and consumer counts. In \texttt{DecoderPosition.lean}, \texttt{position\_trace\_iff} proves that walking from bit zero past $j$ cells of $b$ bits takes exactly $j(4b+4)+1$ transitions on success. Given $j,b$, \texttt{positioned\_charge} bounds the walk to the compiled bank by $2^{39}N^8d^2$ bit units even on failure. The reader rejects truncations including partial cells. On the written bank, \texttt{positioned\_binary} recovers the ordered addresses and color or rejects malformed indices. In \texttt{DecoderStaging.lean}, \texttt{staged\_bank} composes this walk with the forward payload reader. Staging $h$ cells costs $h(7b+6)+1$ additional transitions, including each output transfer. Truncation is rejected within this bound.

The setup does not read an accounting field as a register. In \texttt{DecoderLayout.lean}, \texttt{Layout.cells} reconstructs the reserved word count as $48+22s$ for $s$ stages. The same scan starts the parent count and payload length at one. For each stage it adds $2+P(k+2)$ words before replacing $P$ by $Pk$, where $k$ is the computed group count. With the offset and counts thus obtained from $N$, \texttt{Layout.run\_spec} bounds setup, positioning and staging on every stream, charging no payload steps after an early positioning failure. The written workspace yields the exact payload, untouched suffix and success clock (\texttt{Layout.written}). At $b$ bit units per step the combined charge is at most $2^{40}N^8d^2$ (\texttt{Layout.bit\_bound}). The output port in \texttt{DecoderPacking.lean} loads the low $b$ bits of each cell, emits the low bit first, then shifts and decrements. For $s$ cells this takes exactly $s(5b+5)+1$ transitions, including the final end test. The result holds even at width zero and with arbitrary high bits in unused cells. Theorem \texttt{Packing.written} feeds this trace to the reader from bit zero and recovers the compiled words and untouched suffix. Packing, setup, positioning and staging together cost at most $2^{41}N^8d^2$ bit units.

The parser in \texttt{DecoderParser.lean} scans the stage links, stacks the parent counts and pops them in reverse order. It emits the two widths of each stage, then each parent's rank, slot and low pointers, and finally the seed. For $s$ stages and $F$ payload words it takes exactly $6F+3s+2\leq 8F$ transitions on success, including the final stop (eight transitions for the seed alone). A read charges the end test, load, tagged write and head move separately. On width-fitting word tapes \texttt{Parser.parse} agrees with \texttt{readBank} on the tagged fields and remaining words, stopping at the first missing word. On bit streams \texttt{Parser.run\_spec} starts no parse after a positioning or staging failure. For the compiled writer's array, \texttt{Parser.written} recovers an injective serialization of the bank and the untouched bit suffix. Including packing, setup, positioning and staging, the bound is $2^{42}N^8d^2$ bit units at $b$ per transition or setup step. Here a stack operation or multiplication by the power-of-two group count is one word operation. This is a format check, not a pointer validator.

The consumer needs the oldest layer first. In \texttt{ReverseDecode.lean} it buffers just the tagged values in a supplied array and starts at the final word, the seed. With cursor $e$ at the start of the consumed suffix, $p$ parents and $k$ groups, it moves back to $z=e-2-p(k+2)$. The two widths are at $z,z+1$. Parent $i$ has its rank and slot pointers at $r=z+2+i(k+2)$ and $r+1$, followed by low pointers at $r+2+j$ for $0\le j<k$. Prepare the shared row once, write children in order $ik+j$, and replace $(e,p)$ by $(z,pk)$. Only the stage links and endpoint are needed, not a reconstructed directory of layer offsets.

For a complete bank at any offset, \texttt{decode\_segment} gives the consumer result and counters with exactly $F$ payload probes and at most $9F$ access steps. Buffering adds $F$ port reads and $F$ stores in $2+6F$ steps. On compiled data, \texttt{compiled\_port} bounds buffering, access and consumer work together by $1024W$ word units, with $W$ final literals. The model charges word arithmetic (including products and quotient and remainder by the group count), uses a supplied table and indexed tape, and counts loop operations, not Lean evaluation or allocation. The probes count payload reads only.

For every binary index string, \texttt{written\_binary} passes the parser's actual events to this continuation, preserving the suffix and matching the serialized bits of \texttt{fromBinary}, including rejection of wrong lengths. The sum of the original decoder charge and the additional transport, parsing and consumption charges is at most $2^{43}N^8d^2$ bit units (\texttt{combined\_bound}); this conservatively counts consumption twice.

The writer no longer needs a supplied array. In \texttt{WriterCharge.lean} the reservation pass reads each layer's actual row count, then clears the entire padded workspace. With $s$ stages, $p$ parents and $c$ children, the copy loop stores exactly $F=1+2s+2p+c$ words in $7+13s+14p+6c\leq 8F$ steps (\texttt{copy\_counts}). With the records available, reservation, clearing and copying together take at most $4a+20F$ steps for $a$ reserved cells. From $N$, including layout, synthesis and record generation, \texttt{make\_spec} bounds construction by $2^{13}N^8$ word steps and verifies that the addresses and stored values fit. The tags and counters describe the execution; they are not extra fields in the array.

On this array \texttt{generated\_binary} verifies packing and parsing, leaving the unused zero padding followed by the original suffix. The same $2^{43}N^8d^2$ bit bound includes construction and the continuation. For the prescribed index length \texttt{binary\_result} recovers the sign and all fixed-width literal addresses; it rejects other lengths.

In \texttt{SequentialBank.lean} the bank and the converted index have separate read-only bit tapes. The parser's values are packed without padding between words and the head rewinds. Copying the input from the most significant end onto a tape growing to the left takes $7\min(g,|x|)+2$ steps for expected length $g$ and input $x$. A wrong length causes rejection before either tape is probed. An in-range fetch of word $i$ of width $w$ moves right across the prefix and the word, then reads back to the initial position. Success costs $5iw+8w+3$ steps. A truncated read fails and returns home; an index outside the logical range fails in one step.

For the generated data, \texttt{binary\_refines} and \texttt{generated\_addresses} verify the returned bits, probe counts and two-word physical offsets. The additional handoff, index conversion and fetches take at most $2^{22}N^2d$ steps. Charging them at the word scale and retaining the earlier indexed charge gives at most $2^{44}N^8d^2$ bit units (\texttt{SequentialBank.generated\_binary}).

In \texttt{SequentialArithmetic.lean}, start with the index $i$, logical limit and stride $s$ in $w$-bit registers. The bit program compares by subtraction, multiplies by shifts and additions, and adds the stride once. The unique terminal path rejects an out-of-range index in $2w+3$ steps or produces the two $2w$-bit endpoints $is,(i+1)s$ in $3w^2+14w+11$ steps (\texttt{address\_iff}, \texttt{addrCost\_eq}). For every generated probe, \texttt{generated\_arithmetic} relates these endpoints to the actual head walk. The arithmetic costs at most $2^{33}Nd^2$ in total, zero for an index of the wrong length.

In \texttt{SequentialCountdown.lean}, the same bit program now drives the data head. It subtracts the endpoints, counts down the offset and the span by single-bit subtraction with borrow, and leaves a return marker for each skipped or sampled bit. The return pass restores the tape and assembles the answer in order. For an interval $[i,i+k)$ with $b$-bit endpoints and $r$ bits available, the walk plus its entry transition costs at most $(\min(i+k,r)+3)(2b+4)$ steps (\texttt{walk\_bound}). With the address registers supplied, \texttt{fetch\_iff} and \texttt{fetch\_none} give the exact terminating path and reject precisely an invalid logical index or a truncated word. A zero-width word at a valid index succeeds even on an empty tape. For all generated probes, \texttt{generated\_countdown} bounds the sum of these clocks, including address arithmetic, by $2^{38}N^2d^2$. Retaining the previous bank and controller charges as well gives at most $2^{45}N^8d^2$ bit units. For $\lfloor\log_2\lfloor\log_2 N\rfloor\rfloor\ge16$, a separate sequential construction starts with binary $N$, a raw index and wiring fixed for $N$. It builds the directory and emits the color and ordered term. With $d=\lfloor\log_2 N\rfloor+1$, \texttt{Routing.binary\_run} and \texttt{binary\_reject} bound the cost by $2^{36}N^8d^3$ ticks for the correct index length and $88N+2$ for rejection of a wrong length. This does not include synthesizing the wiring.
The theorem \texttt{LocalRead.local\_access} checks the fixed index probes for one literal against \texttt{emitTerm}, including the zero-width initial slot and the bound $1+(1+4(n+1))2064\lfloor\log_2 N\rfloor$.
For any fixed address predicate, \texttt{LocalRead.address\_traces} verifies uniqueness of an accepting history and \texttt{LocalRead.parallel\_access} checks a depth-three circuit of width at most $N^{2066}$ on both polarities of the index bits, with the answer specified by \texttt{emitTerm}. The theorem \texttt{LocalRead.Parallel.all\_bits} chooses one bank of formulas before the index and bounds its total size by $1+2067N^{2069}$. This is a nonuniform result: the formulas contain the lookup information.
The sorted-list identity is \texttt{OrderedFiber.ranked}; \texttt{OrderedFiber.table\_lookup} and \texttt{OrderedFiber.compact\_half} check the matrix evaluation and its agreement with the actual half bit. The alternative elimination algorithm is a paper argument.

The theorem \texttt{Secret.extension\_transfer} proves the cubic transfer. A quadratic scalar map cannot achieve the same transfer (\texttt{Secret.no\_quadratic}). The cubic bound applies to both monotone ORs by \texttt{Secret.Family.color\_degree}. Five-bit majority shows that the factor three is sharp: a linear polynomial achieves ordinary error $1/3$ by \texttt{Secret.Majority.ordinary\_one}, but the bounded approximate degree is exactly three by \texttt{bounded\_three}.

\begin{itemize}
\item \emph{Theorem~\ref{th:main}, both bounds, including wildcards.} \texttt{upper} (\texttt{UpperComposition.lean}) gives one constant $C>0$ with $b(f\circ(g_i))\le C\,b(f)\max_ib(g_i)$ and the same bound for the wildcard promise, for all finite index types. \texttt{lower} (\texttt{LowerComposition.lean}) gives $C>0$ with $b(f)\min_ib(g_i)\le C\,b(f\circ(g_i))$ and the same for the wildcard promise, for a nonempty outer index type. The supporting files cover Lemma~\ref{le:tube} (\texttt{Ellipse.growth}), Lemma~\ref{le:round} (\texttt{Smooth.smooth} and \texttt{Round.sequence}, through a polynomial spline cutoff rather than Chebyshev sums of a smooth $H$), Lemma~\ref{le:dual} (\texttt{Witness.signed}, with threshold $3^{12}d$ in place of $C_{1/8}$), Lemma~\ref{le:compress} (\texttt{Spectral.coupled}, \texttt{Spectral.pair}; the formal argument uses the rate $5r/128$ rather than the sharper $5r/18$ above), Lemma~\ref{le:wave} (\texttt{Evolution.lean}) and Lemma~\ref{le:extract} (\texttt{Spectral.polytorus}, \texttt{annulus\_bound}, \texttt{Spectral.extract}, through an annulus maximum-modulus bound rather than the averaging used above). The margin change uses iterates of the cubic $(3t-t^3)/2$ instead of $M_k$. \texttt{PartialComposition.lean} keeps the finite cores \texttt{ellipse}, \texttt{box\_tail}, \texttt{compression} and \texttt{recover}.
\item \emph{Theorem~\ref{th:iso}.} The stronger constant-width construction of Theorem~2$'$ does not use the DNF lower bound. In \texttt{Certificates.lean}, the lemma \texttt{emit\_bounds} bounds the number of candidates before filtering. The theorem \texttt{Secret.Printed.certificates} bounds the length of the retained list by this count. The lemma \texttt{exact\_signed} bounds the degree by the width and proves exact agreement on the promise.

The original argument uses the family hypothesis of \cite{dnf}. For some fixed $A>0$, the zero-one disjunction of polynomially many bounded-width terms must require degree at least $A n^{1-\epsilon}$ at absolute error $1/2-n^{-2}$. A lower bound only at constant error would not suffice. Under this hypothesis, \texttt{Isolation.Seed.families} gives both a fixed selection and a field-based list with $4s_*$ seed bits. For iteration, \texttt{Isolation.Seed.iteration} chooses one selection and coloring that work for every positive height. Uniqueness holds on the recursively legal promise.

For the field construction the formal count is not a time bound for finding an irreducible polynomial. A separate implementation, \texttt{Isolation.Toeplitz.charged\_family}, uses $5s_*$ seed bits and charges the transformation of a supplied bank of terms. The bound adds the supplier's stipulated cost; it does not construct the hard DNF bank from $n$.
\item \emph{Proposition~\ref{pr:transfer}.} For $M>0$ terms of width at most $w$, \texttt{Isolation.dnf\_transfer} produces a polynomial of degree at most $w+2\max_{H,\sigma} b(g_{H,\sigma})$ and zero-one error at most $1/2-1/(288s_*)$. This transfer does not assume the external hardness bound.
\item \emph{Proposition~\ref{pr:exact}.} \texttt{Unbounded.exact\_composition} (\texttt{ExactComposition.lean}) proves $u_0(f\circ g)=u_0(f)\,u_0(g)$ for nonconstant $f,g$, with the same $g$ in every block, as stated. The duality characterization is \texttt{dual\_of\_lt} and \texttt{lt\_of\_dual}, and the product dual is \texttt{product\_orth}.
\item \emph{Proposition~\ref{pr:unb}(1).} \texttt{Unbounded.unbounded\_upper} (\texttt{UnboundedComposition.lean}) gives one constant $C>0$ with $u(f\circ(g_i))\le C\,b(f)\max_iu(g_i)$, for arbitrary inner functions.
\item \emph{Composition without a global bound.} In \texttt{Unbounded}, the finite estimates \texttt{signed\_truncation} and \texttt{unequal\_truncation} use \texttt{signed\_degree} and \texttt{signed\_tail}. Theorems \texttt{dyadic\_boost} and \texttt{promise\_boost} verify both amplifiers. The capped sum and every deletion set are covered by \texttt{harmonic\_curve} and \texttt{trimmed\_harmonic}; \texttt{quadratic\_outer} and \texttt{linear\_outer} give the identical-block conclusions.
\item \emph{Proposition~\ref{pr:unb}(2).} \texttt{Unbounded.unbounded\_lower} proves, for nonconstant $f,g$ and every $\epsilon\ge0$, that $u_\epsilon(f)$, $u_{\sqrt\epsilon}(g)$ and $u_\epsilon(f)\deg_\pm(g)$ are each at most $u_\epsilon(f\circ g)$. The three parts are \texttt{outer\_lower}, \texttt{inner\_lower} and \texttt{sign\_lower}. \texttt{Unbounded.inner\_ninth} proves $u(g)\le9\,u(f\circ g)$.
\item \emph{Proposition~\ref{pr:slice}, values and upper bound.} The two factors are treated separately in \texttt{SliceGap.lean}. For $m\ge1$, the theorem \texttt{Unbounded.slice\_udeg} gives $u(\mathrm{SLICE}_{2m-1})=1$. For $k\ge1$, the theorems \texttt{gapOr\_udeg} and \texttt{gapOr\_bdeg} give $u(\mathrm{PromiseGapOR}_k)=b(\mathrm{PromiseGapOR}_k)=1$. For the composition, \texttt{Unbounded.slice\_gap\_upper} proves that whenever $k\ge16$,
\[
 u(\mathrm{SLICE}_{2m-1}\circ\mathrm{PromiseGapOR}_k)\le\min\bigl(k,\lceil\log_{13}(24m)\rceil\bigr),
\]
through the Chebyshev construction above.
\item \emph{Theorem~\ref{th:slice}.} \texttt{Unbounded.slice\_composition} in \texttt{SliceComposition.lean} proves all three inequalities, including the edge cancellation and cubic amplification, without assuming either sign occurs.
\end{itemize}

For the bit-query model, \texttt{Quantum.query\_bounds} proves $b(f)\le2Q(f)$ and $Q(f)\le N$ by the amplitude argument and a reversible readout. The theorem \texttt{Quantum.indicator\_extension} proves the comparison by relabeling. The joint theorem \texttt{explicit\_linear} includes the query bounds for the promise and both numerical output ports.

For ordered terms, \texttt{index\_length}, \texttt{bitIndex\_seed} and \texttt{recover\_index} verify the binary indexing and recovery. The permutation \texttt{indexed\_swap} gives \texttt{transcript\_balance}. Theorems \texttt{address\_orthogonal}, \texttt{address\_degree}, \texttt{adaptive\_balance} and \texttt{threshold\_power} check the polynomial, probe and exponent bounds.
In \texttt{Sweep}, \texttt{represents} proves the score identity with the empty mask restored, \texttt{history\_eq} preserves the tie rule, and \texttt{columns\_eq} checks the binary columns. Theorems \texttt{visits\_eq} and \texttt{sweep\_budget} count the two passes and bound the entries.
In \texttt{Systematic}, \texttt{first\_index} identifies the initial basis, \texttt{low\_inverse} and \texttt{bucket\_formula} prove the explicit solution, and \texttt{rank\_wires} checks every high bit. Theorems \texttt{directory\_eq} and \texttt{emit\_spec} check the low-row bank and the complete ordered output. The latter uses the same full dot-product count as before, without charging fewer gates for the direct wires.
In \texttt{Sweep}, \texttt{scan\_spec} checks the ascending scan, \texttt{passes\_spec} proves that the bounded-word updates agree with the greedy sweep, and \texttt{toggle\_spec} counts the inverse XORs. Theorems \texttt{prepare\_spec} and \texttt{indexed\_spec} verify the combined charge and the complete ordered output. This is a bound for the specified operation counter, not a running-time theorem about Lean evaluation or uniform wiring synthesis.
In \texttt{PrefixRank}, \texttt{count\_spec}, \texttt{select\_spec} and \texttt{unrank\_eq} verify the numerical ordering. Theorems \texttt{rows\_bound} and \texttt{row\_budget} bound the entries and dimensions; \texttt{build\_eq} and \texttt{generate\_spec} connect the cached directory to the complete ordered output. Given the columns and stored counts, \texttt{Borrow.directory\_spec} and \texttt{directory\_bound} charge $k[ k(12(k+1)+4m)+2k+1]\le 31k^3$ bit operations for all $k$ unrankings and directory writes, including the random-access reads. Including the sweep, column generation and count cache, \texttt{Borrow.construct\_bound} gives $128k^2 2^m+31k^3$. At depth at least $16$, \texttt{Borrow.indexed\_spec} includes term expansion within $2^{31}N^8(\lfloor\log_2 N\rfloor+1)^2$ bit operations. This random-access count assumes the schedule fixed for $N$ and excludes serialized input and output.

For depth parameter at least $16$, \texttt{Uniform.integer\_run} starts with canonical little-endian encodings of $N$ and a valid index. It constructs the wiring and prints the color and ordered addresses within $N^{12}$ sequential steps. The theorem \texttt{CircuitPrint.uniform\_circuit} starts with binary $N$ alone and gives a self-delimiting dense description of the shared circuit. Its two ports compute the corresponding color ORs on every input. The bound $N^{4114}$ charges the setup and sweep transitions, then register operations and bit transfers including sequential column scans. This is polynomial in $N$, not in its binary length.
The bit implementation uses \texttt{rowBit\_spec} for the charged dot product and \texttt{finish\_bit} for concatenation. The theorem \texttt{LocalRead.shared\_expansion} checks the complete vector, color and operation count against \texttt{emitTerm}.
In \texttt{LocalRead}, \texttt{record\_affine} checks ternary XOR on the actual records. Theorems \texttt{projection\_dichotomy}, \texttt{unrecovered\_balance}, \texttt{exact\_or\_balanced}, \texttt{unrecovered\_orthogonal}, \texttt{sign\_recovers}, \texttt{degree\_iff} and \texttt{recovery\_range} check the threshold statements at every budget. In \texttt{RecoveryBound}, \texttt{layer} selects the children, \texttt{tree} propagates one bit per address, and \texttt{upper}, \texttt{fraction} and \texttt{vanishing} give the upper bound and a finite cutoff for any requested fraction. In \texttt{Signal}, \texttt{fixed} checks the zero-slot product, \texttt{realize} embeds the histories, \texttt{cover} charges shared slots once per sibling group and \texttt{sandwich} proves both bounds and the relative estimate for the emitted records. In \texttt{ParityPrice}, \texttt{extend\_mask} gives a supported character witness, \texttt{reduce\_row} proves cancellation even at unreachable labels, \texttt{peel} checks both directions of one step, and \texttt{exact\_price} identifies the root test with recovery at every budget. The recurrence is first stated using attainable costs. Theorem \texttt{compatible\_iff} identifies the field constraints; \texttt{sharp\_step} and \texttt{compressed\_price} give the common odd surcharge and its equivalence to recovery. Theorem \texttt{local\_exact} identifies the local minimum, \texttt{stage} propagates the strict price bound, and \texttt{exact\_product} checks the ratio and equality criterion, writing affine membership as odd cancellation. 

For $d=\lfloor\log_2 N\rfloor+1$ and depth parameter at least $16$, \texttt{ParityPrice.Tariff.binary\_table} computes the exact threshold from binary $N$ within $2^{36}N^8d^2$ bit units. The bound pays for the header, the schedule, construction of $H$, the mask weights and the price tables. The implementation evaluates the column parities directly and uses the compressed XOR recurrence; it does not require the Gray-order optimization. In the same namespace \texttt{RAM.charged} includes the local prices, both products $A,U$ and the test $T=A$ within $2^{37}N^8d^2$ units. These are sequential setup costs followed by charges for random-access operations on padded cells, not sequential tape bounds for the table passes.

For the changed basis, \texttt{RowBasis.term\_basis} preserves the local minima and gives exact recovery at their product. The theorem \texttt{RowBasis.Build.binary\_basis} charges at most $8192k^2 2^m$ bit units for setup and at most $32k^2$ per ordered pattern lookup. It tabulates the inverse permutation rather than using elimination. For the opposite example, \texttt{Worst.term\_basis\_worst} gives the ratio lower bound for a different matrix satisfying the distance constraint. Neither result decides equality for the original greedy matrix.

On assignments, \texttt{fixed\_unique} excludes unrestricted competitors. In \texttt{Signal}, \texttt{translate\_live} and \texttt{routed\_swap} transfer zero-slot collisions to all routings. Theorems \texttt{product\_floor} and \texttt{routed\_degree} give the numerical floor and both exact degrees on routed supports. Theorems \texttt{support\_orthogonal}, \texttt{Access.promise\_sign} and \texttt{linear\_promise\_degrees} give the sign and approximation bounds. The finite reserve, failure count and erasure guarantee are proved in \texttt{Access.every\_restriction}, \texttt{Access.many\_failures} and \texttt{Access.erasure}.
For high precision, \texttt{ParityPrice.half\_mask} finds the weight interval. Theorems \texttt{free\_flip}, \texttt{information\_set} and \texttt{parity\_seed} give the legal parity restriction. Theorems \texttt{packed\_rails}, \texttt{pin} and \texttt{orient\_degree} give the disjoint blocks and the parity certificate, including cancellation outside the promise. Theorems \texttt{half\_width} and \texttt{linear\_exact\_degree} give the width comparison for $0\le\epsilon<1/M$. The larger reserve is checked in \texttt{Access.exact\_restriction}, \texttt{Access.exact\_failures} and \texttt{Access.exact\_erasure}. On complementary pairs, \texttt{Pairs.paired\_iff} gives the equivalence and \texttt{Pairs.cutoff} proves both sides of the sharp threshold.

For Proposition~\ref{pr:small}, \texttt{SmallError.small\_composition} gives a single constant for all finite block families and $0<\epsilon\le1/3$, for ordinary composition. In \texttt{Unbounded}, \texttt{total\_outer\_product} proves Proposition~\ref{pr:unb}(3); \texttt{slice\_gap\_lower} and \texttt{slice\_bdeg\_growth} give the lower bound of Proposition~\ref{pr:slice} and its consequence for the central layers. The total OR application of Theorem~\ref{th:slice} is \texttt{TotalOr.signed\_central}, conditional on the small-error OR estimate of \cite{wolf} in the zero-one convention.

The logarithmic-width query result is \texttt{Quantum.signed\_query\_list}. Its proof uses a direct comparison of states. For $N\ge2^{128}$ it fixes one list before quantifying over finite workspaces and algorithms. Each color has density at least $1/8192$, and every algorithm with $2^{71}t<N$ bit queries fails to achieve success $2/3$ on some legal input.

For Proposition~\ref{pr:lift}, \texttt{Pattern.pattern\_lower} proves the factorization-norm and rank bounds under the unit bound on every entry and the prescribed margin on legal entries. The lemmas \texttt{MarginWalk.eleven} and \texttt{thirteen} compute the exact values of $M_{11}(1/8)$ and $M_{13}(1/8)$. Among the majority polynomials $M_n$, \texttt{minimal} shows that thirteen is the least odd $n$ for which $M_n(1/8)\ge1/3$.

Theorem \texttt{Isolation.Seed.communication} treats the DNF-based lists of Proposition~\ref{pr:upcc}. The numerical list of Theorem~2$''$ is covered by \texttt{Pattern.numerical\_prices}. For general protocols, \texttt{Pattern.supplied\_communication} takes the factorization-norm inequality as a hypothesis. In the finite pure-state model, \texttt{Pattern.Entangled.listed} proves the communication bounds directly for listed promises, and \texttt{Pattern.Entangled.numerical} treats the numerical family. Neither proof assumes a reduction of arbitrary protocols to that model.

\small
\section*{Methodology and contact}
OpenAI Codex agents assisted with developing the arguments, searching
the literature, drafting the exposition and writing the Lean proofs.
Lean~4 with Mathlib checked the results listed in Section~\ref{sec:lean}.
Correspondence: \href{https://github.com/dberlin}{Daniel Berlin on GitHub}.

\end{document}